\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,57,85}
\definecolor{sky}{RGB}{120,170,215}
\definecolor{sand}{RGB}{226,160,96}
\tikzset{every picture/.style={line cap=round}}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Local limits for the Casson invariant and knotting in spatial complete graphs},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pro}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\F}{\mathbb F}
\newcommand{\cP}{\mathcal P}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Local limits for the Casson invariant\\[3pt]
and knotting in spatial complete graphs\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small\color{ink} Second edition \enspace\textperiodcentered\enspace 28 December 2026}
\end{center}

\begin{abstract}
Choose a Hamiltonian cycle uniformly at random in any tame embedding of the complete graph on $n$ vertices in three-dimensional space. We prove that even the most likely knot type has probability at most $\exp(-c(\log n)^2)$ for sufficiently large $n$, uniformly over embeddings. The same bound holds for any prescribed Jones or Conway polynomial. A separate finite estimate guarantees that more than half of all Hamiltonian cycles are knotted for $n\ge31\,384$.

The largest point mass of the Casson invariant is at most $C/n^2$, an order attained for straight edges. Its two parities become equally likely, uniformly over embeddings. For random petal and grid diagrams and polygons with independent vertices from a fixed law giving every plane mass zero, we prove a lattice local limit theorem with a smooth, everywhere positive density.

The proofs use linked path exchanges. Lean verifies the knot and polynomial bounds, the largest point mass theorem and the parity limit.
\end{abstract}

\sect{A uniform bound on knot multiplicities}

A spatial complete graph is a tame embedding $f:K_n\hookrightarrow\R^3$. We may work with polygonal edges, with no bound on their number of segments. Let $H$ be a uniformly random cyclic ordering of its vertices, and write $K=f(H)$ for the resulting oriented knot. Forgetting orientation gives the uniform measure on the $(n-1)!/2$ unoriented Hamiltonian cycles. Let $a_2$ denote the coefficient of $z^2$ in the Conway polynomial normalized to be $1$ on the unknot. It is also called the Casson invariant of the knot \cite{pv2}.

Write $p_*(K)=\sup_{u\in\mathbb Z}\Pro\{a_2(K)=u\}$ for the largest point mass. Throughout, constants in bounds for $a_2$ are absolute.

\begin{theorem}\label{headline}
For every tame embedding of $K_n$, $n\ge3$, we have
\[
                  p_*(K)\le C n^{-2}.
\]
For straight edges, uniform $(2n+1)$-petal diagrams, the labelled single-component $n$-by-$n$ grids of Section~\ref{sec:diagrams}, and polygons with exchangeable vertices that are almost surely simple, we have both bounds. More precisely,
\[
   c n^{-2} \le \max_{|k|\le Rn^2}\Pro\{a_2(K)=k\}
             \le p_*(K) \le C n^{-2}
\]
for absolute $c,C,R>0$.
\end{theorem}
Here a polygon is simple if its cyclic piecewise linear parametrization is injective before the closing endpoint. Exchangeability requires invariance of the joint law under every relabelling. Almost surely every ordering then gives a simple polygon, by a finite intersection. The straight edges on such a set of vertices embed $K_n$. Indeed, two disjoint edges can be included in a tour when $n\ge4$, and two adjacent edges can always be included. This also rules out a vertex in the interior of an unrelated edge. Independently permuting the vertices and conditioning on their original positions now gives the uniform tour law. The same interval $[-Rn^2,Rn^2]$ contains a fixed positive mass for each configuration, by the second moment estimates below. Averaging this mass and then counting its possible values gives the lower bound for the mixture. No common maximizing integer is required.

The petal upper bound answers the question about the rate in Theorem~5 of Even-Zohar, Hass, Linial and Nowik \cite[Discussion and Questions, item~1]{petal}. A coefficient value can include many knot types. For the coefficient itself we can locate a large set of frequent values in every straight configuration. Write $A=a_2(K)$, $p_n(k)=\Pro\{A=k\}$.

\begin{theorem}\label{shape}
For every straight embedding, and for the petal and grid models of Theorem~\ref{headline}, there are absolute constants $c,C,c_0>0$ such that
\begin{equation}\label{envelope}
 c\exp(-C\sqrt{|k|}/n)\ \le\ n^2p_n(k)\
      \le\ C\exp(-c\sqrt{|k|}/n).
\end{equation}
The upper bound holds for every $k\in\mathbb Z$. The lower bound holds for $n\ge n_0$ with $n_0$ absolute and $|k|\le c_0 n^2(\log n)^2$. In particular for each fixed $R$ every integer in $[-Rn^2,Rn^2]$ has probability at least $c_R/n^2$ for sufficiently large $n$.
\end{theorem}

Thus every sufficiently large straight complete graph realizes a consecutive interval of at least $c n^2(\log n)^2$ different second Conway coefficients on its Hamiltonian cycles. In particular it realizes at least that many unoriented knot types. For general tame embeddings Theorem~\ref{headline} gives at least $cn^2$ distinct types, but one can tie local knots on edges to avoid any prescribed bounded interval of values. The constant in the general bound is too small to be informative at ordinary sizes. Section~\ref{sec:short} gives explicit bounds from sixteen vertices onward. By Proposition~\ref{finiteprop}, $p_*(K)<88.94/\sqrt n$ in every tame embedding, more than a quarter of the Hamiltonian cycles are knotted for $n\ge14\,000$, and more than half for $n\ge31\,384$. By Theorem~\ref{arf}, in every tame embedding each of the two values of the Arf invariant is taken by more than $9.2\%$ of the Hamiltonian cycles for $n\ge1000$, by more than $12.4\%$ for $n\ge10^4$, and by a proportion tending uniformly to $1/2$ as $n\to\infty$. For large $n$ the explicit rates for $p_*(K)$ and for the knotted fraction are far from the truth. Remark~\ref{arfsharp} explains the limitation of the finite parity argument. The explicit atom bound decays like $n^{-1/2}$ instead of $n^{-2}$, and below $416$ vertices the guaranteed knotted fraction stays under $1/16$.

\begin{theorem}\label{localthm}
For each of the two diagram models and for closed polygons through $n$ independent vertices with a common fixed Borel law giving every plane mass zero, there exists a smooth, everywhere positive probability density $f$ on $\R$ such that
\[
  \sup_{k\in\mathbb Z}\big|n^2p_n(k)-f(k/n^2)\big|\longrightarrow0.
\]
In fact for each $j\ge0$ the forward differences satisfy
\[
  \sup_{k\in\mathbb Z}\big|n^{2+2j}\Delta^j p_n(k)-f^{(j)}(k/n^2)\big|\longrightarrow0.
\]
All moments of $A/n^2$ converge to those of $f$, but these moments do not determine the law. The density may depend on the model and the vertex law.
\end{theorem}

Consequently the largest point mass is asymptotic to $\max f/n^2$, and the probability of $A=0$ is asymptotic to $f(0)/n^2$. The second conclusion does not give an equivalent for the probability of the unknot. Even-Zohar et al.\ \cite[Figure~6]{ehln} plotted the petal distribution of $a_2/n^2$ using over a billion samples. For petals Even-Zohar \cite[Section~4.3]{survey} conjectured that the limiting joint law of $a_2/n^2$ and the normalized invariant of order three has positive density everywhere in the plane. Theorem~\ref{localthm} proves the corresponding statement for $a_2$ alone. Section~\ref{sec:projection} gives a convergent numerical scheme and exploratory estimates for the two diagram models. For deterministic straight configurations without a specified limiting distribution the bounds in Theorem~\ref{shape} still hold. Along any weakly convergent subsequence of the normalized laws one obtains the corresponding local limit.

The next theorem separates the probability of a \emph{knot} from that of a single coefficient. In the settings of Theorem~\ref{shape}, each central value of $a_2$ has probability of order $n^{-2}$, while the probability of each individual knot decays faster than any power of $n^{-1}$.

\begin{theorem}\label{types}
Put $L=\log n$ and suppose $L\ge80\,000$. In every tame embedding of $K_n$, in the petal and grid models, and for polygons with exchangeable vertices that are almost surely simple,
\[
  \max\big\{\Pro\{K=\mathcal K\},\ \Pro\{V_K=V\},\
                        \Pro\{\nabla_K=P\}\big\}
       \le \exp(-L^2/210000).
\]
Here $\mathcal K$ is any unoriented knot type, $V$ any Jones polynomial and $P$ any Conway polynomial. The targets and the embedding or law may depend on $n$. For straight edges, petals, grids and the exchangeable polygons just described,
\[
                       \Pro\{K=\mathcal K\}\le\exp(-L^2/70000).
\]
\end{theorem}

The distinction between the two exponents comes from measuring both polynomials on the same knot. Write $J_i=[x^i]V_K(1+x)$ and $a_i=[z^i]\nabla_K$. The two measurements of order two satisfy $J_2=-3a_2$. For $r=\lfloor L/1000\rfloor$ the list
\[
             (J_2,J_3,\ldots,J_{2r},a_4,a_6,\ldots,a_{2r})
\]
omits this repetition. Theorem~\ref{jointcon} shows that all $3r-2$ entries can be prescribed simultaneously modulo any prime in $[n^{1/200},2n^{1/200}]$ in the four settings of the second bound. In a general tame embedding the links can be arbitrarily large. We use their parity and group consecutive residues in pairs.

On the Hamiltonian cycles of any sufficiently large tame spatial complete graph, each of the Jones and Conway polynomials takes at least $\exp((\log n)^2/210000)$ distinct values. Even conditional on $a_2=k$ for $|k|\le Rn^2$ in Theorem~\ref{shape}, the probability of any one knot type is at most $\exp(-c'(\log n)^2)$ for sufficiently large $n$ depending on $R$. This follows by dividing by the lower bound in \eqref{envelope}. In particular, among sampled tours or diagrams with $a_2=0$ in the models of Theorem~\ref{shape}, the fraction of unknots tends to zero faster than every inverse power.

\paragraph{A lower bound for the petal unknot.}
Even-Zohar, in joint work with Hass, Linial and Nowik, asked how many permutations of $2n+1$ entries are cancellable, that is, reduce to one entry by repeatedly deleting two neighbouring entries with neighbouring heights \cite[pp.~77--78, Question~7]{pp2018}, \cite[slide~34]{slides}. Theorem~\ref{cancel}, whose counting part is proved in the companion paper \cite{petalcount}, gives an exact recurrence, with adjacency taken cyclically in both orders, and determines the exponential growth rate after division by $n!$, which does not depend on this convention. The base is $27$, within the earlier range from $8$ to $32$ \cite[slide~34]{slides}.

For each fixed knot a petal probability of at least order $n^{-n}$ was known \cite[Section~3.5]{survey}. For the unknot the elementary bound is $1/(2n+1)!!=2^n n!/(2n+1)!$ \cite[slide~27]{slides}. The contribution from cancellations alone is
\[
             \frac{n!}{(2n+1)!}\,27^{n+o(n)}
             =n^{-n}(27e/4)^{n+o(n)} .
\]
The decay rate for all unknots remains open.

\paragraph{Comparison with earlier work.}
By Theorem~\ref{types}, for $\log n\ge80\,000$ the number of knotted Hamiltonian cycles is at least
\[
           \big(1-\exp(-(\log n)^2/210000)\big)(n-1)!/2.
\]

Blain, Bowlin, Foisy, Hendricks and LaCombe \cite[Theorem~2.3]{blain} proved a lower bound of $(n-1)!/7!$ knotted Hamiltonian cycles when $n\ge9$. The correction \cite{correction} concerns their separate result on $K_8$. Foisy and Ludwig \cite[Question~4.1]{fl} asked whether the bound could be improved. Hirano \cite{hirano} raised it to $3(n-1)!/7!$, a fraction $1/840$, for $n\ge9$. Explicitly, Section~\ref{sec:short} gives a fraction above $9.2\%$ for $n\ge1000$ and above one half for $n\ge31\,384$. The relative error in our asymptotic estimate for the minimum tends to zero faster than any inverse power. Rowland and Politano \cite[Conjecture~2]{rp} conjectured that the canonical book representation has the fewest knotted Hamiltonian cycles among all embeddings of $K_n$, and tabulated the knot types of its Hamiltonian cycles for $8\le n\le11$. This embedding is ambient isotopic to the straight one with vertices on the moment curve \cite[Section~2]{nikconv}. In Theorem~\ref{types} the embedding is arbitrary and can change with $n$. It may have local knots on its edges and arbitrarily large linking numbers.

For cycles of unrestricted length, Negami \cite[Theorem~3]{negami} proved that every sufficiently large straight embedding contains each prescribed knot type, with the threshold depending on the type. Flapan \cite[Theorem~3]{flapan} showed that for each $m$ every sufficiently large spatial complete graph contains a cycle with $|a_2|\ge m$. Theorem~\ref{varbound} bounds the variance of $a_2$ over the Hamiltonian cycles of every tame embedding from below by $(n^4/194\,400)(1-18/\sqrt n)$ for $n\ge144$, so that some Hamiltonian cycle has $|a_2|\ge n^2/624$ when $n\ge1296$.

For straight edges, Morishita and Nikkuni \cite[Theorem~1.6 and Corollary~1.7]{mn} obtained an exact sum of $a_2$ over all tours and a sharp lower bound for the sum. An average alone allows a few tours to account for most of the sum. Summing \eqref{envelope} gives upper and lower bounds for the proportion in any interval inside $|k|\le c_0n^2(\log n)^2$. On $|k|\le Rn^2$ these agree up to factors depending only on $R$. Morishita and Nikkuni \cite[Problem~3.7]{mn} ask for the minimum number of Hamiltonian knots with positive $a_2$ for each $n\ge8$. Their own lower bound \cite[Corollary~1.8]{mn} is of order $(n-1)!/n^2$. We give the order of growth of the minimum, leaving the exact minimum open.

\begin{corollary}\label{bothsign}
In every sufficiently large straight embedding, at least an absolute positive fraction of tours satisfy $n^2/2\le a_2\le n^2$ and at least an absolute positive fraction satisfy $-n^2\le a_2\le -n^2/2$. Thus both the minimum number of positive tours and the minimum number of negative tours over such embeddings are of order $(n-1)!$. More generally, for each fixed $\varepsilon>0$ the fractions with $a_2\ge\varepsilon n^2$ and with $a_2\le-\varepsilon n^2$ are each at least $c(\varepsilon)>0$ for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Sum Theorem~\ref{shape} over the integers in each interval, using $[\varepsilon n^2,2\varepsilon n^2]$ and its reflection for the last assertion. A positive fraction with $a_2>0$ alone also follows from the mean lower bound of \cite{mn} and our second moment estimate by Cauchy--Schwarz applied to the positive part.
\end{proof}
The fractions here need not be large enough to detect in a simulation. Their uniformity over configurations is what matters for the minimum.

\paragraph{The higher-order statement.}
Let $v$ be a real invariant of unframed oriented knots. Extend it to singular knots by the difference of the positive and negative resolutions of each transverse double point. It has order at most $m$ if it vanishes on knots with more than $m$ double points. At exactly $m$ double points its value depends only on the chord diagram \cite{bn}. Write $\cP_m$ for the perfect matchings of $1,\ldots,2m$ in cyclic order. If $W(P)$ is this value on the diagram of $P$, put
\[
       \|W\|^2=\sum_{P\in\cP_m} W(P)^2 .
\]
We count labelled matchings, even if their chord diagrams agree up to rotation. Exact order $m$ means $\|W\|>0$. The one-chord symbol vanishes by the first Reidemeister move.

\begin{theorem}\label{main}
Let $v$ have exact order $m\ge2$. For every $n\ge3$, every spatial complete graph as above and every $t\ge0$,
\begin{equation}\label{interval}
 \sup_{u\in\R}\Pro\{|v(K)-u|\le t\,n^m\|W\|\}
 \le C_m\bigl(n^{-1/2}+t^{1/(2m)}\bigr).
\end{equation}
The constant depends only on $m$. The same bound holds for a uniform permutation of the heights of a $(2n+1)$-petal diagram and for a uniform $n$-by-$n$ grid diagram of a knot. It also holds for a polygon through $n$ exchangeable vertices almost surely in general position in $\R^3$, by conditioning on the vertex set.
\end{theorem}

The bound is unchanged by adding any invariant of lower order, even one chosen separately for each $n$. The exponents for higher orders need not be optimal. For petals, Even-Zohar, Hass, Linial and Nowik \cite[Theorem~5]{petal} bounded the probability of any prescribed value of $a_2$, and hence of any fixed knot type, by $8n^{-1/10}$. For grids, Witte \cite[p.~3 and Theorem~6.0.1]{witte} proved that any fixed knot type has probability $O(n^{-1/10})$.

\begin{corollary}\label{cross}
For tours in tame embeddings of $K_n$, petal diagrams and grid diagrams as in Theorem~\ref{headline}, the minimum crossing number satisfies, for $s\ge0$,
\[
 \Pro\{\operatorname{cr}(K)\le s\}\le C(1+s^2)/n^2.
\]
The bound also holds for almost surely simple polygons with exchangeable vertices. In all these models, for $\log n\ge80\,000$ and integers $1\le m\le\lfloor(\log n)/1000\rfloor$,
\begin{equation}\label{crslow}
   \Pro\{\operatorname{cr}(K)\le n^{1/(2000m)}\}\le 2 n^{-m/300}.
\end{equation}
Thus if $s(n)\le n^\varepsilon$ eventually for every $\varepsilon>0$, the probability of any family of knots with crossing numbers at most $s(n)$ is $o(n^{-d})$ for every fixed $d>0$.
\end{corollary}
\begin{proof}
The invariant $a_2$ has order two, with weight one on the crossing matching and zero on the other two. This follows by applying the Conway skein relation twice. The Gauss diagram formula \cite{pv} gives $|a_2(K)|\le\operatorname{cr}(K)^2$. Apply Theorem~\ref{headline} to the at most $2\lfloor s^2\rfloor+1$ possible integers. For the polygon, independently permuting its vertices preserves their joint law. Conditional on the original vertices this gives the uniform tour of a straight spatial complete graph. For \eqref{crslow} use the coefficient estimates of Section~\ref{sec:conway}, where we give the counting argument. Then choose a fixed integer $m>300d$ and apply the hypothesis with $\varepsilon=1/(2000m)$.
\end{proof}

This includes the random jump model of \cite[Section~3.4]{survey}, for instance independent uniform points in a cube. It gives a vanishing probability of the unknot even when the vertex law varies with $n$. Equal edge lengths are a different constraint.

\paragraph{Changes from the \href{https://hexagonmath.org/2612.08551v1}{first edition}.}
Lean now verifies Theorems~\ref{headline} and~\ref{types} (Section~\ref{sec:scope}). Theorem~\ref{types} gives stronger explicit bounds. Theorem~\ref{jointcon} treats Jones and Conway coefficients together. Both parities of $a_2$ have limiting probability $1/2$ by \eqref{eq:paritylimit}, answering Remark~\ref{arfsharp}. Proposition~\ref{finiteprop} lowers the threshold for a knotted fraction above one half from $35\,312$ to $31\,384$ vertices.

\paragraph{Proof strategy.}
The path exchange formula in Section~\ref{sec:changes} underlies the following arguments. The first is a direct count on eight vertices. It gives a practical bound for $n\ge16$ in Section~\ref{sec:short}. A count of odd links on the same eight vertices controls the parity of $a_2$, which is the Arf invariant. The second allows arbitrary edge complexity. Linking parity supplies large minors in Section~\ref{sec:rank}. Four path differences and two changes of order separate the characteristic function into trilinear sums conditional on a fourth set of choices. Counting the exceptional frequencies modulo a power of two gives the point bound in Section~\ref{sec:sharp}. Sections~\ref{sec:higher}--\ref{sec:diagrams} treat the general finite type statement and establish the diagram conventions.

A third use gives the local results, Theorems~\ref{shape} and~\ref{localthm}. Sections~\ref{sec:decay}--\ref{sec:lower} can be read directly after the exchange formula, the elementary concentration and differencing estimates in Section~\ref{sec:order}, the straight second moment in Section~\ref{sec:sharp} and the diagram descriptions. Separated groups of exchanges give cancellation at every frequency. The adjacent-rank argument is needed for petals because the first construction misses multiples of $1/16$. To prove lower bounds we find a quartic part taking both signs, replace the low-influence coordinates by normal variables and use the Fourier estimate to pass from small intervals to individual integers.

The paper \cite{limits} gives weak limits and explicit integral formulas for finite type invariants. Its polygon density argument uses the rank estimate here. For an independent proof of the local limit, Section~\ref{sec:weak} proves the required weak convergence directly from the Gauss diagram formula. Section~\ref{sec:local} gives the local limits, the transition for residues at moduli of order $n^2$ and an explicit demonstration that the moments do not distinguish the limiting law.

For a first knot type bound one may proceed from Sections~\ref{sec:changes}, \ref{sec:rank} and~\ref{sec:order} directly to Section~\ref{sec:jones}. A nested sequence of order changes separates groups of windows. A greedy choice of just two blocks at a time keeps the arithmetic loss small as the order grows. Section~\ref{sec:conway} gives the stronger bounds of Theorem~\ref{types}. It uses binary linear combinations of exchanges for arbitrary tame embeddings, and two different order changes for the joint law on straight tours and diagrams. The separate enumeration in Theorem~\ref{cancel} is carried out in the companion paper \cite{petalcount}. Of Theorem~\ref{cancel} we prove here only the step from cancellable permutations to the unknot.

\paragraph{Origin and use of AI.}
The question arose from \cite{limits}. Simulations suggested inverse-square decay and Mohan Kolli requested a proof. We used separate code and samples here. For the count in Theorem~\ref{cancel} (see \cite{petalcount}), Claude (Anthropic) supplied the value $27$ before the layer argument was developed, and the alternating nesting argument for the finite upper bound. It also proposed the current isotopy step in Lemma~\ref{exchange}. OpenAI Codex developed the remaining arguments of the unpublished version of 24 December 2026, wrote and revised its text, searched the literature and implemented its checks. Claude subsequently contributed the first edition's estimates $p_*(K)\le\E\,\beta(X)$ and $p_*(K)^2<8899/n$ of Proposition~\ref{finiteprop} with Proposition~\ref{pairthm}, Theorems~\ref{arf} and~\ref{varbound}, and the elementary bound $1/840$ for each parity in Section~\ref{sec:short}. Both systems wrote Lean proofs and programs for the first edition. At Mohan Kolli's request, OpenAI Codex developed the new Lean proofs, the stronger finite and asymptotic bounds, the simultaneous prescription argument and this revision. No specialist has reviewed this paper, its proofs or the Lean projects.

\sect{Exchanging arcs}\label{sec:changes}

Mark finitely many pairwise disjoint closed parameter intervals on an oriented circle. Take the fixed part of the curve to be polygonal. At position $i$ allow either of two polygonal arcs $P_i^+$ and $P_i^-$ with the same ordered endpoints. All choices must give knots, with the remainder of the curve fixed. Arcs from different positions have disjoint images. Alternatives at one position can share edges. Let $D_i=P_i^+-P_i^-$ as an integral $1$-cycle. The number $\ell_{ij}=\lk(D_i,D_j)$ is defined by bilinearity, or by intersecting a bounding chain for $D_i$ with $D_j$.

Write $\Delta_i$ for evaluation at $+$ minus evaluation at $-$. The degree bound below belongs to the theory of interdependent modifications of Goussarov \cite{gous,conant}. We include the proof to identify the leading coefficients and to specify the use of signed linking numbers. For the second Conway coefficient the absolute value in the four-position case is the $D_4$ identity of Taniyama and Yasuhara \cite{ty,flapan}.

\begin{lemma}\label{exchange}
For $v$ of order at most $m$, any mixed difference in more than $2m$ positions is zero. In $2m$ positions listed in traversal order it is
\begin{equation}\label{mixed}
     \Delta_1\cdots\Delta_{2m}v
       =\sum_{P\in\cP_m} W(P)\prod_{\{i,j\}\in P}\ell_{ij}.
\end{equation}
Here $W$ is the order-$m$ symbol of $v$, identically zero if the order is smaller. The formula is independent of the choices at all unlisted positions.
\end{lemma}
\begin{proof}
Keep $r$ transverse double points in the fixed part of the curve, with both preimages of each marked in the interior of the fixed part, and suppose that no choice of the alternatives creates any other singularity. Set $a=m-r$. For $s$ free positions we prove vanishing when $s>2a$ and the analogous formula when $s=2a$, adding the $r$ fixed chords to the matching. If $r>m$ all values are zero. If $r=m$ all values equal the weight of the fixed diagram. This proves the initial case, including the empty matching.

Assume $a>0$ and $s\ge2a$. First make the alternatives agree on short collars at their endpoints and absorb the collars into the fixed part. In sufficiently small disjoint endpoint balls each collar adjustment is an isotopy of the two incident segments for each choice. Indeed, join the endpoint to a common tip in the ball and then to the exit point of either alternative. Choose the tip off the planes spanned by each old outgoing ray and the fixed incident ray, avoiding their line if they are collinear. Each triangular move then misses the fixed ray except at the endpoint. In particular the tip can vary in an open set. The change in $D_i$ bounds in these balls, away from every other $D_j$. Subdivide as needed and make the remaining interiors of the two alternatives at each position disjoint by small piecewise linear perturbations. Smallness suffices simultaneously for the finitely many resolutions. In particular the opposite traversals of $bc$ in $abcd$ and $acbd$ give two nearby copies with the same orientation in the difference cycle. Each perturbation changes $D_i$ by the boundary of a thin strip disjoint from every other position, preserving all $\ell_{ij}$.

Subdivide $P_1^-$ and $P_1^+$ to the same number of edges, at least four between the collars. By a further small perturbation of the kind just used, and by the choice of the collars, put the collar ends and the free vertices of $P_1^-$ and $P_1^+$ in general position with respect to one another, to the fixed part and to the alternatives at the other positions. Keeping the collars fixed, move $P_1^-$ to $P_1^+$, one free vertex at a time along polygonal paths, allowing the arc to leave the graph. Pass through a generic intermediate configuration so the two incident edges of a moving vertex always have distinct opposite endpoints. Choose the paths in general position. No edge collapses and adjacent edges never fold back, since either event would place the moving vertex on one of finitely many closed rays determined by the stationary vertices. The only passages are isolated transverse crossings of interiors, including self-passages, at distinct times away from the fixed double points. Indeed, during a straight vertex move each moving edge sweeps a triangle. The other edges, apart from the two sharing the moving vertex, are stationary. A generic choice makes intersections with nonincident stationary edges transverse in the triangle interiors, avoiding vertices and fixed singularities.

To see why passage times can be separated, write $c,y,x,z,d$ for five consecutive vertices with $x$ moving. For $q=y,z$, a passage of $[q,x]$ through a stationary edge $e$ not containing $q$ requires $x$ to lie in the plane through $q$ and the supporting line of $e$. These lines do not depend on $q$, which can be perturbed even when it is a collar end. So we can keep $q$ off each of them and off the common plane of any two distinct coplanar ones. Distinct lines then give distinct planes for this $q$. Collinear stationary edges cannot be met simultaneously away from vertices and marked points, since $[q,x]$ meets their line at most once. The common collars of the other positions belong to the fixed part and are counted once.

A plane for $y$ could coincide with one for $z$ only if it contained the line $yz$. We can make $yz$ skew to every supporting line of a stationary edge incident to neither neighbour. This leaves only $[z,d]$ and $[c,y]$, and we can make $c,y,z,d$ noncoplanar. These choices exclude finitely many proper degeneracies over the moves and alternatives. Take each path transverse to the planes and away from the lines of intersection of distinct planes.

Between passages this motion is an ambient isotopy, for each choice at the other positions and each resolution of the fixed double points. Take the resolutions inside balls that the moving arc never meets. At a regular time $t_0$ triangulate a large polyhedral ball, containing the resolved polygon in its interior, with that polygon as a subcomplex. For $t$ near $t_0$ displace each vertex of the polygon by its motion since $t_0$, displace each subdivision vertex on an edge of the polygon so as to keep its fraction along that edge, and leave every other vertex in place. Extend the displacement linearly over each simplex and by zero outside the ball. Its Lipschitz constant on this fixed finite triangulation tends to zero as $t\to t_0$. Once the constant is below one, adding the displacement $\delta$ to the identity gives a homeomorphism of $\R^3$: the sum is injective with Lipschitz inverse, and it is onto because $x\mapsto y-\delta(x)$ is a contraction and so has a fixed point for every $y$. This homeomorphism is the identity outside the ball, depends continuously on $t$, and carries the polygon at time $t_0$ onto the polygon at time $t$. Thus $v$ is locally constant on the regular times, hence constant on each interval between passages.

At an isolated passage project a small neighbourhood along the normal $u\times w$ to the two oriented tangents $u,w$, with $u$ on the moving strand. The projected crossing persists locally. There the height of the moving strand above the stationary one, measured along $u\times w$, changes sign, since at the passage it has derivative $\det(V,u,w)\ne0$, where $V$ is the velocity of the moving strand at the crossing point. On either side, displace the moving strand slightly along $u\times w$, upwards if its height is positive and downwards if it is negative. Take the displacement polygonal, constant near the crossing and zero near the ends of the local strand. Introducing the displacement and then moving to the passage time with it held fixed gives an isotopy to the corresponding resolution. This also works for a self-passage. If $\det(V,u,w)>0$ the moving strand passes from below to above in the direction $u\times w$, so the crossing changes from negative to positive. If the determinant is negative the change is the opposite one. Thus the value of $v$ after the passage minus the value before it is $\sgn\det(V,u,w)$ times the value on the curve with the double point. This sign is the intersection sign with the stationary strand of the sweep oriented by time followed by arc parameter. Freeze the whole arc at position $1$ at the passage time, together with the alternative it meets if the other strand belongs to another position. This adds one marked double point to the fixed part.

Telescope the change in $v$ through those times. Each passage occurs for every choice at the positions it misses. A passage through the fixed part or a self-passage gives a signed difference on a curve with one extra double point and $s-1>2(a-1)$ remaining positions. It vanishes after taking those differences. A passage through alternative $P_j^\pm$ contributes with the sign of the passage and the sign of that alternative in $\Delta_j$. The two involved positions become fixed. There are $s-2$ positions left, so induction gives zero if $s>2a$.

In the equality case every passage involving $j$ inserts the same chord in the cyclic order, joining positions $1$ and $j$. The other linking numbers in the inductive formula are unchanged. The sum of passage signs, with the minus alternative subtracted, is the intersection number of the swept chain with $P_j^+-P_j^-$. Indeed its boundary is $P_1^+-P_1^-$, orienting the sweep by time followed by the arc parameter. A change from negative to positive contributes $+1$, as in the linking number convention for two components. The sum is therefore $\ell_{1j}$. Summing over $j$ counts every matching once.
\end{proof}

For independent uniform signs $\sigma_i$ choosing the alternatives, the unique multilinear polynomial for $v$ has degree at most $d=2m$. On a set $S$ of size $d$ its coefficient is $2^{-d}$ times the right hand side of \eqref{mixed} for those positions. Indeed taking the mixed difference multiplies the coefficient by $2^d$ and annihilates all other monomials of degree at most $d$.

\paragraph{Four vertices.}
Use consecutive blocks of four vertices in a uniform random permutation. Reveal the first and last vertex of each block, the unordered middle pair, and the unused tail of length at most three. The remaining signs are independent and fair. If the alternatives are $abcd$ and $acbd$, the cycle difference is
\begin{equation}\label{switch}
 D(a,b,c,d)=[abc]+[bcd],\qquad
 4[abc]=D(a,b,c,d)+D(b,c,a,d)+D(c,a,b,d),
\end{equation}
where $[abc]$ is the oriented triangle. The identities follow by expanding in directed edges, with $[ba]=-[ab]$ for an edge. In the second identity the three triangles involving $d$ sum to $[abc]$. This uses only the edge chains. The triangles need not bound geometric faces. Switching the chosen order of a middle pair negates $D$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
\foreach \i/\labeltext in {0/{P^+},1/{P^-},2/{D=P^+-P^-}} {
 \begin{scope}[xshift=\i*4.4cm]
 \coordinate (a) at (-1.55,0);
 \coordinate (b) at (0,.73);
 \coordinate (c) at (0,-.73);
 \coordinate (d) at (1.55,0);
 \ifcase\i
  \draw[->,ink] (a)--(b);\draw[->,ink] (b)--(c);\draw[->,ink] (c)--(d);
 \or
  \draw[->,ink] (a)--(c);\draw[->,ink] (c)--(b);\draw[->,ink] (b)--(d);
 \or
  \fill[sky!20] (a)--(b)--(c)--cycle;
  \fill[sand!25] (d)--(b)--(c)--cycle;
  \draw[->,ink] (a)--(b);\draw[->,ink] (c)--(a);
  \draw[->,ink] (d)--(b);\draw[->,ink] (c)--(d);
  \draw[->,ink] (b) to[bend right=11] (c);
  \draw[->,ink] (b) to[bend left=11] (c);
 \fi
 \foreach \p/\where in {a/left,b/above,c/below,d/right}
  \fill[ink] (\p) circle (1.45pt) node[\where,inner sep=2pt] {$\p$};
 \node[ink] at (0,-1.47) {$\labeltext$};
 \end{scope}
}
\end{tikzpicture}

\parbox{.94\linewidth}{\small\textbf{Figure 1.} The exchange as an identity of chains. Both triangles in the difference traverse the edge from $b$ to $c$. The shaded regions indicate the two edge cycles, with no assumption about their spanning surfaces.}
\end{center}

\begin{lemma}\label{sampling}
Consider $N$ positions in traversal order. Their records are either independent or obtained by revealing the endpoint and unordered middle data of the $N=\lfloor n/4\rfloor$ blocks above. Suppose a property of $d$ specified positions depends only on their records and holds with probability at least $\rho>0$ for each such set. Except with probability $O_{d,\rho}(1/N)$, it then holds for at least $(\rho/2)\binom Nd$ sets.
\end{lemma}
\begin{proof}
Take the average of the indicators. A proportion $O_d(1/N)$ of pairs of sets overlap. For disjoint sets covariance is zero in the independent case. In the block case compare the two ordered samples of $4d$ vertices with independent such samples. The latter share a vertex with probability at most $(4d)^2/n$. Conditional on no shared vertex they have the desired law. Thus the covariance is $O_d(1/N)$, and the assertion follows from Chebyshev's inequality.
\end{proof}

\sect{Explicit estimates for finite graphs}\label{sec:short}

\begin{lemma}\label{facebound}
On any eight vertices in a tame spatial complete graph, take a uniform ordered sample without replacement and split it into two ordered quadruples. The probability that the two exchange cycles in \eqref{switch} have nonzero linking number is at least $5/28$.
\end{lemma}
\begin{proof}
Each of the $35$ unordered splits $s$ into four vertices on either side is equally likely. On each side orient the four triangular faces as a formal tetrahedral boundary, for example $[bcd],-[acd],[abd],-[abc]$. They sum to zero. The cycle $D(a,b,c,d)$ is the difference of the first and last. Up to sign, the ordering thus selects a uniform pair of faces on each side, independently.

Let $M_s$ be the four-by-four matrix of links of the oriented faces on opposite sides. Its row and column sums vanish. Write $k_s$ for its number of odd entries, calling $s$ active if $k_s>0$. Let $h$ be the number of active splits and $D_0=\sum_s k_s$.
Each odd link between disjoint triangles determines an edge between the two splits obtained by assigning the two unused vertices to opposite sides. This is a simple graph with degrees $k_s$, since a pair of splits differing by one swap uniquely identifies the two common triples. By Conway--Gordon \cite{cg} each of the $28$ six-sets contributes at least one edge. Hence $D_0\ge56$.

We need an upper bound on $D_0$ in terms of $h$. Let $J$ be the all-ones matrix and $A$ the adjacency matrix on all splits, joining two if they differ by a swap. Each split has $16$ neighbours. Two distinct splits have six common neighbours when adjacent and eight otherwise. Indeed, from one side of the first split remove one vertex and add one. For adjacent splits use either the same removal or the same addition as in the original swap, with three choices in each case. For nonadjacent splits the side meets both sides of the second in two vertices. Increase either intersection to three, with four choices each. Thus $(A+I)^2=9I+8J$. For $x$ orthogonal to the constants, Cauchy--Schwarz gives $x^{\mathsf T}Ax\le2\|x\|^2$. Applying this to the centred indicator of the active splits gives
\[
 56\le D_0\le16h^2/35+2(h-h^2/35)=2h+2h^2/5,
\]
so $h\ge10$.

For an active split write $k=k_s$ and count the $c_s$ nonzero links among the $36$ pairs of choices. For each pair of rows the contribution is the number of unequal coordinate pairs of their difference. A nonzero vector of sum zero contributes at least three, and at least five if exactly two coordinates are odd. Indeed a pattern of multiplicities $3+1$ or $2+2$ with sum zero has all coordinates of the same parity.

Every row and column has even parity weight, so $k$ is even and at least four. If $k=4$, the odd entries form a two-by-two rectangle. Four row pairs of distinct parity contribute at least twenty in total. The other two pairs contribute at least six if neither has equal rows. If one has equal rows $R,R$, call the others $S,T$. Then $S-T=2(S+R)$, and $S+R$ has exactly two odd coordinates. This gives at least five more. If $k=6$, the odd entries form a six-cycle, since they give an even simple bipartite graph with six edges. All six row differences have two odd coordinates, giving at least thirty.

In every case $c_s\ge9$, because at least three row pairs differ. For $k<16$ at least one of the row or column families is nonconstant modulo two. In that family at least five pairs differ over the integers. Indeed fewer would force multiplicities $3+1$ or $2+2$, making all vectors congruent modulo two by the zero sum. This gives $c_s\ge15$ for $k<16$. These bounds imply
\[
 c_s\ge 35-5k_s/2,\qquad c_s\ge 21-3k_s/4 .
\]
We show $\sum_s c_s\ge225$. For $15\le h\le25$ the second inequality and the bound on $D_0$ give at least $(195h-3h^2)/10\ge225$. For $h\ge25$ use $9h$.

Suppose $10\le h\le14$. Write $S$ for the active splits and $d_s$ for the number of members of $S$ in the closed neighbourhood of $s$. On $S$ we have $k_s+1\le d_s\le h$. Since $(A+I)^2=9I+8J$,
\[
 \sum_s d_s=17h,\qquad \sum_s d_s^2=9h+8h^2,\qquad
 \sum_{s\in S}(5d_s-2h)^2\le225h.
\]
The last identity with equality over all splits follows by expansion. Call $s$ heavy if $k_s\ge8$ and let $u$ be the number of heavy splits. Since $k_s<16$, the preceding cases give $\sum_s c_s\ge25h-10u$. Each heavy split has $d_s\ge9$, whence $u(45-2h)^2\le225h$. For $h=11,12,13,14$ this gives $u\le4,6,8,10$, respectively, which suffices.

For $h=10$ the only possible positive degrees are $4,6,8$. At each of these degrees, $d_s\ge k_s+1$ gives
\[
  (5d_s-20)^2 \ge 75k_s+300\,{\bf1}_{\{k_s\ge8\}}-275.
\]
Thus $2250\ge75\cdot56+300u-2750$, so $u\le2$ and $\sum_s c_s\ge230$. In all cases the required probability is at least $225/(35\cdot36)=5/28$.
\end{proof}

\begin{proposition}\label{finiteprop}
Write $A=a_2(K)$, $m=\lfloor n/8\rfloor$, $p=5/28$ and $X\sim\Bin(m,p)$. Let $\gamma=6\sqrt{2\pi}/(2+\sqrt2)=4.40504\ldots$ and $\varepsilon(r)=\min\{3/4,\ \gamma\sqrt{r+1}/r\}$ for $r\ge1$. Put $\beta(0)=\beta(1)=1$ and
\begin{equation}\label{betadef}
  \beta(L)=\min\Bigl\{\frac34+\frac{\varepsilon(L-1)}4,\ \ \frac{2\gamma\sqrt{L+1}}{L}+\varepsilon(L-1)\Bigr\}\qquad(L\ge2).
\end{equation}
Then
\begin{equation}\label{finite}
   p_*(K)\ \le\ \E\,\beta(X)\ \le\ 1-\frac{\Pro\{X\ge2\}}{16},
   \qquad p_*(K)^2< \frac{7910}{n}.
\end{equation}
In particular the guaranteed knotted fraction exceeds $1/840$ for every $n\ge16$, $1/4$ for every $n\ge14\,000$ and $1/2$ for every $n\ge31\,384$.
\end{proposition}
\begin{proof}
Take $2m$ successive blocks of four in a uniform ordering and pair positions $i,m+i$ for $1\le i\le m$. Expose each such pair in turn, hiding the middle order of each block. Call a trial successful when the two exchange cycles have nonzero link. Given earlier trials, the next eight labels are uniformly ordered on their underlying set, so the conditional success probability is at least $p$ by Lemma~\ref{facebound}. Hence the number $L$ of successes stochastically dominates $X$. Indeed one can generate each indicator by comparing a fresh uniform variable with the conditional probability given earlier indicators, using the same uniforms with threshold $p$ to generate $X$.

Any two successful trials alternate in traversal order. Choose two without revealing any middle order and fix all other choices. The Taniyama--Yasuhara identity \cite{ty}, stated by Flapan \cite[p.~379, equation (2)]{flapan}, gives
\[
 \left|\sum_{\epsilon\in\{0,1\}^4}(-1)^{\sum_i\epsilon_i}A(\epsilon)\right|
     =|\lk(D_1,D_3)\,\lk(D_2,D_4)|>0 .
\]
Here the four blocks are numbered in traversal order. To see the doubled four-cycle, perturb overlapping alternatives relative to their endpoints, preserving the sixteen resolutions and the links of opposite cycles. Contract each fixed connector inside a small regular neighbourhood. Alternatively use Lemma~\ref{exchange} with the order-two weight system. The sixteen values cannot all equal a prescribed integer. Since the hidden choices remain fair and independent this proves $1-p_*(K)\ge\Pro\{X\ge2\}/16$. This bound is increasing in $m$ and at $m=2$ equals $25/12544>1/840$.

For the other assertions let $I$ be the set of successful trials, so that $L=|I|$. It is determined by the revealed data, since switching a middle pair only negates the exchange cycle. Conditionally on the revealed data the $2m$ hidden signs $\sigma_1,\ldots,\sigma_{2m}$ are independent and uniform, and $A$ is a multilinear polynomial of degree at most four in them by Lemma~\ref{exchange}. For $i<j$ in $I$ the positions $i<j<m+i<m+j$ alternate. Hence the fourth difference displayed above is nonzero for every choice at the other positions, and by the paragraph following the proof of Lemma~\ref{exchange} the coefficient of $\sigma_i\sigma_{m+i}\sigma_j\sigma_{m+j}$ equals $2^{-4}\lk(D_i,D_{m+i})\,\lk(D_j,D_{m+j})\ne0$. Proposition~\ref{pairthm} in Appendix~\ref{app:sign}, applied with $\tau_i=\sigma_{m+i}$ for $i\in I$, bounds the conditional probability of $\{A=u\}$ by $\beta(L)$ for every $u$. This is trivial when $L\le1$. The function $\beta$ is nonincreasing and $L$ stochastically dominates $X$, so $p_*(K)\le\E\beta(L)\le\E\beta(X)$. The middle inequality in \eqref{finite} holds because $\beta\le1$ and $\beta(L)\le15/16$ for $L\ge2$.

Since $\beta\le1$ and, by Proposition~\ref{pairthm}, $\beta(L)^2\le13.25^2/L=175.5625/L$ for $L\ge2$, we have $\beta(L)^2\le176.5625/(L+1)$ for all $L\ge0$: use the first bound for $L\le175$ and the second for $L\ge176$. Using Jensen and integrating $\E t^X$ on $[0,1]$ gives
\[
   p_*(K)^2\le\E\,\beta(X)^2\le176.5625\,\E\frac1{X+1}\le\frac{176.5625}{(m+1)p}
           <\frac{176.5625\cdot 8\cdot 28}{5\,n}=\frac{7910}{n}.
\]
Finally $\E[1-\beta(X)]$ is nondecreasing in $m$ by binomial coupling. The two comparisons follow by summing the gains $1-\beta(j)$ against the integer weights $\binom mj5^j23^{m-j}$ and dividing by $28^m$. Rounding each square root outwards, the values at $m=1749,1750,3922,3923$ are respectively $0.24988279$, $0.25009832$, $0.49994537$ and $0.50000929$, each within $10^{-8}$. For a lower bound one may discard any final segment of the nonnegative sum.
\end{proof}

In particular $p_*(K)<88.94/\sqrt n$, so the Hamiltonian cycles realize more than $\sqrt n/88.94$ different values of $a_2$. The bound $\E[1-\beta(X)]$ first exceeds $1/16$ at $n=784$ and $1/8$ at $n=3600$. These are thresholds for the bound. The minimum knotted fraction may cross them sooner. Remark~\ref{pairsharp} shows why the value $15/16$ for two or three successes cannot be improved using only the degree and the stated nonvanishing conditions. The best constant for the eight-vertex experiment remains open.

A simpler argument gives the weaker second estimate $p_*(K)^2\le917\,952/(5n)$. Pair off the successes in any fixed order. This gives $r=\lfloor L/2\rfloor$ disjoint nonzero quartic coefficients, and Proposition~\ref{sign} bounds the squared conditional point probability by $\min(1,2048/r)\le2049/(r+1)\le4098/(L+1)$, taking the trivial bound for $r=0$. Then $p_*(K)^2\le4098\,\E\frac1{L+1}\le4098/((m+1)p)<917\,952/(5n)$ as in the proof above. The first edition used $p=10/63$ here, giving $1\,032\,696/(5n)$.

\paragraph{Parity of $a_2$ and the Arf invariant.}
The residue of $a_2(K)$ modulo two is the Arf invariant of $K$ \cite[p.~260, corollary to Theorem~10.3]{kauffman}. Indeed Murasugi \cite{murasugi} proved that the Arf invariant vanishes if and only if $\Delta_K(-1)\equiv\pm1\pmod 8$, and $\Delta_K(-1)=\nabla_K(2\sqrt{-1})=1-4a_2(K)+16a_4(K)-\cdots\equiv1-4a_2(K)\pmod 8$, where $\Delta_K$ is the Alexander polynomial and $\nabla_K$ the Conway polynomial. A count of \emph{odd} links on eight vertices gives both parities a probability bounded below. For blocks $i,j$ of four vertices as in Section~\ref{sec:changes} put $\Lambda_{ij}=\ell_{ij}\bmod2$, where $\ell_{ij}$ is the linking number of the two exchange cycles. Since switching a middle pair negates the exchange cycle, the matrix $\Lambda$ is determined by the revealed records and does not depend on the hidden middle orders.

\begin{theorem}\label{arf}
Let $n\ge16$, $m'=\lfloor n/16\rfloor$ and $t_k=\Pro\{\Bin(m'+k,1/9)\ge2k\}$ for $k\ge1$. For every tame embedding of $K_n$ and each $e\in\{0,1\}$,
\begin{equation}\label{arfbound}
 \Pro\{a_2(K)\equiv e\!\!\pmod 2\}\ \ge\ \frac18\Bigl(\frac{t_1}{2}+\frac{t_2}{4}+\sum_{j\ge2}\frac{t_{4j-2}}{2^{j+1}}\Bigr),
\end{equation}
and also
\begin{equation}\label{arfbound2}
 \Pro\{a_2(K)\equiv e\!\!\pmod 2\}\ \ge\ \frac1{16}\,\Pro\{\Bin(\lfloor n/8\rfloor,1/9)\ge2\}.
\end{equation}
The right side of \eqref{arfbound} is nondecreasing in $n$ and tends to $1/8$. It exceeds $1/16$ for $n\ge416$, $9.24\%$ for $n\ge1000$, $10\%$ for $n\ge1488$, $12\%$ for $n\ge4096$ and $12.48\%$ for $n\ge10^4$. Consequently $p_*(K)$ is at most one minus the right side of \eqref{arfbound}, at least this proportion of the Hamiltonian cycles has odd $a_2$ and is therefore knotted, and at least this proportion has even $a_2$.
There is also a uniform limit. For $L=\log n\ge80\,000$ we have
\begin{equation}\label{eq:paritylimit}
 \left|\Pro\{a_2(K)\equiv e\!\!\pmod 2\}-\tfrac12\right|
               \le \exp(-n^{1/40}/640).
\end{equation}
\end{theorem}

The sum in \eqref{arfbound} is finite, since $t_k=0$ for $k>m'$. Put
\[
 \omega(0)=0,\qquad \omega(k)=\Bigl\lfloor\frac{\lfloor k/2\rfloor+1}{2}\Bigr\rfloor+1\quad(k\ge1).
\]
This function is nondecreasing with values $0,1,2,2,2,2,3,3,3,3,4,\ldots$. It increases by one exactly at $k=1$, at $k=2$ and at $k=4j-2$ for $j\ge2$, where it reaches $j+1$.

The count in the next lemma is that of Fleming and Mellor \cite[Proposition~9 and the proof of Theorem~2]{fm}, who showed by a similar argument, contracting an edge of $K_{4,4}$ where we delete one, that every spatial $K_{4,4}$ contains at least two pairs of disjoint four-cycles with odd linking number and every spatial $K_8$ at least $35$.

\begin{lemma}\label{oddquad}
On any eight vertices of a tame spatial complete graph take a uniform ordered sample and split it into two ordered quadruples. The two exchange cycles in \eqref{switch} have odd linking number with probability at least $1/9$.
\end{lemma}
\begin{proof}
As integral chains $D(a,b,c,d)=Q+2[bcd]$, where $Q=[ab]+[bd]+[dc]+[ca]$ is the oriented four-cycle $a\,b\,d\,c$. Hence $\lk(D,D')\equiv\lk(Q,Q')\pmod2$ by bilinearity. In $Q$ the pairs of opposite vertices are $\{a,d\}$ and $\{b,c\}$. A uniform order of a four-set therefore gives each of its three four-cycles with probability $1/3$, and $\{Q,Q'\}$ is uniform among the $35\cdot9=315$ unordered pairs of vertex-disjoint four-cycles on the eight vertices. We show that at least $35$ of these pairs have odd linking number.

Split the eight vertices into two four-sets $Y,Z$, in one of $35$ ways, and consider the complete bipartite graph $K_{4,4}$ on $Y\sqcup Z$. A pair of disjoint cycles in it consists of two four-cycles, each with two vertices on either side. There are $3\cdot3\cdot2=18$ such pairs, and each uses $8$ of the $16$ edges. For an edge $f$ the nine pairs avoiding $f$ are exactly the pairs of disjoint cycles of $K_{4,4}-f$, a graph of the Petersen family. In every spatial embedding of a graph of the Petersen family the sum of the linking numbers over all pairs of disjoint cycles is odd \cite[Theorem~1.1]{hn}. For $K_6$ this is the theorem of Conway and Gordon \cite{cg}; for the other six graphs, among them $K_{4,4}-f$, it was shown indirectly by Sachs \cite{sachs} and pointed out by Taniyama and Yasuhara \cite{ty}. So for each of the $16$ edges at least one pair avoiding it is odd. If $N$ of the $18$ pairs are odd, counting incidences gives $8N\ge16$, so $N\ge2$. A pair of disjoint four-cycles $y_1y_2y_3y_4$, $z_1z_2z_3z_4$ lies in exactly two of the $35$ graphs $K_{4,4}$, namely those with one side equal to $\{y_1,y_3,z_1,z_3\}$ or to $\{y_1,y_3,z_2,z_4\}$. Hence at least $35\cdot2/2=35$ pairs are odd.
\end{proof}

The parity statement for $K_{4,4}-f$ inside $K_8$ is also a formal consequence of the Conway--Gordon relation on the $28$ six-sets and of the relations $\sum_\phi\lk(\phi,T)\equiv0$, where $\phi$ runs over the four faces of a four-set disjoint from the triangle $T$. Write each four-cycle as a sum of two triangles modulo two. Gaussian elimination over $\F_2$ in the $280$ linking parities of disjoint triangles, with these $308$ relations of rank $190$, reduces each of the $35\cdot16=560$ sums to the constant one. We checked this by computer.

\begin{lemma}\label{arfpoly}
Code the hidden middle orders of the blocks by bits $x_i\in\F_2$. Then $F(x)=a_2(K_x)\bmod2$ is a polynomial over $\F_2$ of degree at most four. For blocks $i<j<k<l$ in traversal order the coefficient of $x_ix_jx_kx_l$ is $\Lambda_{ik}\Lambda_{jl}$, for every choice of the base point of the traversal. If some bits are fixed, the same holds for $F$ as a polynomial in the remaining bits.
\end{lemma}
\begin{proof}
The coefficient of $\prod_{i\in S}x_i$ in the algebraic normal form is the sum of $F$ over the points supported in $S$. This is the mixed difference of $a_2$ over the positions in $S$, reduced modulo two, with all other free bits zero. By Lemma~\ref{exchange} with the weight system of $a_2$, which is one on the crossing matching and zero on the other two, it vanishes for $|S|>4$ and equals $\ell_{ik}\ell_{jl}$ for $S=\{i<j<k<l\}$, whatever the choices at the other positions. The matching $\{ik,jl\}$ is invariant under cyclic rotation.
\end{proof}

\begin{lemma}\label{strictpairs}
Let $u,v\in\F_2^N$ and let $M$ be the symmetric matrix with zero diagonal and $M_{ab}=v_au_b$ for $a<b$. If there are indices $i_1<j_1<i_2<j_2<\cdots<i_k<j_k$ with $v_{i_s}=u_{j_s}=1$ for all $s$, then $\rank_{\F_2}M\ge2k$.
\end{lemma}
\begin{proof}
It suffices to show that the principal submatrix on these $2k$ indices is nonsingular. It has the same form, so let $N=2k$, $i_s=2s-1$ and $j_s=2s$. Let $Mt=0$ and put $\sigma(c)=\sum_{a<c}v_at_a$, $\rho(c)=\sum_{b>c}u_bt_b$. Row $c$ reads $u_c\sigma(c)+v_c\rho(c)=0$. We claim $\sigma(2s-1)=0$ for all $s$. This holds for $s=1$. If it holds for $s$, row $2s-1$ gives $\rho(2s-1)=0$ because $v_{2s-1}=1$. Hence $\rho(2s)=\rho(2s-1)+u_{2s}t_{2s}=t_{2s}$, while $\sigma(2s)=t_{2s-1}$. Row $2s$ gives $t_{2s-1}=v_{2s}t_{2s}$, and then $\sigma(2s+1)=t_{2s-1}+v_{2s}t_{2s}=0$. Thus $\rho(2s-1)=0$ and $t_{2s-1}=v_{2s}t_{2s}$ for every $s$. Now $\rho(2k-1)=t_{2k}$ gives $t_{2k}=t_{2k-1}=0$. Descending in $s$, the equation $0=\rho(2s-1)=t_{2s}+\sum_{b>2s}u_bt_b=t_{2s}$ gives $t_{2s}=t_{2s-1}=0$. So $t=0$.
\end{proof}

\begin{lemma}\label{quadbias}
Let $H$ be a polynomial of degree at most two over $\F_2$ in $N$ variables whose quadratic part is $\sum_{a<b}M_{ab}x_ax_b$, where $M$ is symmetric with zero diagonal and $\rank M\ge 2g$. Then $\Pro\{H=1\}\ge\frac12(1-2^{-g})$ for uniform $x$.
\end{lemma}
\begin{proof}
Since $H(x+t)+H(x)+H(t)+H(0)=x^{\mathsf T}Mt$,
\[
(\E(-1)^{H})^2=\E_{x,t}(-1)^{H(x)+H(x+t)}=\E_t\Bigl[(-1)^{H(t)+H(0)}\,\E_x(-1)^{x^{\mathsf T}Mt}\Bigr]\le\Pro\{Mt=0\}\le 4^{-g}.
\]
Hence $\Pro\{H=1\}=\frac12(1-\E(-1)^H)\ge\frac12(1-2^{-g})$.
\end{proof}

\begin{lemma}\label{arfcond}
Let $\mathcal A,\mathcal C,\mathcal B$ be disjoint sets of blocks such that, from a suitable base point, every block of $\mathcal A$ precedes every block of $\mathcal C$ and every block of $\mathcal C$ precedes every block of $\mathcal B$ in traversal order. Fix $h\in\F_2^{\mathcal A}$, $h'\in\F_2^{\mathcal B}$ and put $u_q=\sum_{i\in\mathcal A}h_i\Lambda_{iq}$, $v_q=\sum_{j\in\mathcal B}h'_j\Lambda_{qj}$ for $q\in\mathcal C$. Suppose $\mathcal C$ contains blocks $w_1<w_1'<w_2<w_2'<\cdots<w_k<w_k'$ with $v_{w_s}=u_{w'_s}=1$ for all $s$. Then, for every fixed choice at all other blocks and uniform bits on $\mathcal A\cup\mathcal C\cup\mathcal B$,
\[
   \Pro\{a_2(K)\equiv e\!\!\pmod2\}\ \ge\ \tfrac18\bigl(1-2^{-k}\bigr)\qquad(e=0,1).
\]
\end{lemma}
\begin{proof}
Let $k\ge1$, so that $h\ne0$ and $h'\ne0$. Write $F(y,x,z)$ for the polynomial of Lemma~\ref{arfpoly} with $y\in\F_2^{\mathcal A}$, $x\in\F_2^{\mathcal C}$, $z\in\F_2^{\mathcal B}$. Put $G(y,x,z)=F(y,x,z)+F(y+h,x,z)$ and $H(y,x,z)=G(y,x,z)+G(y,x,z+h')$. The points $(y,x,z)$ and $(y+h,x,z)$ form a pair on which $G$ is constant. If $G=1$ there, exactly one of the two points has $F=e$. Thus $\Pro\{F=e\}\ge\frac12\Pro\{G=1\}$. In the same way $\Pro\{G=1\}\ge\frac12\Pro\{H=1\}$.

Expand $F=\sum c_{\alpha\eta\delta}\,y^\alpha z^\eta x^\delta$ over monomials with $|\alpha|+|\eta|+|\delta|\le4$. The double difference replaces $y^\alpha z^\eta$ by $\bigl((y+h)^\alpha+y^\alpha\bigr)\bigl((z+h')^\eta+z^\eta\bigr)$, which vanishes unless $\alpha$ and $\eta$ are both nonempty. Hence for fixed $(y,z)$ the polynomial $H$ has degree at most two in $x$, and a monomial $x_qx_{q'}$ arises only from $|\alpha|=|\eta|=1$, where $(y_i+h_i)+y_i=h_i$. For $q<q'$ in $\mathcal C$, $i\in\mathcal A$ and $j\in\mathcal B$ the traversal order is $i<q<q'<j$. By Lemma~\ref{arfpoly} the coefficient of $x_qx_{q'}$ in $H$ is therefore
\[
  \sum_{i\in\mathcal A}\sum_{j\in\mathcal B}h_ih'_j\,\Lambda_{iq'}\Lambda_{qj}=v_q\,u_{q'} ,
\]
independently of $(y,z)$. By Lemma~\ref{strictpairs} the quadratic part has rank at least $2k$, and Lemma~\ref{quadbias} gives $\Pro_x\{H=1\}\ge\frac12(1-2^{-k})$ for every $(y,z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arf}]
\emph{A count of alternating successes.} For $\theta,\theta'\in\{0,1\}^{m'}$ let $\nu(\theta,\theta')$ be the largest $s$ for which there are indices $i_1\le j_1<i_2\le j_2<\cdots<i_s\le j_s\le m'$ with $\theta_{i_t}=\theta'_{j_t}=1$ for all $t$. It is nondecreasing in $\theta$ and $\theta'$. It is attained by the greedy choice $i_1=\min\{i:\theta_i=1\}$, $j_1=\min\{j\ge i_1:\theta'_j=1\}$, $i_{t+1}=\min\{i>j_t:\theta_i=1\}$, $j_{t+1}=\min\{j\ge i_{t+1}:\theta'_j=1\}$, because by induction on $t$ the greedy $j_t$ is at most the $j_t$ of any other such chain. Let $\xi_1,\xi_1',\xi_2,\xi_2',\ldots$ be independent Bernoulli variables with mean $1/9$ and $\nu^*=\nu\bigl((\xi_i)_{i\le m'},(\xi'_i)_{i\le m'}\bigr)$. The greedy search in the infinite sequences inspects each variable at most once. It uses $G_1$ variables $\xi$ to find $i_1$, then $G_2$ variables $\xi'$, starting with $\xi'_{i_1}$, to find $j_1$, then $G_3$ variables $\xi$, starting with $\xi_{j_1+1}$, and so on, where $G_1,G_2,\ldots$ are independent geometric variables with parameter $1/9$. So $j_k=G_1+\cdots+G_{2k}-k$, and $\nu^*\ge k$ exactly when $j_k\le m'$, that is, when the $2k$th success of a Bernoulli sequence occurs among the first $m'+k$ trials. Hence $\Pro\{\nu^*\ge k\}=t_k$. Summation by parts gives
\[
  \E\bigl[1-2^{-\omega(\nu^*)}\bigr]=\sum_{k\ge1}\bigl(2^{-\omega(k-1)}-2^{-\omega(k)}\bigr)t_k
     =\frac{t_1}{2}+\frac{t_2}{4}+\sum_{j\ge2}\frac{t_{4j-2}}{2^{j+1}} .
\]
As $\nu^*$ is nondecreasing in $m'$ and tends to infinity almost surely, this is nondecreasing in $m'$ and tends to one.

\emph{The experiment.} Take a uniform ordering and its first $4m'$ blocks of four. In traversal order name them
\[
   P_1,\ldots,P_{m'},\quad q_1,q_1',q_2,q_2',\ldots,q_{m'},q_{m'}',\quad P_1',\ldots,P_{m'}' .
\]
Reveal the records of these blocks and the order of all other vertices. The hidden middle orders are independent fair bits. Let $\theta_i=\Lambda_{q_iP_i'}$ and $\theta'_i=\Lambda_{q_i'P_i}$, read as elements of $\{0,1\}$. Expose the pairs of blocks in the order $(q_1,P_1'),(q_1',P_1),(q_2,P_2'),\ldots$. These $2m'$ pairs are disjoint. Given the earlier pairs, the eight labels of the next pair are uniformly ordered on their underlying set, so by Lemma~\ref{oddquad} each indicator has conditional mean at least $1/9$ given the earlier ones. As in the proof of Proposition~\ref{finiteprop}, the sequence $\theta_1,\theta'_1,\theta_2,\theta'_2,\ldots$ can be coupled with $\xi_1,\xi'_1,\ldots$ so that $\theta_i\ge\xi_i$ and $\theta'_i\ge\xi'_i$. Then $\nu:=\nu(\theta,\theta')\ge\nu^*$. Let $i_1\le j_1<\cdots<i_{\nu}\le j_{\nu}$ be a chain for $(\theta,\theta')$. The block $q_i$ precedes $q_j'$ exactly when $i\le j$. So the blocks $q_{i_1}<q'_{j_1}<q_{i_2}<q'_{j_2}<\cdots<q_{i_\nu}<q'_{j_\nu}$ are distinct and in traversal order.

\emph{Choice of directions.} Assume $\nu\ge1$. Let $\mathcal A=\{P_{j_s}\}$, $\mathcal B=\{P'_{i_s}\}$, $1\le s\le\nu$, and let $\mathcal C$ consist of all $q_i,q_i'$. For $h\in\F_2^{\mathcal A}$ the map $h\mapsto u_{q'_{j_s}}=\sum_th_t\Lambda_{P_{j_t}q'_{j_s}}$ is a nonzero linear functional, because the coefficient of $h_s$ is $\theta'_{j_s}=1$. Averaging over the $2^\nu$ vectors $h$, the mean number of $s$ with $u_{q'_{j_s}}=1$ is $\nu/2$, and $h=0$ contributes zero. So some $h$ gives a set $T$ of more than $\nu/2$, hence at least $\lfloor \nu/2\rfloor+1$, such indices. The same argument for $h'\in\F_2^{\mathcal B}$ and the functionals $h'\mapsto v_{q_{i_s}}$, $s\in T$, whose coefficient of $h'_s$ is $\theta_{i_s}=1$, gives $h'$ with $v_{q_{i_s}}=1$ for at least $\lfloor |T|/2\rfloor+1\ge\omega(\nu)$ indices $s\in T$. The vectors $h,h'$ depend only on the revealed data. Lemma~\ref{arfcond}, applied to these $\omega(\nu)$ pairs conditionally on the revealed data and on the bits outside $\mathcal A\cup\mathcal C\cup\mathcal B$, shows that the conditional probability of each parity of $a_2(K)$ is at least $\frac18(1-2^{-\omega(\nu)})$. This also holds when $\nu=0$. Since $\omega$ is nondecreasing and $\nu\ge\nu^*$, taking expectations proves \eqref{arfbound}.

\emph{The second bound.} Take $2m$ blocks, $m=\lfloor n/8\rfloor$, paired as in Proposition~\ref{finiteprop}, and call a trial successful when $\Lambda_{i,m+i}=1$. The number of successes dominates $\Bin(m,1/9)$ by Lemma~\ref{oddquad}. For two successes $i<j$ apply Lemma~\ref{arfcond} with $\mathcal A=\{i\}$, $\mathcal C=\{j,m+i\}$, $\mathcal B=\{m+j\}$, $h=h'=1$ and $k=1$. Here $v_j=\Lambda_{j,m+j}=1$ and $u_{m+i}=\Lambda_{i,m+i}=1$.

\emph{Numerical values.} The right side of \eqref{arfbound} depends only on $m'$. Summation with sixty digits gives $0.06109\ldots$ at $m'=25$ and $0.06297\ldots$ at $m'=26$, then $0.09249\ldots$ at $m'=62$, $0.09998\ldots$ at $m'=92$ and $0.10022\ldots$ at $m'=93$, $0.11996\ldots$ at $m'=255$ and $0.12001\ldots$ at $m'=256$, and $0.12480\ldots$ at $m'=586$. This proves the finite estimates. The proof of \eqref{eq:paritylimit} in Section~\ref{sec:conway} uses the rank theorem of Section~\ref{sec:rank}.
\end{proof}

\begin{remark}\label{arfsharp}
The constant $1/8$ is the limit of this argument. Lemma~\ref{arfcond} is sharp for every $k$ as a statement about polynomials with the quartic coefficients of Lemma~\ref{arfpoly}. The polynomial $F=yz\sum_{1\le s\le t\le k}x_{2s-1}x_{2t}$ in the ordered variables $y,x_1,\ldots,x_{2k},z$ has these coefficients for the matrix $\Lambda$ with $\Lambda_{y,x_{2t}}=\Lambda_{x_{2s-1},z}=1$ and all other entries zero, and it equals one with probability exactly $\frac18(1-2^{-k})$. For straight embeddings \eqref{residue} with $q=2$ shows that both parities have probability $1/2+o(1)$, with constants that are not explicit. Equation~\eqref{eq:paritylimit} settles the question for every tame embedding, which was open in the first edition. The best constant in Lemma~\ref{oddquad} is still unknown.
\end{remark}

The table gives rigorous lower bounds, rounded down to five decimal places in percent. The second column is $\E[1-\beta(X)]$ from \eqref{finite}. The third is the larger of \eqref{arfbound} and \eqref{arfbound2}, a lower bound for the probability of each value of the Arf invariant. The fourth is the resulting lower bound for the knotted fraction, the larger of the second and third columns. The third column is the larger of the two precisely for $416\le n\le3151$. Hirano's bound is $0.11904\%$ throughout. A positive proportion of Hamiltonian cycles with odd $a_2$ was known before: according to the introduction of \cite{mn}, the cycles counted in \cite{blain}, at least $(n-1)!/7!$ for $n\ge9$, a fraction $1/2520$, have odd $a_2$. Hirano's larger count $3(n-1)!/7!$, a fraction $1/840$, is stated for knotted cycles \cite{hirano}. The third column is larger than $1/2520$ for all $n\ge16$. For $16\le n\le23$ it equals $1/1296$ and lies between these two fractions, and from $n=24$ on it is larger than both.

For $n\ge9$ the parity argument behind these counts also gives the fraction $1/840$ for each of the two parities. In every spatial $K_7$ an odd number of Hamiltonian cycles has odd $a_2$ \cite{cg}. The edges lying in an odd number of these cycles form a graph with an odd number of edges and all degrees even, so there are at least three of them. Fix a path $P$ through $n-7$ of the vertices and consider the $K_7$ on the other seven. Replace one of these edges by $P$, in either direction, joined to the ends of the edge. This gives a new spatial $K_7$, in which again an odd number of Hamiltonian cycles has odd $a_2$. The cycles that avoid the edge are unchanged, and an even number of them has odd $a_2$. So an odd number of those that contain $P$ has odd $a_2$. An edge of $K_7$ lies in $5!=120$ Hamiltonian cycles, so the number of those that contain $P$ and have even $a_2$ is odd as well. Since $n-7\ge2$, the three edges and two directions give six disjoint families of Hamiltonian cycles of $K_n$. Thus $P$ lies in at least six Hamiltonian cycles of $K_n$ of each parity. There are $n!/(2\cdot7!)$ such paths, and each Hamiltonian cycle contains $n$ of them. This gives at least $3(n-1)!/7!$ cycles of each parity. For $16\le n\le23$ the third column is weaker than this elementary bound, and from $n=24$ on it is stronger.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Vertices & Proposition~\ref{finiteprop} & Theorem~\ref{arf} & Knotted fraction\\
\midrule
$16$    & $0.19929\%$  & $0.07716\%$  & $0.19929\%$ \\
$32$    & $0.93014\%$  & $0.39723\%$  & $0.93014\%$ \\
$64$    & $2.70144\%$  & $1.37819\%$  & $2.70144\%$ \\
$120$   & $4.85708\%$  & $3.17935\%$  & $4.85708\%$ \\
$200$   & $5.95578\%$  & $4.89327\%$  & $5.95578\%$ \\
$400$   & $6.24602\%$  & $6.12451\%$  & $6.24602\%$ \\
$1000$  & $6.25033\%$  & $9.24912\%$  & $9.24912\%$ \\
$2000$  & $8.07697\%$  & $10.71111\%$  & $10.71111\%$ \\
$5000$  & $14.45106\%$  & $12.21140\%$  & $14.45106\%$ \\
$10^4$  & $17.58672\%$  & $12.48642\%$  & $17.58672\%$ \\
$10^5$  & $72.01659\%$  & $12.49999\%$  & $72.01659\%$ \\
$10^6$  & $91.15435\%$  & $12.49999\%$  & $91.15435\%$ \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{An explicit variance bound.}
The estimates in Proposition~\ref{finiteprop} concern the largest atom. The same exchange formula gives an explicit lower bound of the correct order $n^4$ for the \emph{variance} of $a_2$ over the Hamiltonian cycles of an arbitrary spatial complete graph. It uses the fourth mixed differences at all quadruples of blocks, not only at pairwise disjoint quadruples, and blocks of any length. Put
\[
   h(b)=\frac{b(b-3)}{b-2}=b-1-\frac2{b-2}\qquad(b\ge3),
\]
and write $e_4$ for the fourth elementary symmetric polynomial.

\begin{theorem}\label{varbound}
Let $n\ge16$, let $K$ be a uniform Hamiltonian cycle in a tame embedding of $K_n$ and $A=a_2(K)$. For all integers $m\ge4$ and $b_1,\ldots,b_m\ge4$ with $b_1+\cdots+b_m\le n$,
\begin{equation}\label{varineq}
   \Var(A)\ \ge\ \frac{1}{8100}\,e_4\bigl(h(b_1),\ldots,h(b_m)\bigr)
       =\frac1{8100}\sum_{i<j<k<l}h(b_i)h(b_j)h(b_k)h(b_l).
\end{equation}
Let $V_n$ be the maximum of the right hand side over all such $m$ and $b_1,\ldots,b_m$. Then $\E(A-t)^2\ge\Var(A)\ge V_n$ for every real $t$, and
\begin{equation}\label{varcases}
\begin{gathered}
  V_n\ge\frac{4}{2025}\binom{\lfloor n/4\rfloor}{4}\quad(n\ge16),
  \qquad
  V_n\ge\frac{n^4}{194\,400}\Bigl(1-\frac{18}{\sqrt n}\Bigr)\quad(n\ge144),\\
  V_n\ge\frac{n^4}{388\,800}\quad(n\ge1296).
\end{gathered}
\end{equation}
\end{theorem}

Here $194\,400=24\cdot90^2$. The middle estimate says something only for $n>324$. For straight embeddings $\E A^2\ll n^4$ by Section~\ref{sec:sharp}, so the order $n^4$ cannot be improved.

\begin{corollary}\label{spread}
Put $s_n=\sqrt{V_n}$. In every tame embedding of $K_n$, $n\ge16$:
\begin{enumerate}
\item for every real $t$ some Hamiltonian cycle has $|a_2-t|\ge s_n$, in particular some Hamiltonian cycle has $|a_2|\ge\lceil s_n\rceil$;
\item two Hamiltonian cycles have second Conway coefficients differing by at least $\lceil2s_n\rceil$;
\item some Hamiltonian cycle has minimum crossing number at least $\bigl\lceil\sqrt{8\lceil s_n\rceil}\,\bigr\rceil$.
\end{enumerate}
For $n\ge1296$ one has $s_n\ge n^2/624$, so some Hamiltonian cycle has $|a_2|\ge n^2/624$ and crossing number at least $n/9$.
\end{corollary}
\begin{proof}
A random variable with $\E(A-t)^2\ge s_n^2$ satisfies $|A-t|\ge s_n$ with positive probability, and $a_2$ is an integer. A variable with values in $[a,b]$ has variance at most $(b-a)^2/4$. This gives the first two items. Polyak and Viro \cite[Theorem~1.E]{pv2} proved $|a_2(\mathcal K)|\le\lfloor\operatorname{cr}(\mathcal K)^2/8\rfloor$ for every knot $\mathcal K$, which gives the third. For $n\ge1296$ we have $V_n\ge n^4/388\,800$ by \eqref{varcases}, and $\sqrt{388\,800}<624$, $\sqrt{8/624}>1/9$.
\end{proof}

The same statements hold with $s_n$ replaced by the square root of the right hand side of \eqref{varineq} for any admissible blocks. Evaluating \eqref{varineq} for nearly equal blocks shows that $s_n\ge n^2/624$ already for $259\le n<1296$, and that $\lceil s_n\rceil\ge2$ from $n=38$ on. For $n\le37$ the first item gives only $|a_2|\ge1$, which is already contained in Proposition~\ref{finiteprop}.

\paragraph{Earlier results.}
Flapan \cite[Theorem~3]{flapan} proved that every embedding of $K_{2p(15p-9)}$ contains a cycle with $|a_2|\ge M$ whenever $p\ge4\sqrt M$. That guarantee starts at $408$ vertices and grows linearly in the number of vertices. Shirai and Taniyama \cite[Theorem~5 and Corollary~6]{st} obtained quadratic growth. Every spatial $K_n$ with $n\ge96\sqrt M$ contains a cycle with $|a_2|\ge M$, and $n=48\sqrt M$ suffices when $M$ is a power of four; see \cite[Remark~4.7]{mn2}, where it is pointed out that this cycle is not known to be Hamiltonian. For straight embeddings Morishita and Nikkuni proved that the sum of $a_2$ over the Hamiltonian cycles is $\frac12(n-5)!\bigl(\sum\lk^2-\binom{n-1}5\bigr)$, where $\sum\lk^2\ge\binom n6$ is the sum over the pairs of disjoint triangles \cite[Theorem~1.6, Corollary~1.7]{mn}. So the mean of $a_2$ over the Hamiltonian cycles is at least $(n-5)(n-6)/720$, and some Hamiltonian cycle has $a_2\ge(n-5)(n-6)/720$ \cite[Corollary~4.5]{mn2}. For straight embeddings Corollary~\ref{spread} thus changes only the constant, from $1/720$ to $1/624$ for $n\ge259$ and to $1/441$ in the limit; with nearly equal blocks it is the weaker statement for $n\le103$, and it gives $|a_2|$ and not the sign. Even for straight embeddings we know of no earlier lower bound for the variance. For general embeddings the identity \cite[Theorem~1.3]{mn} contains the additional term $(n-5)!\sum a_2$ over the five-cycles and gives no bound for Hamiltonian cycles alone. Indeed, tie a local knot with second coefficient $w_e$ into every edge $e$. No linking number changes, $a_2$ of a cycle changes by the sum of $w_e$ over its edges, and the mean over the Hamiltonian cycles changes by $\frac2{n-1}\sum_ew_e$, so it can be brought into $[-\frac1{n-1},\frac1{n-1}]$. Theorem~\ref{varbound} is not affected by such changes. Nikkuni \cite[Theorem~1.3]{nikconv} determined exactly which integers occur as the sum of $a_2$ over the Hamiltonian cycles of a spatial $K_n$ for $n\ge7$. For embeddings that are not straight we know of no earlier bound of this kind for Hamiltonian cycles, and Corollary~\ref{spread} has $n^2/624$ in place of the $n^2/9216$ of \cite{st} for arbitrary cycles, or of $n^2/2304$ for the special values of $n$. The averaging in Lemma~\ref{linkavg} and in \eqref{sigmabar} below has a counterpart for cycles. Morishita and Nikkuni \cite[Theorem~1.5]{mn2} express the sum of the squared linking numbers over the pairs of disjoint cycles of lengths $p$ and $q$ with $p+q=n$ in a spatial $K_n$ through the sum over the pairs of disjoint triangles; Nikkuni \cite{nikshort} gave a short proof. With the theorem of Conway and Gordon this gives a mean square of at least $pq/90$ \cite[Corollaries~1.7 and~1.8]{mn2}, with the same constant $1/90$ as in \eqref{sigmabar}.

\paragraph{Chains.}
For a finite vertex set $S$ let $C_1(S)$ be the real vector space of $1$-chains of the complete graph on $S$. Fix one orientation of each edge. These oriented edges form a basis, and we use the inner product in which it is orthonormal. For a chain $z$ and an oriented edge $e$ write $z_e$ for the coefficient, with $z_{-e}=-z_e$. Let $Z_1(S)=\ker\partial$ be the cycle space. Its dimension is $\binom{|S|}2-(|S|-1)=\binom{|S|-1}{2}$. The symmetric group of $S$ acts on $C_1(S)$ by isometries preserving $Z_1(S)$. A triangle means the cycle of a three-element subset with one of its two orientations.

\begin{lemma}\label{iso}
Let $|S|=b\ge3$ and $z\in Z_1(S)$.
\begin{enumerate}
\item $\sum_T\langle T,z\rangle^2=b\,|z|^2$, the sum being over the $\binom b3$ triangles in $S$.
\item If $u$ is a random element of $Z_1(S)$ with finitely many values whose law is invariant under the symmetric group of $S$, then $\E\langle u,z\rangle^2=\E|u|^2\,|z|^2/\binom{b-1}{2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For oriented edges $e,e'$ with exactly one common vertex put $\varepsilon(e,e')=1$ if the head of one is the tail of the other and $\varepsilon(e,e')=-1$ otherwise. Reversing one edge changes the sign of $\varepsilon(e,e')$, so $\varepsilon(e,e')z_ez_{e'}$ does not depend on the orientations. Let $\Sigma(z)$ be its sum over ordered pairs of distinct edges with a common vertex. The inner product $\langle\partial e,\partial e'\rangle$ is $2$ if $e=e'$, $-\varepsilon(e,e')$ if the edges share one vertex and $0$ if they are disjoint. Hence, for a cycle,
\begin{equation}\label{cyc}
   0=|\partial z|^2=2|z|^2-\Sigma(z).
\end{equation}

(1) We have $\sum_T\langle T,z\rangle^2=\sum_{e,e'}z_ez_{e'}\sum_TT_eT_{e'}$. An edge lies in $b-2$ triangles. Two edges with one common vertex lie in exactly one triangle $T$, and $T_eT_{e'}=\varepsilon(e,e')$ for either orientation of $T$. Disjoint edges lie in no triangle. The sum is $(b-2)|z|^2+\Sigma(z)=b|z|^2$ by \eqref{cyc}.

(2) Let $M(e,e')=\E u_eu_{e'}$ for oriented edges, so $M(-e,e')=-M(e,e')$ and $M(\pi e,\pi e')=M(e,e')$ for every permutation $\pi$ of $S$. All oriented edges are equivalent under permutations, so $M(e,e)=\mu$ is constant. If $e,e'$ are disjoint, the transposition of the endpoints of $e$ reverses $e$ and fixes $e'$, so $M(e,e')=-M(e,e')=0$. Permutations act transitively on ordered triples of distinct vertices $(x,y,w)$, so $M$ has a constant value $\mu'$ on the pairs $e=(x,y)$, $e'=(y,w)$. By the symmetry of $M$ and the sign rule, $M(e,e')=\mu'\,\varepsilon(e,e')$ for all pairs with one common vertex. Therefore
\[
  \E\langle u,z\rangle^2=\sum_{e,e'}M(e,e')z_ez_{e'}=\mu|z|^2+\mu'\,\Sigma(z)=(\mu+2\mu')|z|^2
\]
by \eqref{cyc}. Since $u$ lies in $Z_1(S)$, summing this over an orthonormal basis of $Z_1(S)$ gives $\E|u|^2=(\mu+2\mu')\binom{b-1}2$.
\end{proof}

\begin{lemma}\label{linkavg}
Let $S,S'$ be disjoint vertex sets of a tame spatial complete graph, of sizes $b,b'\ge4$. Order $S$ uniformly at random as $a,x_1,\ldots,x_{b-2},d$. Let $P$ be the path through these vertices in this order, $\bar P$ the average of the $(b-2)!$ paths from $a$ to $d$ through the same middle vertices in all orders, and $u=P-\bar P$. Define $v$ in the same way from an independent uniform ordering of $S'$. Then $u\in Z_1(S)$, $v\in Z_1(S')$ and
\begin{equation}\label{linkavgeq}
  \E\,\lk(u,v)^2=\frac{4\,h(b)\,h(b')}{b(b-1)(b-2)\,b'(b'-1)(b'-2)}
      \sum_{T\subset S,\ T'\subset S'}\lk(T,T')^2 ,
\end{equation}
the sum being over all triangles in $S$ and in $S'$. Linking numbers are those of the images in the embedding. The images of the complete graphs on $S$ and on $S'$ are disjoint, so the linking number is a bilinear form on integral cycles, and we extend it to cycles with real coefficients.
\end{lemma}
\begin{proof}
All the paths have boundary $d-a$, so $u$ is a cycle. Fix $a,d$. The path $P$ has $b-1$ edges, so $|P|^2=b-1$. In $\bar P$ each edge from $a$ to a middle vertex and each edge from a middle vertex to $d$ has coefficient $1/(b-2)$. An edge between two middle vertices is traversed in each direction by the same number of orders and has coefficient zero. Thus $|\bar P|^2=2/(b-2)$ and, since $\bar P$ is the mean of $P$,
\[
   \E|u|^2=\E|P|^2-|\bar P|^2=b-1-\frac2{b-2}=h(b).
\]
The law of $u$ is invariant under permutations of $S$. The linking number is a bilinear form $\lambda$ on $Z_1(S)\times Z_1(S')$. Choose orthonormal bases $(z_p)$ and $(z'_q)$ of the two cycle spaces. For fixed $v$ the functional $\lambda(\cdot,v)$ is $\langle\cdot,w\rangle$ with $w\in Z_1(S)$ and $|w|^2=\sum_p\lambda(z_p,v)^2$. Applying Lemma~\ref{iso}(2) first to $u$ and then, for each $p$, to $v$ gives
\[
   \E\lambda(u,v)^2=\frac{h(b)\,h(b')}{\binom{b-1}2\binom{b'-1}2}\sum_{p,q}\lambda(z_p,z'_q)^2 .
\]
Applying Lemma~\ref{iso}(1) twice in the same way gives $\sum_{T,T'}\lambda(T,T')^2=bb'\sum_{p,q}\lambda(z_p,z'_q)^2$. Eliminate the sum over $p,q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{varbound}]
\emph{The experiment.} Take a uniform ordering $v_1,\ldots,v_n$ of the vertices and let $K$ be the cycle through them in this order. This is a uniform Hamiltonian cycle. Cut the first $b_1+\cdots+b_m$ places into consecutive blocks of lengths $b_1,\ldots,b_m$. Let the record $R$ consist of the first vertex $a_i$, the last vertex $d_i$ and the unordered set of the $b_i-2$ middle vertices of each block, together with the order of the vertices outside the blocks. Given $R$, the orders $x_1,\ldots,x_m$ of the middle sets are independent and uniform, and $A=F(x_1,\ldots,x_m)$ for a function $F$ depending on $R$. Write $P_i^{x}$ for the arc of block $i$ from $a_i$ to $d_i$ with middle order $x$. Blocks are vertex disjoint, so arcs of different blocks are disjoint, and Lemma~\ref{exchange} applies with any two orders of a block as the two alternatives. Since $\Var(A)\ge\E\Var(A\mid R)$, it suffices to bound the conditional variance. Fix $R$.

\emph{Orthogonal components.} Let $E_i$ be the operator averaging a function of $(x_1,\ldots,x_m)$ over $x_i$. These are commuting orthogonal projections in $L^2$ of the product measure. For $S\subset\{1,\ldots,m\}$ put $\Pi_S=\prod_{i\in S}(I-E_i)\prod_{i\notin S}E_i$. Expanding $\prod_i\bigl((I-E_i)+E_i\bigr)=I$ shows that the $\Pi_S$ are mutually orthogonal projections with sum $I$, and $\Pi_\varnothing F=\E F$. Therefore
\begin{equation}\label{anova}
   \Var(A\mid R)=\sum_{S\ne\varnothing}\|\Pi_SF\|^2\ \ge\ \sum_{|S|=4}\|\Pi_SF\|^2 .
\end{equation}
Let $x'$ be an independent copy of $x$. Since
\[
  (I-E_i)G(x)=\E_{x'_i}\bigl[G(x)-G(x\text{ with }x_i\text{ replaced by }x_i')\bigr],
\]
we get
\[
  \Pi_SF(x)=\E_{x'}\sum_{J\subset S}(-1)^{|S\setminus J|}F\bigl(x_J,x'_{\{1,\ldots,m\}\setminus J}\bigr).
\]

\emph{Four blocks.} Let $S=\{i<j<k<l\}$. For fixed $x,x'$ the inner sum is the fourth mixed difference of $a_2$ at the positions $i,j,k,l$, with alternatives $P_s^{x_s}$ and $P_s^{x'_s}$, the other blocks being fixed in the orders $x'$. It is zero if $x_s=x_s'$ for some $s\in S$. Otherwise, by Lemma~\ref{exchange} with the order-two weight system, which is one on the crossing matching and zero on the other two, it equals
\[
   \lk\bigl(P_i^{x_i}-P_i^{x_i'},\,P_k^{x_k}-P_k^{x_k'}\bigr)\;
   \lk\bigl(P_j^{x_j}-P_j^{x_j'},\,P_l^{x_l}-P_l^{x_l'}\bigr),
\]
whatever the choices at the other positions. This formula also covers the case of equal orders. Here the sign in Lemma~\ref{exchange} is used: the expression is averaged over $x'$ before it is squared, so the absolute value in the identity of Taniyama and Yasuhara \cite{ty} would not be enough at this point; see Remark~\ref{varsign}. The four orders $x'_i,x'_j,x'_k,x'_l$ are independent and the linking number is bilinear. Averaging over $x'$ gives
\[
   \Pi_SF(x)=\lk(u_i,u_k)\,\lk(u_j,u_l),\qquad u_s=P_s^{x_s}-\bar P_s ,
\]
where $\bar P_s$ is the average of $P_s^{y}$ over all orders $y$. The pairs $(x_i,x_k)$ and $(x_j,x_l)$ are independent, hence
\begin{equation}\label{topnorm}
   \|\Pi_SF\|^2=\E\bigl[\lk(u_i,u_k)^2\mid R\bigr]\;\E\bigl[\lk(u_j,u_l)^2\mid R\bigr].
\end{equation}

\emph{Averaging over the record.} Let $Y_s$ be the vertex set of block $s$. Given the sets $Y_1,\ldots,Y_m$, the orderings of the blocks are independent and uniform. The first factor in \eqref{topnorm} depends on the orderings of $Y_i,Y_k$ only and the second on those of $Y_j,Y_l$ only. By \eqref{topnorm} and Lemma~\ref{linkavg},
\[
   \E\bigl[\|\Pi_SF\|^2\bigm| Y_1,\ldots,Y_m\bigr]=G(Y_i,Y_k)\,G(Y_j,Y_l),
\]
where $G(Y,Y')$ denotes the right hand side of \eqref{linkavgeq} with $Y,Y'$ in place of $S,S'$. Now condition on $Y_j$, $Y_l$ and the union $U=Y_i\cup Y_k$. Then $(Y_i,Y_k)$ is a uniform split of $U$ into parts of sizes $b=b_i$ and $b'=b_k$. Put $N=b+b'$. For disjoint triangles $T,T'$ in $U$ the probability of $T\subset Y_i$, $T'\subset Y_k$ is
\[
   \binom{N-6}{b-3}\Big/\binom Nb=\frac{b(b-1)(b-2)\,b'(b'-1)(b'-2)}{N(N-1)\cdots(N-5)} ,
\]
and the same holds with $T,T'$ exchanged. For a six-element set $W$ let $\sigma(W)$ be the sum of $\lk(T,T')^2$ over its ten pairs of disjoint triangles. Every pair of disjoint triangles in $U$ lies in exactly one six-element subset. Since $N(N-1)\cdots(N-5)=720\binom N6$,
\begin{equation}\label{sigmabar}
  \E\bigl[G(Y_i,Y_k)\bigm| U,Y_j,Y_l\bigr]=\frac{8\,h(b_i)h(b_k)}{720\binom N6}\sum_{W\subset U}\sigma(W)
     =\frac{h(b_i)h(b_k)}{90}\,\bar\sigma(U),
\end{equation}
where $\bar\sigma(U)$ is the average of $\sigma(W)$ over the six-element subsets of $U$.

\emph{Conway--Gordon.} By \cite{cg} the sum of the ten linking numbers in every embedded $K_6$ is odd. So one of them is nonzero, $\sigma(W)\ge1$ for every $W$ and $\bar\sigma\ge1$. By \eqref{sigmabar}, $\E[G(Y_i,Y_k)\mid U,Y_j,Y_l]\ge h(b_i)h(b_k)/90$ for every value of the conditioning, and in the same way $\E\,G(Y_j,Y_l)\ge h(b_j)h(b_l)/90$. Since $G\ge0$,
\[
  \E\|\Pi_SF\|^2=\E\Bigl[G(Y_j,Y_l)\,\E\bigl[G(Y_i,Y_k)\bigm| U,Y_j,Y_l\bigr]\Bigr]\ge\frac{h(b_i)h(b_j)h(b_k)h(b_l)}{8100}.
\]
Summing over $S$ in \eqref{anova} proves \eqref{varineq}. Finally $\E(A-t)^2=\Var(A)+(\E A-t)^2$.

\emph{The cases in \eqref{varcases}.} For $n\ge16$ take $m=\lfloor n/4\rfloor$ blocks of length four. Then $h(4)=2$ and the bound is $16\binom m4/8100$. For $n\ge144$ take $m=\lceil\sqrt{n/2}\,\rceil\ge9$ blocks of length $b=\lfloor n/m\rfloor$. Then $m\le\sqrt{n/2}+1$, $n/m>15$ and $h(b)\ge b-2>n/m-3>0$. Using $\binom m4\ge(m^4/24)(1-6/m)$ and Bernoulli's inequality,
\[
  \binom m4h(b)^4\ge\frac{n^4}{24}\Bigl(1-\frac6m\Bigr)\Bigl(1-\frac{3m}n\Bigr)^4
     \ge\frac{n^4}{24}\Bigl(1-\frac6m-\frac{12m}n\Bigr)
     \ge\frac{n^4}{24}\Bigl(1-\frac{12\sqrt2}{\sqrt n}-\frac{12}{n}\Bigr),
\]
and $12\sqrt2+12/\sqrt n<18$ for $n\ge144$. For $n\ge1296$ we have $18/\sqrt n\le1/2$, which gives the last case.
\end{proof}

\begin{remark}\label{varsign}
The proof uses Lemma~\ref{exchange} in two ways: the fourth difference has the stated sign for all pairs of alternatives, and it does not depend on the unlisted blocks. Only the following weaker input is needed for \eqref{topnorm}: all fifth mixed differences vanish, and the fourth has absolute value $|\lk(D_i,D_k)\lk(D_j,D_l)|$. Indeed the first property gives $\Pi_JF=0$ for $|J|\ge5$, so for $|S|=4$ the component $\Pi_SF$ is the top component of $F$ as a function of the four blocks of $S$, for every choice at the other blocks. For a function of four independent variables, the mean square of the fourth difference between two independent copies is $16$ times the squared norm of the top component, because the sixteen terms are orthogonal. Since $P_s^{x_s}-P_s^{x_s'}=u_s-u_s'$ and $\E u_s=0$, one has $\E\lk(u_i-u_i',u_k-u_k')^2=4\,\E\lk(u_i,u_k)^2$, and \eqref{topnorm} follows again.
\end{remark}

\begin{remark}\label{varsharp}
The proof gives more than \eqref{varineq}. With $U_{ik}=Y_i\cup Y_k$ and $\bar\sigma$ as in \eqref{sigmabar},
\[
  \Var(A)\ \ge\ \E\sum_{|S|=4}\|\Pi_SF\|^2=\frac1{8100}\sum_{i<j<k<l}h(b_i)h(b_j)h(b_k)h(b_l)\,\E\bigl[\bar\sigma(U_{ik})\,\bar\sigma(U_{jl})\bigr],
\]
with equality in the second place. The only inequality used for this part of the variance is $\bar\sigma\ge1$. It is an equality when every six vertices carry exactly one pair of linked triangles, of linking number $\pm1$. This holds for vertices on the moment curve with straight edges: all six-point subsets have the same order type, and $\sigma=1$ for one of them. So the right hand side of \eqref{varineq} is exactly the four-block part of the variance of the moment-curve embedding. What is lost there is the contribution of the components $\Pi_SF$ with $|S|\le3$ and of the record, and at small sizes this is most of the variance: in samples of that embedding the ratio of the observed variance to $V_n$ was about $154$, $16$ and $6$ for $n=16,32,64$. These sampled values are not rigorous. Longer blocks help because a block of length $b$ has $(b-2)!$ alternatives instead of two: with blocks of four alone the constant $194\,400$ in \eqref{varcases} would be $3\,110\,400$.
\end{remark}

\paragraph{Numerical values.}
The table lists a block structure, the value $V$ of the right hand side of \eqref{varineq} for it and $s=\sqrt V$, rounded down, and the three guarantees of Corollary~\ref{spread} with $s$ in place of $s_n$, valid for \emph{every} tame embedding of $K_n$: the largest $|a_2|$, the spread $\max a_2-\min a_2$ and the largest minimum crossing number among the Hamiltonian cycles. The entry $18{\times}18+4{\times}19$ means eighteen blocks of length $18$ and four of length $19$. Entries written with a power of ten are rounded down to four digits. The last two columns are the earlier guarantees quoted above. The column \cite{st} is the largest $M$ for which the result of Shirai and Taniyama gives a cycle, not necessarily Hamiltonian, with $|a_2|\ge M$, that is the largest power of four not exceeding $n^2/2304$, and $0$ if there is none. The column \cite{mn2} is $\lceil(n-5)(n-6)/720\rceil$, the guarantee of Morishita and Nikkuni for $\max a_2$ over the Hamiltonian cycles of a \emph{straight} embedding. The explicit statements of Proposition~\ref{finiteprop} give little for these quantities: they imply only that $a_2$ is not constant on the Hamiltonian cycles for these $n$, that it takes at least four values at $n=10^5$ and at least twelve at $n=10^6$.
\begin{center}\footnotesize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}rlrrrrrrr@{}}
\toprule
$n$ & blocks & $V$ & $s$ & $|a_2|\ge$ & spread${}\ge$ & $\operatorname{cr}\ge$ & \cite{st} & \cite{mn2}\\
\midrule
16 & $4{\times}4$ & 0.001975 & 0.044 & 1 & 1 & 3 & 0 & 1\\
32 & $3{\times}6+2{\times}7$ & 0.3612 & 0.600 & 1 & 2 & 3 & 0 & 1\\
64 & $8{\times}8$ & 17.07 & 4.131 & 5 & 9 & 7 & 1 & 5\\
120 & $12{\times}10$ & 358.2 & 18.926 & 19 & 38 & 13 & 4 & 19\\
200 & $10{\times}13+5{\times}14$ & 3677 & 60.645 & 61 & 122 & 23 & 16 & 53\\
400 & $18{\times}18+4{\times}19$ & 76452 & 276.5 & 277 & 554 & 48 & 64 & 217\\
1000 & $36{\times}27+1{\times}28$ & $3.695\cdot10^{6}$ & 1922.4 & 1923 & 3845 & 125 & 256 & 1374\\
$10^4$ & $80{\times}83+40{\times}84$ & $4.654\cdot10^{10}$ & 215745 & 215746 & 431491 & 1314 & 16384 & 138737\\
$10^5$ & $100{\times}259+285{\times}260$ & $4.986\cdot10^{14}$ & $2.232\cdot10^{7}$ & $2.232\cdot10^{7}$ & $4.465\cdot10^{7}$ & 13366 & $4.194\cdot10^{6}$ & $1.388\cdot10^{7}$\\
$10^6$ & $818{\times}818+404{\times}819$ & $5.093\cdot10^{18}$ & $2.256\cdot10^{9}$ & $2.256\cdot10^{9}$ & $4.513\cdot10^{9}$ & 134371 & $2.684\cdot10^{8}$ & $1.388\cdot10^{9}$\\
\bottomrule
\end{tabular}
\end{center}
Exact values: $V=4/2025$, $903/2500$, $112000/6561$, $3301375/9216$ for $n=16,32,64,120$. The listed structures have nearly equal blocks using all $n$ vertices and the best number of blocks; an exhaustive search over all admissible block structures confirms that they attain $V_n$ for $16\le n\le44$. For comparison $n^2/441$, the limiting form of $s_n$, is $90.7$ at $n=200$ and $2267.5$ at $n=1000$.

Apart from the sign used in the proof of Theorem~\ref{varbound}, which Remark~\ref{varsign} shows how to avoid, this section needed only the degree bound of Lemma~\ref{exchange} and the absolute value, or the parity, of the fourth differences. The inverse-square proof for arbitrary edges will use the \emph{relative signs} of the fourth differences for different traversal orders.

\sect{Linking matrices of triangles}\label{sec:rank}

For disjoint vertex sets $U,V$, let $M(U,V)$ have rows indexed by triangles in $U$ and columns by triangles in $V$, with entries their linking numbers modulo two. Triangles on the same side may share vertices. Only a row and a column have to be disjoint. Write $r$ for the maximum of $\rank_{\F_2} M(U,V)$ over disjoint $U,V$.

\begin{theorem}\label{rank}
Every tame embedding of $K_n$ satisfies $n\le 12r+8$.
\end{theorem}
The constant $12$ in this rank bound is not optimized.

\begin{proof}
In this proof all arithmetic is in $\F_2$. Write $[T,U]$ for the linking of two disjoint cycles. Choose triangles $A_1,\ldots,A_r$ on one side and $B_1,\ldots,B_r$ on the other such that $M=([A_i,B_j])$ is invertible. Remove their vertices, at most $6r$ in all. For any two vertex-disjoint triangles $T,U$ in the remaining set,
\begin{equation}\label{schur}
            [T,U]=[T,B]\,M^{-1}[A,U].
\end{equation}
Indeed adjoining this row and column is admissible and cannot raise the rank. For $r=0$ interpret the right hand side as zero.

If fewer than six vertices remain the bound is immediate. Otherwise fix four of them in a set $Q$, fix a fifth $p$, and let $X$ consist of the other $h$ vertices. For a split $ij\mid kl$ of $Q$ into two pairs choose one order of the pairs. Define an $h$-by-$h$ matrix by
\[
             L_{xy}^{ij\mid kl}=[ijx,B]\,M^{-1}[A,kly],\qquad x,y\in X ,
\]
using a triple of letters for a triangle. This formula defines even the diagonal and has rank at most $r$. Only off the diagonal do we interpret it as $[ijx,kly]$.

For $x\ne y$ apply Conway--Gordon \cite{cg} to $Q\cup\{x,y\}$. Six of the ten partitions put $x$ and $y$ in different triangles. They contribute the $(x,y)$ entry of
\[
        \sum_{ij\mid kl}\bigl(L^{ij\mid kl}+(L^{ij\mid kl})^{\mathsf T}\bigr).
\]
The other four contribute $\sum_{i\in Q}[ixy,Q\setminus\{i\}]$. As edge chains,
\[
  ixy=ipx+ipy+pxy,\qquad \sum_{i\in Q}(Q\setminus\{i\})=0 .
\]
Thus their contribution is $u(x)+u(y)$ with $u(x)=\sum_{i\in Q}[ipx,Q\setminus\{i\}]$. All uses of bilinearity involve disjoint supports on opposite sides.

Both contributions vanish on the diagonal by their matrix definitions. Since the off-diagonal sum is one, the matrix with zeros on the diagonal and ones elsewhere has rank at most $6r+2$. Its rank is at least $h-1$, since adding the all-ones matrix gives the identity. Hence $n\le 6r+5+h\le12r+8$.
\end{proof}

\paragraph{An implication for random polygons.}
The estimate applies even to measures supported on very thin sets. Let $\mu$ be a Borel probability measure giving mass zero to each plane in $\R^3$. For directed edges $e=(x,y)$ and $e'=(x',y')$, set
\[
   \Lambda(e,e')=\E_{\rho,\rho'}\,\lk([xy\rho],[x'y'\rho']),
\]
where the triangles are straight and the auxiliary points have independent law $\mu$. Set the integrand to zero on exceptional degenerate or intersecting pairs, a null set for six independent points.

\begin{corollary}\label{infinite}
The integral operator with kernel $\Lambda$ on $L^2(\mu\otimes\mu)$ has infinite rank.
\end{corollary}
\begin{proof}
If its rank were $R$, its bounded kernel would agree almost everywhere with a sum of $R$ products $g_i(e)h_i(e')$. Sample $n>12R+8$ independent vertices. Almost surely they give a straight embedding, and the product expansion holds for every pair of edges with four distinct indices. This is a finite list of full-measure conditions. For disjoint triangles $T,U$,
\[
   \lk(T,U)=\sum_{e\in T,\,e'\in U}\Lambda(e,e')
\]
with edges oriented along the triangles. Use the same two auxiliary points in all terms before averaging. On each side the three triangles with a common auxiliary vertex sum to the original triangle as a chain. Every real linking matrix between disjoint vertex sets would therefore have rank at most $R$. Its entries are integers, so its rank modulo two is no larger, contradicting Theorem~\ref{rank}.
\end{proof}

\sect{Two order changes and four exchanges}\label{sec:order}

Set $N=\lfloor n/16\rfloor$. We work for sufficiently large $n$, enlarging absolute constants for smaller values. Take a uniform ordering and retain its first $4N$ ordered quadruples of vertices, with a tail of fewer than sixteen vertices. Denote the list of the first $3N$ quadruples by $U$, and the remaining $N$ quadruples by $V$. Write $\ell_{ij}=\lk(D_i,D_j)$ using the given internal orders. Independently shuffle $U$ and toss an independent fair bit in every quadruple of both lists, keeping the displayed internal order at one and exchanging the middle vertices at zero. These extra randomizations preserve the uniform law. Conditional on the two original lists and tail we shall estimate the largest atom over the extra randomizations alone.

For an ordered triple of distinct elements $a,b,c$ of $U$ and an element $d$ of $V$ put
\begin{equation}\label{detmatrix}
             C_{abc,d}=2(\ell_{ac}\ell_{bd}-\ell_{bc}\ell_{ad}).
\end{equation}
Give the rows the uniform law on ordered distinct triples and the columns the uniform law on $V$. The entries can be very large. Write $\nu_2(z)$ for the exponent of two in an integer $z\ne0$, and $\nu_2(0)=+\infty$.

\begin{lemma}\label{minor}
For every fixed $r\ge1$ there exist $\alpha,c_r>0$ such that, except with probability $O_r(e^{-c_r n})$ over the original lists, a matrix sampled using $r$ independent rows and $r$ independent columns satisfies
\[
                      \Pro\{\nu_2(\det A)\le 9r\}\ge\alpha.
\]
The displayed probability is conditional on the lists.
\end{lemma}
\begin{proof}
First replace the four exchange cycles in each entry by triangles and omit the factor two. Work modulo two. On any sufficiently large fixed set of vertices we can find an invertible $r$-by-$r$ matrix of this form, using $4r$ mutually vertex-disjoint triangles. To extend an invertible minor of size $j<r$, choose fresh triangles $a,c$ with odd linking by Conway--Gordon \cite{cg}. Vary $b,d$ over the two sides of the split supplied by Theorem~\ref{rank}, using the rows and columns of a triangle linking matrix of rank at least $r+1$ on unused vertices. The fresh entries as a matrix in $b,d$ have rank at least $r$ since they are this linking matrix plus a matrix of rank at most one. If no choice extended the minor, the Schur complement would express all fresh entries as the product of the new row against the old columns, the inverse old minor, and the old rows against the new column. This has rank at most $j$. The empty case gives rank zero. This proves the assertion by induction. We keep just one pair $b,d$ at this step. At most $12(r-1)+6+(12r+9)=24r+3$ vertices are needed at any step, including those already used. With $4r$ reserves for the expansion below, $40r+40$ suffice.

The determinant is multilinear in the $4r$ cycles, since each row uses its own three and each column uses its own fourth. Apply \eqref{switch} to four times each triangle, using a different reserved vertex for each. The sum of the resulting determinants, without the factor two in each entry, is $4^{4r}$ times an odd integer. At least one has valuation at most $8r$. Restoring the factor two adds $r$.

Under sampling of the indices, all $4r$ block indices are distinct except with probability $O(r^2/N)$ by the union bound. For any such choice the $16r$ vertex labels form a uniform injection. Sample first a uniform set of $40r+40$ vertices and then an injection into it. The preceding construction gives a positive lower bound depending only on $r$ for the chance of a suitable determinant. Thus the conditional probability of a good determinant, viewed as a function of the original permutation with indices sampled with replacement, has mean bounded below. Transposing two labels changes that probability by at most $4r/N=O_r(1/n)$, since a sampled minor must meet an affected block to change. Permutation concentration now gives the assertion.
\end{proof}

We recall the concentration estimate we use. If a statistic of a uniform permutation of $s$ labels changes by at most $b$ under a transposition, revealing the labels one by one gives martingale increments of absolute value at most $b$. Indeed completions for two possible next labels are paired by a transposition. The exponential moment bound for a centred variable in $[-b,b]$ is $\exp(t^2 b^2/2)$ by convexity and $\cosh x\le e^{x^2/2}$. Iteration and optimization give a one-sided tail at deviation $u$ of at most $\exp(-u^2/(2sb^2))$.

\paragraph{Differences of independent groups of variables.}
Write $e(x)=\exp(2\pi i x)$ and $\|x\|_{\mathbb T}$ for distance to the nearest integer. For a real function $F$ of $s$ independent random vectors, take two independent copies of each vector. Let $\partial_j$ take the first evaluation minus the second in vector $j$. Then
\begin{equation}\label{cs}
 \left|\E e(tF)\right|^{2^s}\le
 \E e\bigl(t\,\partial_1\cdots\partial_s F\bigr).
\end{equation}
Indeed square the modulus, use Cauchy--Schwarz to move the square inside the expectation over all but the first vector, and introduce the two copies. Repeat for each remaining vector, keeping the previous copies. Compare the decoupling of events in Costello, Tao and Vu \cite[Lemmas~4.7 and~6.3]{ctv} and the characteristic function argument for triangles in Gilmer and Kopparty \cite[Section~7]{gk}. Iterated versions for subgraph counts appear in \cite{berk,sahsaw}. A difference of two independent fair $\{0,1\}$ bits will be called a difference variable. Its characteristic function is $\cos^2(\pi t)$.

\begin{lemma}\label{trigap}
For each $\gamma>0$ there is $\epsilon>0$ such that for real $t_{abc}$ and independent difference variables in three disjoint groups,
\[
 \sum_{a,b,c}\|t_{abc}\|_{\mathbb T}^2\ge\gamma
 \quad\Longrightarrow\quad
 0\le\E e\left(\sum_{a,b,c}t_{abc}\xi_a\xi_b\xi_c\right)\le1-\epsilon.
\]
\end{lemma}
\begin{proof}
Averaging over any one group first gives a product of squared cosines. Hence deleting coordinates from that group can only increase the expectation, and it is nonnegative. Work with representatives in $[-1/2,1/2]$. Take $\tau=\min(\gamma,1/100)$. If an entry has square at least $\tau/2$, keep only that triple. The phase then has a uniform gap from one in expectation, since the product is nonzero with probability $1/8$. Otherwise bisect a nonsingleton coordinate set, retaining the half with larger sum of squares, until the total $S_0$ lies between $\tau/2$ and $\tau$. Such a step must be reached since the last singleton has smaller mass.

For the restricted real trilinear sum $Z$ one has $\E Z^2=S_0/8$ and $\E Z^4\le27(\E Z^2)^2$. For the latter, a linear sum has fourth moment at most three times its squared second moment by expansion. Condition on the other groups, then use the $L^2$ triangle inequality on the sum of squared coefficients and iterate. Thus
$\E[Z^2\mathbf1_{\{|Z|\le1/2\}}]\ge\E Z^2-4\E Z^4\ge \E Z^2/2$.
The inequality $1-\cos(2\pi x)\ge8x^2$ on $[-1/2,1/2]$ finishes the proof.
\end{proof}

\paragraph{A common conditional law at every scale.}
Fix the original lists and tail. Denote by $\phi(t)$ the conditional characteristic function $\E e(t a_2(K))$ over the shuffle and the internal bits. For independent difference variables $\xi_d$, $d\in V$, set
\[
    Y_{abc}=\sum_{d\in V} C_{abc,d}\xi_d .
\]
For an integer $L$ between $1$ and $N/2$ put $k=\lfloor N/L\rfloor$ and $M=\lfloor k^{3/2}\rfloor$. Fix $0<\eta<1$ and define
\[
 p_L(t)=\Pro_{\xi}\left\{
     \Pro_{abc}\{\|tY_{abc}\|_{\mathbb T}\le1/(4M)\}\ge1-\eta
                       \right\}
\]
where $abc$ is a uniform row of the full matrix \eqref{detmatrix}.

\begin{lemma}\label{orderbound}
For each such $\eta$ there is a $c_\eta>0$ depending only on $\eta$ such that, for every choice of the lists and tail, every real $t$ and every integer $1\le L\le N/2$,
\[
             |\phi(t)|^{64}\le p_L(t)+2\exp(-c_\eta L).
\]
\end{lemma}
\begin{proof}
Start with the uniform shuffle of $U$. Divide the first $3kL$ blocks into $L$ consecutive groups, each consisting of three lists $A_i,B_i,C_i$ of length $k$ in this order. The subscript on $C_i$ denotes a list here. Within each group add two fair bits $s_i,t_i$, all independent of each other and of the earlier randomness. The first exchanges $A_i$ with $B_i$. The second puts $C_i$ before the other two. For any fixed choice of these bits the resulting order of $U$ is still uniform. The remaining blocks of $U$ and all of $V$ stay in place. Thus the same $\phi$ is being estimated for each $L$.

Condition temporarily on the initial shuffle and on the internal choices for the unused part of $U$. Apply \eqref{cs} to six independent vectors. Four consist of the middle-exchange bits, collected by their roles $A,B,C,V$ before reordering, and two consist of all $s_i$ and all $t_i$. By Jensen's inequality we may average the resulting upper bound over the temporary conditioning. The first four differences retain just the degree-four terms with one block in each role. Indeed, for fixed order, Lemma~\ref{exchange} makes the polynomial of degree at most four. With $0,1$ bits its coefficient is precisely the fourth difference. It equals the product of the two links in the crossing pairing in traversal order.

If $a\in A_i$ and $b\in B_j$ lie in different groups, interchanging $A$ and $B$ inside groups cannot change the relative order of the selected blocks. Even if $c$ lies in one of these groups, its position relative to the other selected block there is fixed by the second bit alone. If $a,b$ lie in the same group and $c$ elsewhere, the second bits have no effect. Both differences therefore survive only inside a single group. For those terms the table of fourth differences is
\[
\begin{array}{c|cc}
 &s_i=0&s_i=1\\ \hline
 t_i=0 & ABCD:\ \ell_{ac}\ell_{bd} & BACD:\ \ell_{bc}\ell_{ad}\\
 t_i=1 & CABD:\ \ell_{bc}\ell_{ad} & CBAD:\ \ell_{ac}\ell_{bd}
\end{array}
\]
where $D$ denotes the position of $d\in V$. Reordering whole paths does not change their difference cycles. Taking both order differences produces exactly \eqref{detmatrix} times two difference variables. In particular, writing these as $\rho_i,\sigma_i$, the quantity multiplying $t$ is represented by
\begin{equation}\label{six}
 \sum_{i=1}^L \rho_i\sigma_i
      \sum_{a\in A_i,\,b\in B_i,\,c\in C_i}
         Y_{abc}\,\xi_a\xi_b\xi_c .
\end{equation}
All difference variables here are independent before conditioning.

Fix the difference variables $\xi_d$, $d\in V$, which are independent of the shuffle. Unless the event in $p_L(t)$ occurs, more than an $\eta$ fraction of rows have distance greater than $1/(4M)$. Call them marked. The expected marked fraction among the $Lk^3$ triples in \eqref{six} exceeds $\eta$. A transposition in the initial shuffle changes at most $2k^2$ of the triples. Since $Lk\ge N/2$, the concentration estimate above shows that the marked fraction is at least $\eta/2$ except with probability $\exp(-c_\eta N)$. Then at least $\eta L/4$ groups have at least $\eta k^3/4$ marked triples each.

Within every such group the squared distances sum to at least $\eta k^3/(64M^2)\ge\eta/64$. When both order differences are nonzero, Lemma~\ref{trigap} bounds the conditional expectation of the exponential by $1-\epsilon$. This event has probability $1/4$. Given the shuffle and the variables on $V$, the groups in \eqref{six} are independent, giving an upper bound $(1-\epsilon/4)^{\eta L/4}$. The exceptional events contribute at most their probabilities. Since $N\ge L$, decreasing $c_\eta$ absorbs the shuffle error as well.
\end{proof}

\sect{Counting the exceptional frequencies}\label{sec:packing}

The next lemma is the arithmetic step. It compares two frequencies by finding a common minor, even though a different minor might work for each individual frequency. This is where the power of two in the modulus is essential.
Retain $\|x\|_{\mathbb T}$ for distance to the nearest integer and write $|a|_q$ for
the smallest absolute value of a representative modulo $q$. Recall
that $\nu_2(0)=+\infty$ in the valuation notation.

\begin{lemma}\label{dyadicpacking}
Fix an integer $r\ge1$, an integer $h\ge0$ and $\alpha>0$.
Let $C=(c_{ij})$ be an integer matrix with an arbitrary finite probability
space of rows $I$ and $N$ columns. Assume that sampling $r$ independent
rows from this law and $r$ independent uniform columns gives an
$r$-by-$r$ matrix $A$ with
$\Pro\{\nu_2(\det A)\le h\}\ge\alpha$.
Let $\xi_j$ be independent differences of two independent fair
$\{0,1\}$ variables. Put $Y_i=\sum_j c_{ij}\xi_j$.
There are constants $\eta>0$ and $C_{\rm pack}$ depending only on $r,h,\alpha$
with the following property.

Let $Q$ be a power of two, $0<\delta\le1$, and $M\ge2$ an integer. Suppose
\[
 \delta^{1/r}\ge C_{\rm pack}\sqrt{\log(2/\delta)/N},
 \qquad \delta^{2/r}M \ge C_{\rm pack}\bigl(1+ Q\log(2/\delta)/N\bigr).
\]
The number of $a\bmod Q$ satisfying
\begin{equation}\label{badfreq}
 \Pro_{\xi}\left\{
   \Pro_{i\in I}\bigl\{\|aY_i/Q\|_{\mathbb T}\le1/(4M)\bigr\}\ge1-\eta
 \right\}\ge\delta
\end{equation}
is at most
\[
 C_{\rm pack}\left(\delta^{-1/r}
 +\delta^{-4/r}\frac{Q^2\log(2/\delta)}{NM^2}\right).
\]
No upper bound on the entries of $C$ is needed.
\end{lemma}
\begin{proof}
All implicit constants depend at most on $r,h,\alpha$.
Reduce each nonzero frequency to $p/q$ with $q\mid Q$, $q>1$,
and $p$ odd. Initially fix two exceptional frequencies $p/q,p'/q$
of the same denominator, allowing $p=p'$.

We first choose the \emph{same} rows and columns for the two frequencies.
Take $\eta\le\alpha/(32r)$. Conditional on the event in
\eqref{badfreq}, the probability that some one of $r$ random rows
misses the inner inequality is at most $r\eta$. For a fixed row tuple let $f$ be the conditional probability of such a miss over $\xi$, given \eqref{badfreq}. Then $\E_{\rm rows} f\le r\eta$, so $f>1/2$ on a set of measure at most $2r\eta$. All other tuples have
unconditional probability
at least $\delta/2$ of satisfying all $r$ inequalities
under the original law of $\xi$. Apply this to both frequencies.
The set of row tuples for which the conditional probability of
$\nu_2(\det A)\le h$ over the columns is at least $\alpha/2$
has measure at least $\alpha/2$. Since $\alpha/2-4r\eta>0$, we can fix rows meeting all
three conditions. Write $c_j\in\mathbb Z^r$ for their column vectors.

For one frequency, apply the nonnegative trigonometric polynomial
\[
 g(x)=\left|M^{-1}\sum_{k=0}^{M-1} e^{2\pi i kx}\right|^2
\]
to each row. It is at least $4/\pi^2$ for $\|x\|_{\mathbb T}\le1/(4M)$
and has Fourier coefficients bounded by $1/M$ and supported on $|k|<M$.
Using $\mathbb E e^{2\pi i u\xi_j}=\cos^2(\pi u)
\le\exp(-4\|u\|_{\mathbb T}^2)$ and independence gives
\[
 \delta\ll M^{-r}
  \sum_{\mu\in\mathbb Z^r,\ |\mu|_\infty<M}
  \exp\!\left(-4\sum_{j=1}^N
      \left\|p\langle c_j,\mu\rangle/q\right\|_{\mathbb T}^2\right).
\]
Hence at least $c\delta M^r$ vectors $\mu$ have the inner sum of
squares at most $C_0\log(2/\delta)$, by taking $C_0$ sufficiently large.
For each of them a random $r$-tuple of columns gives
\[
  |p(A^{\mathsf T}\mu)_j|_q\le T
  \quad(1\le j\le r),\qquad
  T=C_1 q\sqrt{\log(2/\delta)/N},
\]
with failure probability at most $\alpha/16$, by Markov's inequality and the union
bound with $C_1$ large. All but $\alpha/8$ of column tuples therefore
retain at least half the witnesses. Applying this also to $p'$, we
can choose $A$ with $\nu_2(\det A)\le h$ and witness sets $B_p,B_{p'}$
of size $\gg\delta M^r$ satisfying their respective displayed bounds.
This choice may depend on the pair of frequencies.

Modulo any power of two, $A^{\mathsf T}$ has fibres of size at most
$2^{rh}$, by multiplying by its adjugate. If $q\le M$, the image after multiplication by the unit $p$ has at most $(2T+1)^r$ admissible residues. Each preimage residue has at most $(1+2M/q)^r$ representatives in the witness box. Thus
\[
 \delta M^r\ll(1+M/q)^r(1+T)^r.
\]
Consequently $\delta^{1/r}\ll q^{-1}+\sqrt{\log(2/\delta)/N}$,
so $q\ll\delta^{-1/r}$ by the first hypothesis. All these denominators
together contribute $O(\delta^{-1/r})$ by geometric summation.

Suppose $q>M$. Among the sums $u+v$ with $u\in B_p$, $v\in B_{p'}$,
some fixed sum has $\gg\delta^2 M^r$ representations, since there are
$O(M^r)$ possible sums. Subtract one representation $(u_0,v_0)$.
The distinct integer vectors $w=u-u_0=v_0-v$ have $|w|_\infty<2M$,
and their images $z=A^{\mathsf T}w\bmod q$ satisfy
$|pz_j|_q,|p'z_j|_q\le2T$ for all $j$. Each $z$ has at most $4^r2^{rh}$ preimages $w$, since each coordinate of a residue has at most four representatives when
$q>M$. This is a Cartesian product condition, so
\[
 \#\{z\in\mathbb Z/q\mathbb Z: |pz|_q, |p'z|_q\le2T\}
       \gg \delta^{2/r}M.
\]
Thus the lattice of $(x,y)\in\mathbb Z^2$ with $py\equiv p'x\bmod q$
has at least this many points in $[-2T,2T]^2$. Write $b$ for the
least nonzero sup norm of a lattice vector. The number of points
in this box is $O(1+T/b+T^2/q)$. Indeed if $b\le2T$, the determinant
with a shortest vector is a multiple of $q$ of size $O(bT)$, so
there are $O(1+bT/q)$ parallel lines, each carrying $O(1+T/b)$
points. If $b>2T$ only the origin occurs, impossible since the lower bound exceeds one for $C_{\rm pack}$ sufficiently large. The second hypothesis
with $C_{\rm pack}$ large absorbs the terms $1+T^2/q$, giving
\[
 b\le H,\qquad H=C_2T/(\delta^{2/r}M)
\]
with $C_2$ fixed. By the two hypotheses,
$H/q=C_1C_2\sqrt{\log(2/\delta)/N}/(\delta^{2/r}M)\le C_1C_2/C_{\rm pack}^2<1$.

Fix one exceptional numerator $p$ at this denominator. For each other
one $p'$ there is a nonzero short vector $|x|,|y|\le H$ as above.
Both coordinates are nonzero since the numerators are odd and $H<q$.
For each $x$, put $g=\gcd(x,q)$. Then $g\mid y$, giving at most
$2H/g$ choices, and $p'x\equiv py\bmod q$ gives at most $g$ choices
of $p'$ for each. There are at most $2H$ choices of nonzero $x$, hence at most $4H^2+1$ exceptional numerators,
including the fixed one. Taking $p=p'$ gives $H\ge1$ whenever there is an exceptional numerator.
Summing the squares of the dyadic denominators and adding the zero
frequency proves the claim.
\end{proof}

\sect{The sharp exponent for tours}\label{sec:sharp}

\begin{proof}[Proof of the upper bound in Theorem~\ref{headline} for spatial complete graphs]
Fix $B=1024$ and $r=100B$. Take the least power of two $Q\ge n^2$, so $Q<2n^2$. We work conditionally on the original lists and tail from Section~\ref{sec:order}, assuming the conclusion of Lemma~\ref{minor}. Its exponentially small exceptional probability will be added at the end.

Take dyadic $L$ from $1$ through $n^{1/5}$ and let $\delta=L^{-B}$. Use the parameters $h=9r$ and $\alpha$ from Lemma~\ref{minor}, and take the resulting $\eta$ from Lemma~\ref{dyadicpacking}. We have $M\asymp(n/L)^{3/2}$, $\delta^{1/r}\ge n^{-1/500}$ and $\delta^{2/r}M\gg n^{1.196}$, whereas $Q\log(2/\delta)/N=O(n\log n)$. Thus both hypotheses of the counting lemma hold uniformly for sufficiently large $n$. The exceptional set
\[
                E_L=\{a\bmod Q:p_L(a/Q)\ge L^{-B}\}
\]
has size $O(L^{0.01}+L^{3.04}\log(2L))=O(L^4)$. Outside $E_L$, Lemma~\ref{orderbound} gives
\[
                         |\phi(a/Q)|\ll L^{-16}.
\]
All these estimates refer to a single conditional characteristic function.

For clarity, write $L_*$ for the largest scale and $F_L=\bigcup_{J\le L}E_J$ with dyadic $J$. The first set $F_1$ contributes $O(1)$ to $\sum_{a\bmod Q}|\phi(a/Q)|$. On $F_L\setminus F_{L/2}$ we can use the bound at $L/2$, at a total cost $O(L^{-12})$. The complement of $F_{L_*}$ costs $O(n^2 L_*^{-16})=O(1)$. Thus the full sum is bounded. Since $a_2$ is integer valued, orthogonality gives, for every $u\in\mathbb Z$,
\[
 \Pro\{a_2=u\mid U,V,\text{tail}\}
 \le\Pro\{a_2\equiv u\bmod Q\mid U,V,\text{tail}\}
 \le Q^{-1}\sum_{a\bmod Q}|\phi(a/Q)|\ll n^{-2}.
\]
Averaging proves the upper bound. The argument actually bounds the largest residue probability at this modulus. No control of the size of the integer $a_2$ was used.
\end{proof}

\paragraph{Size of the constants.}
Here $r=102400$ and $h=921600$. The elementary estimate in Lemma~\ref{minor} counts just one good injection out of at most $(40r+40)^{16r}$, whose base-ten logarithm exceeds ten million. The fibre estimate in Lemma~\ref{dyadicpacking} still costs $2^h$ after taking an $r$th root. These losses make this proof of the uniform bound impractical at ordinary sizes. They give no lower bound on the optimal constant.

\begin{proof}[Proof of the lower bound in Theorem~\ref{headline} for straight edges]
Take a generic projection for all tours and use a basepoint at the first vertex. By the order-two Gauss diagram formula \cite{pv}, $a_2$ is a signed count of pairs of crossings. Each summand specifies four tour edge positions with multiplicity. Each pair of straight edges crosses at most once, so each tuple gives a bounded number of summands. Each is a product of two crossing signs times an indicator determined by the traversal order of the crossing visits and the overpasses.

Expand $a_2^2$. For each term partition the occupied edge positions into maximal consecutive runs on the cyclic tour. If a run has only one of the eight occurrences, exchange the vertex labels at the ends of that edge in the random ordering. No other occupied edge changes. The segment reverses and exactly one crossing sign changes. The visit order is preserved because that edge has only one marked visit. The overpasses are unchanged. Thus this term has mean zero. Each surviving term has at most four runs. For $n>8$ their starting positions have $O(n^4)$ possibilities and the lengths and assignments of the eight occurrences contribute only an absolute factor. Consequently $\E a_2^2\ll n^4$. At least half the mass lies in an interval of length $O(n^2)$ containing $O(n^2)$ integers. This proves the lower bound, adjusting the constant for $n\le8$.
\end{proof}

Both estimates apply to exchangeable vertices whose polygon is almost surely simple, by the observation following Theorem~\ref{headline}. For the lower bound average the \emph{second moment} estimate over the vertices before using the interval argument.

\paragraph{Why a restriction is needed for the lower bound.}
With unrestricted edges one can give every unoriented Hamiltonian cycle a different coefficient. Number the edges starting at zero and tie a local connected sum of $H2^j$ trefoils on edge $j$, using disjoint balls. Here $H$ is an integer larger than the range of the original coefficients. The Conway polynomial is multiplicative under connected sum, so $a_2$ is additive, and each trefoil contributes one. Distinct unoriented tours have distinct edge sets. Their new coefficients differ because the added multiples of $H$ differ. Thus the smallest attainable largest mass is $2/(n-1)!$.

\sect{Preventing cancellation at higher order}\label{sec:higher}

For an ordered list $B$ of $d=2m$ vertex-disjoint ordered quadruples define the integer vector
\[
 z_B(P)=\prod_{\{i,j\}\in P}\lk(D_i,D_j),\qquad P\in\cP_m,
\]
with $D_i$ as in \eqref{switch}. We need a lower bound on $|\langle W,z_B\rangle|$. Spanning alone need not give a bound uniform over embeddings, since the entries may be arbitrarily large.

\begin{lemma}\label{span}
On any set of $q=24m^2$ vertices the vectors $z_B$ span $\R^{\cP_m}$.
\end{lemma}
\begin{proof}
Fix a matching $P_0$ and list its $m$ pairs in any order. Give each pair a separate group of $24m$ vertices. In each group reserve two vertices and use Theorem~\ref{rank} on the others. The resulting rank is at least $2m-1$, since $12(2m-2)+8<24m-2$. A nonsingular minor modulo two has odd determinant over the integers, so the real linking pairing of triangles on the two sides has rank at least $2m-1$.

At step $j$ choose a linear combination of row triangles with linking zero against all $2(j-1)$ previously chosen cycles, but with nonzero pairing against some column triangle. This is possible since restricting the row space by $2(j-1)$ linear conditions lowers the rank by at most that number. Assign this combination to the first position of pair $j$ and such a column triangle to the second. All $2m$ supports are disjoint across positions.

In a nonzero product the first position of the last pair has to be matched to its designated partner, since it pairs to zero with every earlier position. Remove that pair and argue backwards. Thus the vector of matching products has exactly one nonzero entry, at $P_0$. It is multilinear in the $2m$ cycles. Expand each cycle into triangles and apply \eqref{switch}, using one reserved vertex per side. Every term now comes from disjoint quadruples. This places the $P_0$ coordinate vector in the span.
\end{proof}

\begin{lemma}\label{uniform}
With $q$ as above, let $b_m=(q)_{8m}^{-1/2}$, where $(q)_k=q(q-1)\cdots(q-k+1)$. For a uniform ordered list of $d$ disjoint ordered quadruples in an embedding on $n\ge q$ vertices,
\[
       \Pro\{|\langle W,z_B\rangle|\ge b_m\|W\|\}\ \ge\ b_m^2 .
\]
\end{lemma}
\begin{proof}
On a fixed set of $q$ vertices let $G=\sum_B z_B z_B^{\mathsf T}$, summing over all $(q)_{8m}$ lists. This integer matrix is positive definite by Lemma~\ref{span}. It commutes with the permutation action of the symmetric group on the $2m$ positions, since the list family is closed under reordering and linking is symmetric.

We recall why every eigenvalue of $G$ is an integer. This is the integral spectrum property of the perfect matching association scheme \cite[Sections~1--2]{srin}. Each ordered pair of matchings can be interchanged by a permutation, by rotating the alternating cycles in their union, with common edges counted twice. Thus every complex matrix commuting with the action is symmetric. Their products are also symmetric, so these matrices commute. By complete reducibility and Schur's lemma the representation is multiplicity free and $G$ acts by a scalar on each irreducible summand. The character of each summand is rational. Indeed the eigenvalues of a permutation of order $k$ are $k$th roots of unity, and each Galois conjugate of its trace is the trace of a coprime power, which is conjugate to the permutation itself. Hence the character projector
\[
  E_\chi=\frac{\chi(1)}{d!}\sum_{\pi\in S_d}\chi(\pi^{-1})\,\rho(\pi)
\]
is rational, where $\rho$ is the action on matchings. The scalar $\operatorname{tr}(GE_\chi)/\chi(1)$ is rational and an algebraic integer, as asserted.

It follows that $W^{\mathsf T}GW\ge\|W\|^2$. At least one list has $|\langle W,z_B\rangle|\ge b_m\|W\|$. First choosing a uniform $q$-set and then a uniform list on it gives precisely the required law.
\end{proof}

\sect{From many coefficients to an interval estimate}\label{sec:interval}

The polynomial inequality in Proposition~\ref{sign} treats intervals as wide as individual coefficients. For a dense family of coefficients the following argument reaches the square root of the number of top monomials.

\begin{lemma}\label{group}
Let $F$ be a real multilinear polynomial of degree $d\ge1$ in $N\ge d$ independent uniform signs. Suppose at least $\delta\binom Nd$ coefficients of degree $d$ have absolute value at least $b>0$, where $0<\delta\le1$. Then for $h\ge0$,
\begin{equation}\label{groupbound}
 \sup_x\Pro\{|F-x|\le h\}\le
 C_{d,\delta}\,\frac{1+(h/b)^{1/d}}{\sqrt N}.
\end{equation}
No coefficient upper bound is assumed.
\end{lemma}
\begin{proof}
Set $k=\max\{1,\lceil(\sqrt{8/\delta}\,h/b)^{2/d}\rceil\}$ and $l=\lfloor N/(dk)\rfloor$. If $l=0$, the result follows from the bound by one after increasing the constant. Otherwise arrange $ldk$ indices into $l$ disjoint collections of $d$ groups of size $k$. The unused indices are left alone. Call a $d$-set large if its coefficient has modulus at least $b$.

For a random arrangement the expected total number of large sets taking one index from each of the $d$ groups in a single collection is at least $\delta l k^d$. Fix an arrangement reaching this average. At least $\delta l/2$ collections have at least $\delta k^d/2$ large sets of this kind, since each collection has at most $k^d$ such sets.

Write the sign at index $i$ as $\epsilon_i\eta_g$ if $i$ belongs to group $g$, and as $\epsilon_i$ otherwise. All these auxiliary signs are independent and uniform. The original signs still have their joint law. Fix the $\epsilon_i$ and reduce squares of group signs to one. For a chosen collection, the coefficient of the product of its $d$ group signs is precisely
\[
                 A=\sum_{S} a_S\prod_{i\in S}\epsilon_i ,
\]
where $S$ takes one index from every group in this collection. Indeed a monomial using all $d$ group signs already needs $d$ distinct indices.

For each of the selected collections, orthogonality gives $\E A^2\ge b^2\delta k^d/2\ge 4h^2$. Also $\E A^4\le 3^d(\E A^2)^2$. To see this, condition on all but the first group, write $A=\sum_i\epsilon_i A_i$, and use the fourth moment bound $3(\sum_i A_i^2)^2$ for a linear sign sum. Taking the $L^2$ triangle inequality for $\sum_i A_i^2$ and inducting on the number of groups gives the stated estimate. By Paley--Zygmund,
\[
          \Pro\{|A|\ge \tfrac12\|A\|_2\}\ge 9/(16\cdot 3^d).
\]
The events for separate collections are independent. By Chebyshev, except with probability $O_{d,\delta}(1/l)$, a positive fraction of the $l$ collections give nonzero coefficients of modulus at least $h$. Their group monomials are disjoint. Conditional on the index signs, apply Proposition~\ref{sign} to the group signs. This gives $O_{d,\delta}(l^{-1/2})$ after averaging, which implies \eqref{groupbound} since $l\ge N/(2dk)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for spatial complete graphs]
Use the conditional polynomial of Section~\ref{sec:changes} with $N=\lfloor n/4\rfloor$. For any specified $d$ blocks their quadruples in order have the required uniform law before the middle pairs are hidden. The absolute value of \eqref{mixed} is invariant under those swaps. Lemmas~\ref{sampling} and~\ref{uniform} therefore give at least $(b_m^2/2)\binom Nd$ coefficients of size at least $2^{-d}b_m\|W\|$, except with probability $O_m(1/n)$. Apply Lemma~\ref{group} with $h=t n^m\|W\|$. Since $d=2m$ and $N$ grows linearly in $n$, this proves \eqref{interval}. The constant absorbs all $n<q$.
\end{proof}

\sect{Random diagrams}\label{sec:diagrams}

We give details for the two other models in Theorem~\ref{main}. Neither requires the rank argument. Write
\[
 I(a,b;c,d)=\tfrac12\big(\sgn(b-c)-\sgn(b-d)-\sgn(a-c)+\sgn(a-d)\big).
\]
For distinct arguments this is $0$ unless the two pairs alternate on the line, in which case it is $1$ or $-1$. For the interval bound only the moduli matter. For the point estimate we will also keep track of when the signs are fixed. One can compute $\lk(D_i,D_j)$ by taking half the signed crossing sum between positions $i,j$, differenced in both choices. This is the usual crossing formula for two cycles, extended by bilinearity. Common parts cancel. A small perturbation can separate coincident projections within one position without changing crossings with the other position.

\paragraph{Petals.}
Use the ordinary star obtained by joining the petal tips in traversal order \cite[Figure~4 and Proposition~10]{ehln}. Put $L=2n+1$. Number the strands $0,\ldots,L-1$. Give them independent continuous uniform heights and join consecutive strands vertically at the tips. Ranking gives a uniform permutation. Select pairs of consecutive strands starting at $1,4,7,\ldots$, stopping with the last selected strand at most $L-2$. Leave the intervening strands fixed. In each selected pair reveal only the unordered heights. Use the two possible orders as the alternatives, taking the tips at the heights of the neighbouring fixed strands as endpoints. Each position thus includes the connectors at its ends.

Every strand of one selected pair crosses both strands in every other selected pair. Up to one overall sign the signed crossing of strands $i<j$ is $(-1)^{j-i}\sgn(h_i-h_j)$. Indeed successive directed strands turn by $\pi-\pi/L$ in a regular star, and the sign of the determinant of their directions alternates with $j-i$. If the selected pairs have heights $(a,b)$ and $(c,d)$, the four crossings have alternating geometric signs along each pair. Their signed sum is, up to sign, $2I(a,b;c,d)$. Exchanging either pair negates the sum. Taking both differences and dividing by two gives
\[
                 |\ell_{ij}|=4|I(a,b;c,d)|,
\]
where $i,j$ now index the selected positions.

\paragraph{Grids.}
Take two independent uniform permutations $X,Y$ of $n$ coordinates, indexed cyclically from zero. At height $Y_i$ run horizontally from $X_i$ to $X_{i+1}$, then vertically to height $Y_{i+1}$. Lift vertical segments above horizontal ones and insert short connectors perpendicular to the projection plane at turns. This is uniform on oriented single-component grids with labelled rows and columns. Marking a starting horizontal segment recovers the two lists, and each grid has $n$ markings. We do not identify grids by cyclic translations. Equivalently use independent continuous uniform variables for all coordinates and take ranks.

Select consecutive horizontal pairs starting at $0,3,6,\ldots$ in complete blocks of three. An exchange swaps their two levels, leaving the three $X$ coordinates in order. Each arc includes the incoming and outgoing vertical segments up to the adjacent fixed horizontal segments. In particular the endpoints are fixed and distinct across positions. Conditional on the $X$ coordinates, the intervening levels and the unordered pairs of levels, these are independent sign choices.

For $A=(a,b,c)$ the three successive $X$ coordinates and $(u,v)$ the levels, the cycle difference, up to sign, is
\[
                     R(a,b;u,v)-R(b,c;u,v).
\]
Here $R(a,b;u,v)$ is the lifted rectangular boundary going from $(a,u)$ to $(b,u)$, then to $(b,v)$ and back along the other two sides. This identity follows by subtracting the two paths. On the incoming and outgoing vertical lines the portions up to a fixed neighbouring level cancel as chains. The vertical connectors between the two planes are included in the rectangles.

For a second triple $B=(a',b',c')$ define $A_0=a,A_1=b,A_2=c$ and similarly for $B$. Two lifted rectangular boundaries have linking number, up to a fixed sign, equal to the product of the two interleaving signs for their coordinate pairs. Indeed, summing the signed passages of the vertical sides of the first rectangle over the horizontal sides of the second gives the product of the signed differences of two interval indicators, one in each coordinate. The sum of the passages of the other component over the first is equal to it. Bilinearity gives
\[
 |\ell_{ij}|=|I(u,v;u',v')|
 \left|\sum_{s,t=0}^1(-1)^{s+t}I(A_s,A_{s+1};B_t,B_{t+1})\right|.
\]
For instance triples with joint ranks $(0,2,4)$ and $(1,3,5)$ give an absolute sum of three.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Choose $P_0$ maximizing $|W(P)|$, which is at least $\|W\|/\sqrt{|\cP_m|}$. At any $2m$ selected positions, prescribe the following order pattern. Give the two positions of each matched pair their own interval of ranks, disjoint from those of the other matched pairs. Within each interval interleave the two height pairs. In the grid case do this for the $Y$ levels and additionally prescribe the two $X$ triples as in the preceding example, using separate intervals of $X$ ranks for different pairs. These prescriptions concern ranks among the selected data alone, so their probabilities are bounded below solely in terms of $m$.

All links except the designated ones are now zero, and the designated ones have modulus four for petals and three for grids. Thus the coefficient in the conditional polynomial has modulus at least $2^{-2m}|W(P_0)|$. Its modulus is independent of the hidden swaps. In the continuous sampling description, disjoint sets of selected positions involve independent records. A record is an unordered pair of heights for petals, or an ordered $X$ triple and an unordered pair of $Y$ levels for grids. The formulas show that the coefficients do not depend on the intervening data. There are linearly many positions. Apply Lemma~\ref{sampling} and then Lemma~\ref{group} exactly as for spatial complete graphs.
\end{proof}

\sect{Fourier decay down to the lattice spacing}\label{sec:decay}

We turn to straight tours and the two diagram models. Write $\phi_n(t)=\E e(tA)$ for $A=a_2(K)$, with $e(t)=\exp(2\pi it)$ as in Section~\ref{sec:order}.

\begin{theorem}\label{decay}
For every straight embedding and for both random diagram models,
\begin{equation}\label{fouriertail}
 |\phi_n(t)|\le C\exp\bigl(-c(n^2\|t\|_{\mathbb T})^{1/22}\bigr).
\end{equation}
In the diagram models one may replace $1/22$ by $1/6$.
\end{theorem}

\paragraph{Two sorts of linked pairs.}
For straight edges we need two large families of exchanges whose mutual linking numbers are one in absolute value. Inside any sufficiently large set of $s$ points in general position choose eight disjoint classes of size at least $c_0s$ such that on every transversal the signs of the oriented volumes of all increasing quadruples are the same. Indeed start with a fixed number of equal classes, large enough for the two-colour Ramsey theorem on quadruples with target eight. By the same-type lemma of B\'ar\'any and Valtr \cite[Theorem~2]{bv} one can retain a fixed positive fraction of each class so that all transversals have the same order type. Apply Ramsey to this common colouring. For a straight embedding outside general position perturb the vertices slightly first. Disjoint simplices have positive separation, and the finitely many tours keep their knot types under sufficiently small changes.

On a transversal labelled $1,\ldots,8$, take the two ordered quadruples
\[
                (1,3,5,6),\qquad(2,4,7,8).
\]
Their exchange cycles link with modulus one, with constant sign. To verify it, on five increasing vertices the unique affine dependence has alternating signs by cofactor expansion. Thus a segment pierces a filled triangle exactly when the segment endpoints have positions two and four in the five-set. For two disjoint triangles a signed piercing count is nonzero exactly when their vertices alternate in the six-set. Indeed the piercing edges join the two gaps between successive triangle vertices, so two piercings cancel, and a single piercing occurs precisely when each gap contains one vertex and the third vertex is outside. By \eqref{switch} only the triangles $135$ and $247$ contribute among the four pairs. All orientation signs are fixed by the order type. Use a prescribed class for each endpoint and an unordered pair of prescribed classes in the middle. Orient the exchange so its positive alternative has the displayed order.

For diagrams we work with the independent continuous records of Section~\ref{sec:diagrams}. Use only pairs starting at $1,7,13,\ldots$ for petals, still ending no later than strand $L-2$, so all starts have the same parity. Assign a partnership its own interval of heights, or of $Y$ levels. Divide it into four equal subintervals. An eligible earlier pair must meet subintervals one and three, and a later one two and four. Choose the increasing order as the positive alternative. For grids prescribe in addition that the corresponding $X$ triples occupy subintervals numbered $(0,2,3)$ and $(1,4,5)$ of a fixed division of $[0,1]$ into six equal parts. Only the first pair of horizontal intervals interleaves in the sum of Section~\ref{sec:diagrams}. Hence the links have constant sign and modulus one for grids and four for petals. For different partnerships the height intervals are disjoint, so those links vanish.

\paragraph{Many independent contributions after taking differences.}
Use $g$ consecutive groups of four windows each, with the eligible positions divided as equally as possible among the $4g$ windows. For tours the positions are the disjoint quadruples of a random ordering. In each group make windows one and three partners and likewise two and four. Give the $2g$ partnerships disjoint regions. For tours divide the points into $2g$ nearly equal slabs in a generic projection onto a line and use the eight classes above separately in each slab. Cycles in different slabs have linking zero. For diagrams use $2g$ equal subintervals as the height regions.

In each window select the first $m$ eligible records of its prescribed type. Selection ignores the hidden swaps. Suppose there are enough, and condition on all data except the $4gm$ fair bits. Apply \eqref{cs} to four vectors of bits grouped by window number within the groups. The surviving terms have one bit of each number and only the crossing pairing contributes. The two links must join partners. If the partnerships are from different groups they cannot alternate. Thus the four differences of $A$ give
\[
              \sum_{i=1}^g b_i S_{i1}S_{i2}S_{i3}S_{i4},
              \qquad |b_i|=b,
\]
where $b=16$ for petals and $b=1$ otherwise. The $S_{ij}$ are independent sums of $m$ difference variables. This uses $0,1$ bits, so no factor $2^{-4}$ occurs. In particular the conditional modulus to the sixteenth power is at most $T_m(bt)^g$, where
\[
              T_m(u)=\E e(u S_1S_2S_3S_4)
\]
for four such independent sums. This function is even and nonnegative by averaging one sum first.

Write $\tau=\|bt\|_{\mathbb T}>0$ and take $m=\max(1,\lfloor a/\sqrt{\tau}\rfloor)$ for a sufficiently small absolute $a>0$. Then $T_m(bt)\le1-\epsilon$ with an absolute $\epsilon>0$. For $m=1$ the product is nonzero with probability $1/16$ and $\tau>a^2/4$. Otherwise $a^2/4\le \tau m^2\le a^2$. The variable $Z=\tau S_1S_2S_3S_4$ has $\E Z^2=\tau^2m^4/16$ and $\E Z^4\le81(\E Z^2)^2$, by the linear fourth moment bound in the proof of Lemma~\ref{trigap}. At least half the second moment comes from $|Z|\le1/2$ for small $a$. Use $1-\cos(2\pi Z)\ge8Z^2$ there.

\paragraph{Choosing the number of groups.}
Put $z=n^2\tau$ and first suppose $z$ exceeds a sufficiently large absolute constant. For straight tours take $g=\lfloor z^{1/22}\rfloor$. Fix the slabs and their classes from the embedding and $g$ before drawing the permutation. Each slab has at least $n/(2g)-1\ge n^{10/11}/3$ points for large $n$, enough to apply the class construction. Each window has at least $c n/g$ blocks and each block qualifies with probability at least $c/g^4$. The mean count is at least $cn/g^5$. Since $\sqrt z\ge g^{11}$, this exceeds $2m$ for sufficiently large $z$. A transposition changes the count by at most two. By the permutation estimate in Section~\ref{sec:order} the chance that any window fails is at most
\[
       4g\exp(-c n/g^{10})\le C\exp(-c' g)
\]
since $n\ge g^{11}$. Averaging the conditional bound proves \eqref{fouriertail} for tours, with a larger constant to cover bounded $z$.

For the diagrams take $g=\lfloor b_0 z^{1/6}\rfloor$ with $b_0>0$ sufficiently small. Each window has mean qualifying count at least $c n/g^3$, since only the two height intervals shrink with $g$. As $n/g^3\ge b_0^{-3}/\sqrt\tau$, the mean can be made at least $2m$ and larger than any fixed constant. Thus the probability that any of the four windows of a given group falls short is at most $1/8$ by the binomial tail bound. These events are independent over groups, since the eligible positions use disjoint independent records. Except with probability $C\exp(-cg)$ at least half the groups succeed. Use only successful groups, revealing the remaining bits. This proves
\[
           |\phi_n(t)|\le C\exp\bigl(-c(n^2\|bt\|_{\mathbb T})^{1/6}\bigr).
\]
It settles grids at all frequencies and petals for $\|t\|_{\mathbb T}\le1/32$.

\paragraph{Eliminating the extra petal frequencies.}
The factor $16$ prevents the last argument alone from controlling, for example, $t=1/2$. A different conditioning gives
\begin{equation}\label{rankadj}
         |\phi_n(t)|\le C\exp(-c n\|t\|_{\mathbb T}^2)
\end{equation}
for both diagram models. Pair consecutive \emph{ranks} of heights, ignoring one rank if necessary. In the grid model pair consecutive ranks of rows. Reveal which two positions receive each pair but hide their order. The use of adjacent heights to produce a crossing change goes back to the petal argument in \cite{petal} and its grid counterpart in \cite{witte}.

In three successive disjoint arcs of the traversal use linearly many positions spaced at least three apart cyclically, including across the base point. In the first arc group successive eligible positions in pairs $a_i,b_i$. Require that the rank partner of $a_i$ be in the second arc at an eligible position and that of $b_i$ in the third. For grids also require the two horizontal segments in each rank pair to have interleaved $X$ endpoints. Each trial has success probability bounded below, since the partners are sampled without replacement and the four grid segments have disjoint pairs of $X$ endpoints. Each interleaving has probability $1/3$ by symmetry. Thus the expected number of successes is at least $cn$. A transposition of ranks affects only a bounded number of trials, as does a transposition of $X$ coordinates. Thus except with probability $C\exp(-cn)$ there are $r\ge cn$ successes, by permutation concentration applied to the independent permutations. For grids reveal $Y$ and then $X$ one label at a time. The same transposition coupling bounds the increments over $2n$ steps. All these tests ignore the orientation of each rank pair.

Keep the two swaps $U_i,V_i$ at each successful trial, reindexing successes in traversal order. Each is a single crossing change. For petals two nonadjacent strands change order in an empty height slab. For grids, raise one of the two horizontal segments slightly towards the plane of vertical segments, shorten its connectors and move the two rows past one another in their empty strip. The raised segment passes through exactly one connector of the other row by interleaving. Restore the height after exchanging the levels. No other strand is crossed. The strips for different swaps are disjoint, and the double points occur at the indicated traversal positions.

On this cube $A$ has degree at most two by the skein relation. Its mixed coefficient for $U_i,V_j$ is $\pm1$ if $i\le j$ and zero otherwise. Indeed the chords alternate exactly in the first case.

\begin{center}
\begin{tikzpicture}[x=.77cm,y=.88cm,thick,font=\small]
 \draw[->,ink] (-.45,0)--(10,0);
 \foreach \x/\lab in {0/a_1,1/b_1,2/a_2,3/b_2,5/{a'_1},6/{a'_2},8/{b'_1},9/{b'_2}}{
   \fill[ink] (\x,0) circle (1.5pt);
   \node[below=2pt,ink] at (\x,0) {$\lab$};
 }
 \draw[sky] (0,0) .. controls (0,1.93) and (5,1.93) .. (5,0);
 \draw[sky] (2,0) .. controls (2,1.27) and (6,1.27) .. (6,0);
 \draw[sand,dashed] (1,0) .. controls (1,2.77) and (8,2.77) .. (8,0);
 \draw[sand,dashed] (3,0) .. controls (3,2.18) and (9,2.18) .. (9,0);
 \node[ink] at (13.2,.83) {$\begin{array}{c|cc}
    & V_1& V_2\\ \hline
  U_1&\pm1&\pm1\\ U_2&0&\pm1
  \end{array}$};
\end{tikzpicture}

\parbox{.94\linewidth}{\small\textbf{Figure 2.} Two successful trials along the traversal. Solid chords join $a_i$ to its rank partner $a'_i$ and dashed chords join $b_i$ to $b'_i$. Only the alternation of endpoints matters. The chord from $a_2$ is nested inside the chord from $b_1$, giving the zero entry.}
\end{center}

Apply \eqref{cs} in the two groups and average over the $V$ differences first. The conditional fourth power is bounded by
\[
   \E\prod_{j=1}^r\cos^2\!\left(\pi t\sum_{i\le j} e_{ij}\xi_i\right),
                 \qquad e_{ij}\in\{-1,1\}.
\]
Average the $\xi_i$ in decreasing order. Uniformly in the shift each factor costs at most $(1+\cos^2(\pi t))/2$, by the characteristic function of a difference variable. This proves \eqref{rankadj}. Together the two estimates finish Theorem~\ref{decay}.

\sect{A lower bound at every central integer}\label{sec:lower}

Write $p_n(k)=\Pro\{A=k\}$, $F=A/n^2$ and $\Delta p(k)=p(k+1)-p(k)$ for forward differences on $\mathbb Z$. In the straight and diagram models, Theorem~\ref{decay} and Fourier inversion give, for every $j\ge0$,
\begin{equation}\label{latticegrad}
       \sup_k|\Delta^j p_n(k)|\le C_j n^{-2-2j}.
\end{equation}
Indeed insert $(e(-t)-1)^j$ in the integral over $[-1/2,1/2]$ and change variables to $n^2t$. We will use the Lipschitz bound at $j=1$ to turn probabilities of short intervals into pointwise lower bounds. A second moment bound alone could place a large mass far from the desired interval.

\paragraph{Uniform moment bounds.}
In all three models $\E F^2\le C$. For tours this was proved in Section~\ref{sec:sharp}. For petals use Even-Zohar, Hass, Linial and Nowik \cite[Theorem~2]{ehln}. For grids give the horizontal and following vertical segment index $i$. In the eight-occurrence argument of Section~\ref{sec:sharp}, if an index occurs once with neither neighbour occupied, reverse its marked segment by interchanging $X_i,X_{i+1}$ for a horizontal segment or $Y_i,Y_{i+1}$ for a vertical one. Only segments with indices among $i-1,i,i+1$ can change. The crossing partner has index outside this set, so it is unchanged and the vertical strand remains on top. The marked visit order is preserved and exactly one crossing sign reverses. The same run count applies.

For all three models we give a direct bound, also valid after mixing the straight laws by an exchangeable almost surely simple vertex law. For $n\ge3$,
\begin{equation}\label{highmom}
  \|F\|_{L^r}\le C r^2\quad(r\ge2),\qquad
  \Pro\{|A|\ge t\}\le\exp\left(2-\frac{\sqrt t}{1000n}\right)\quad(t\ge0).
\end{equation}
We first prove $\E A^r\le (82944\,r^2n^2)^r$ for even integers $r\ge2$.

\emph{Counting visits.}
A product of $r$ terms in the two-arrow formula has $4r$ marked visits. Call a visit isolated if no other mark has the same or a neighbouring index in the cyclic order. For straight tours and grids an isolated mark gives zero expectation by the reversal above. For grids expand first by the horizontal or vertical choice at each visit, giving at most $16$ choices per factor. For straight tours the ordered four positions specify the two crossings. We show below that for petals we can discard all patterns with two or more isolated visits.

On a circle of $N$ indices, the number of assignments with at most one isolated visit is at most
\[
             2^{4r}N^{2r}(18r)^{2r}=(5184\,r^2 N^2)^r .
\]
Indeed, for each visit take the set of marks at its index and the two adjacent indices. Choose a maximal disjoint family of these sets. At most one singleton is present and the rest each contain at least two visits, giving at most $2r$ centres. Every visit lies within two steps of some centre by maximality. Pad the set of centre visits to $2r$, specify this subset and its indices, and for each remaining visit specify a centre and two steps chosen from $-1,0,1$. This proves the count even when indices coincide or the circle is short. Taking $N=n$ gives the required estimate for straight tours and grids.

\emph{The cancellation for petals.}
Let $N=2n+1$ and write $h_i$ for the heights, numbered from zero. Using linear traversal order gives
\[
  2A=-\sum_{i\le j\le k\le l}(-1)^{i+j+k+l}
        {\bf1}_{\{h_i<h_k,\ h_l<h_j\}}\,w(i,j,k,l).
\]
The weight $w$ is two for four distinct indices, one for three distinct indices and zero otherwise. To see the formula, extend each strand of the lifted star a little beyond both tips and reconnect successive endpoints. This is a small perturbation of a simple polygon. The new connectors stay in the separate tip neighbourhoods and the two neighbouring strands now cross in projection there, including the last and first strands. Use an arbitrarily small regular perturbation keeping all these crossings. With four distinct strands the two-arrow formula gives the displayed sign and height conditions directly.

For three strands $a<b<c$ group the three choices of which index is repeated. A contribution requires $h_b$ largest. The order of the two other heights leaves two possible repeated strands. For their projected directed lines let $t_{uv}$ be the parameter of the meeting with $v$ on $u$, and $D_{uv}$ the determinant of the directions. For any ordering $u,v,w$ of the three strands,
\[
 D_{uw}(t_{uv}-t_{uw})=D_{vw}(t_{vu}-t_{vw}).
\]
Indeed take the determinant with the direction of $w$ at the common intersection of $u,v$, measured from the line $w$. Thus for $s_{ij}=\sgn D_{ij}$,
\[
  2\big(s_{uw}{\bf1}_{t_{uv}<t_{uw}}
            +s_{vw}{\bf1}_{t_{vw}<t_{vu}}\big)=s_{uw}+s_{vw}.
\]
For $h_c<h_a<h_b$ the possible repeats are $a,b$. Factoring out their common crossing sign gives $-s_{ab}(s_{ac}+s_{bc})$ for twice the contribution. For $h_a<h_c<h_b$ the repeats are $b,c$, giving $-s_{bc}(s_{ab}+s_{ac})$. These are exactly the two terms of weight one above, by the alternating strand signs. A single crossing cannot supply both arrows.

Pair successive indices $(0,1),(2,3),\ldots,(2n-2,2n-1)$, leaving $2n$ alone. Group products by the pair label of each visit, with a separate label for the last strand. If a paired label occurs once, interchange its two positions in the sum and interchange their heights in the permutation. The relative order of the marked visits and the height tests are unchanged, while the sign reverses. This cancels the entire sum for that label pattern. Every surviving pattern therefore has at most one isolated visit, at the last strand. Since $w/2\le1$, the count with $N\le3n$ gives the smaller constant $46656$ in this model.

For real $r\ge2$ pass to the next even integer by monotonicity of norms. For the tail take $r=2\lfloor\sqrt t/(2000n)\rfloor$. If $r=0$ the bound is trivial. Otherwise $82944\,r^2 n^2\le t/e$, and Markov's inequality gives the claimed estimate. At $r=2$ the moment bound and the interval argument in Section~\ref{sec:sharp} supply the lower bound of Theorem~\ref{headline} for both diagram models. Its upper bound there follows by integrating \eqref{fouriertail}.

\paragraph{A quartic form with both signs.}
Use the disjoint exchanges of Section~\ref{sec:decay}, without any type restriction. Retain all complete four-vertex blocks for tours, all pairs starting at $1,7,13,\ldots$ and ending by $L-2$ for petals, and the first two rows in traversal order of each complete triple for grids. Reveal everything but their independent signs. In particular the orientations of their positive alternatives are fixed. Given these data $F$ is a polynomial of degree at most four. Its homogeneous part of degree four is
\begin{equation}\label{majorform}
     Q(v)=\frac1{16n^2}\sum_{i<j<k<l}
               \ell_{ik}\ell_{jl}v_i v_j v_k v_l.
\end{equation}
All $\ell$ are bounded absolutely. In general position the boundary of a straight triangle meets the plane of a disjoint triangle at most twice. Two piercings of its disc have opposite signs, so the link has modulus at most one. Thus \eqref{switch} gives $|\ell|\le4$ for straight tours. We claim that, with probability tending to one uniformly, there exist two vectors $v^+,v^-$ with
\begin{equation}\label{directions}
 \|v^\pm\|_2\le C,\quad \|v^\pm\|_\infty\le C/\sqrt n,\quad
 Q(v^+)\ge c,\qquad Q(v^-)\le-c .
\end{equation}

Use three disjoint regions as in Section~\ref{sec:decay} and the two prescribed types in each, allowing every type at every position. For an individual position the probability $q_a$ of each of these six types $a$ is bounded below by an absolute constant. Define $B_{ab}$ to be the mean signed link between two independent records of types $a,b$, in that order, and set the link to zero on shared vertices in the tour case. This convention affects only the same-type entries. Different regions are orthogonal for this bilinear form. In each region the cross entry has modulus one for tours and grids and four for petals. For tours and grids $B$ is symmetric. For grids both factors in the link pairing are antisymmetric. Within a type the level factor has mean zero and is independent of the column factor, so the same-type grid entries vanish. For tours the diagonal entries need not vanish, so below we use eigenvectors and three regions. For petals fixed parity gives the signed link $4I(h_1,h_2;h_3,h_4)$ up to a common sign, with the earlier pair first. Hence $B$ is skew-symmetric. In particular the same-type petal entries vanish.

Divide the positions into four successive windows of equal size $M\asymp n$, discarding at most three positions. For four bounded vectors $z_1,\ldots,z_4$ in the six type coordinates, put
\[
       v_i=\frac{2\sqrt n}{M q_a}(z_j)_a
\]
at a position of type $a$ in window $j$, and zero elsewhere. The first two bounds of \eqref{directions} hold since there are $O(n)$ entries and $M$ is proportional to $n$. Moreover
\begin{equation}\label{controls}
 \E Q(v)=
 \sum_{1\le w_1\le w_2\le w_3\le w_4\le4}
   \frac{B(z_{w_1},z_{w_3})B(z_{w_2},z_{w_4})}{\prod_{w=1}^4 m_w!}
   +O(n^{-1}),
\end{equation}
where $m_w$ counts appearances of window $w$ among $w_1,\ldots,w_4$. Indeed four independent records give the indicated product after cancelling the type probabilities. For tour records conditioning the four samples to be disjoint changes a bounded expectation by $O(1/n)$. The factor $\prod_w\binom{M}{m_w}/M^4$ gives the factorials. The random value in \eqref{majorform} concentrates around this expectation. Changing one record changes only $O(n^3)$ terms, each $O(n^{-4})$. For tours use permutation concentration and for diagrams use the same exposure proof with independent records.

In the symmetric case each region has a unit eigenvector with eigenvalue of modulus at least one, by the cross entry. Two regions have chosen eigenvalues of the same sign. By rescaling we have bounded vectors $X,Y$ with $B(X,X)=B(Y,Y)=\pm1$ and $B(X,Y)=0$. For $(X,0,0,0)$ the main term of \eqref{controls} is $1/24$. For $(X,Y,X,-Y)$ the pure $X$ contribution is $2^4/24$, the pure $Y$ contribution vanishes, and the only mixed contribution is $-1$ from the four different windows. The sum is $-1/3$.

For petals choose vectors in two regions with $B(X,Z)=B(Y,W)=1$ and all other pairings zero apart from the reversed ones. Use $(X,Y,Z,\pm W)$. Windows $1133$ and $2244$ give $1/4$ each, and $1234$ gives $\pm1$. Thus both signs occur with a fixed margin. Concentration at the two indicated choices proves \eqref{directions}.

\paragraph{Replacing signs with normal variables.}
By the second moment estimate and Markov's inequality, for a set of revealed data of probability at least $1/2$, \eqref{directions} holds and the conditional second moment of $F$ is at most a fixed $M_2$, for all sufficiently large $n$. Fix such data. Write $a_S$ for the coefficients of the multilinear polynomial and put
\[
    I_i=\sum_{S\ni i}a_S^2,\qquad
    \sum_i I_i\le4\sum_S a_S^2\le4M_2 .
\]
Keep signs with $I_i>n^{-1/2}$ and replace all other signs by independent standard normal variables, calling the result $G$. This is the low-influence replacement argument of Mossel, O'Donnell and Oleszkiewicz \cite{moo}. For any bounded smooth test function $\psi$ with bounded derivatives through order three,
\begin{equation}\label{replace}
       |\E\psi(F)-\E\psi(G)|\le C_{M_2} n^{-1/4}\|\psi'''\|_\infty
\end{equation}
under the conditional law. In fact, at each step write the polynomial as $U+x_i V$. The Taylor terms through order two agree and the remainder costs $O(\|\psi'''\|_\infty \E|V|^3)$. In any mixture of the two input laws a multilinear polynomial $P$ satisfies $\|P\|_4^2\le\sum_S3^{|S|}a_S(P)^2$. To see this, integrate one variable first, using $\E_x(U+xV)^4\le(U^2+3V^2)^2$, then take the $L^2$ triangle inequality and induct. Thus $\E|V|^3\le C I_i^{3/2}$. Sum over the replaced indices to get \eqref{replace}.

Zero the at most $4M_2\sqrt n$ retained coordinates in the two vectors. This changes $Q$ by at most $O_{M_2}(n^{-1/2})$ by counting affected terms as above. The restricted vectors still have opposite signs with uniform margins and hence span a plane. Resolve the Gaussian vector into this plane and its orthogonal complement. Conditional on the complement and the retained signs, $G$ is a polynomial $P$ in two independent standard normals. Its degree-four part on the plane is the restriction of $Q$. By multilinearity the mixed second moment $\E G^2=\sum_S a_S^2\le M_2$. With conditional-data probability at least $1/2$ over the complement and retained signs, the two-dimensional Gaussian $L^2$ norm squared is at most $2M_2$. All coefficients of $P$ are then uniformly bounded, by equivalence of norms in this fixed finite-dimensional space.

\paragraph{From an interval to a specified integer.}
For $y\in\R$ set $\rho =D(1+|y|)^{1/4}$ with a sufficiently large absolute $D$. The values of $P$ at $\rho v^+$ and $\rho v^-$ lie on opposite sides of $y$ with margins at least $c \rho^4$, because lower degree terms are $O(\rho^3)$. On the surrounding ball of radius $C \rho $ the gradient is at most $C'\rho^3$. The margins therefore exceed one even when the two endpoints are translated by the same vector of length at most one perpendicular to their joining line. Along every resulting segment the preimage of $[y-\delta,y+\delta]$ has length at least $2\delta/(C'\rho^3)$ for $0<\delta\le1$, by continuity and the derivative bound. Integrating over the translations with the Gaussian density at least $c\exp(-C \rho^2)$ gives conditional probability at least $c\delta\exp(-C\sqrt{|y|})$, absorbing $\rho^{-3}$.

Apply \eqref{replace} to a smooth cutoff between zero and one equal to one on this interval and supported on $[y-2\delta,y+2\delta]$, with third derivative $O(\delta^{-3})$. Average over the good data, using nonnegativity elsewhere. This gives
\[
 \Pro\{|F-y|\le2\delta\}
    \ge c\delta\exp(-C\sqrt{|y|})-C n^{-1/4}\delta^{-3}.
\]
At $y=k/n^2$ put $p=n^2p_n(k)$. By \eqref{latticegrad} the left side is at most $(4\delta+n^{-2})(p+C\delta)$. Taking $\delta=n^{-1/20}$ proves
\begin{equation}\label{modlower}
 n^2p_n(k)\ge c\exp(-C\sqrt{|k|}/n)-C'n^{-1/20}.
\end{equation}
For $|k|\le c_0n^2(\log n)^2$ choose $c_0$ so that $C\sqrt{c_0}<1/20$. For sufficiently large $n$ the error is absorbed into half the first term, uniformly throughout this range.

For the upper bound, \eqref{highmom} gives $\Pro\{|F|\ge |y|\}\le C\exp(-c\sqrt{|y|})$. By \eqref{latticegrad} the rescaled masses stay at least $p/2$ for a distance $p/(2C)$ along the lattice from $y$ away from zero. Including the first point gives at least $n^2p/(2C)$ such sites. Thus $p^2/(4C)$ is bounded by that tail probability. This proves the upper envelope and completes Theorem~\ref{shape}.

\sect{Weak convergence from the diagram formula}\label{sec:weak}

For the local limit theorem we need only weak convergence for $A/n^2$. The paper \cite{limits} gives an explicit stochastic integral for the limit and treats all finite orders. We give a separate proof here so that neither this identification nor a moment determinacy assumption is required.

\begin{lemma}\label{weak}
For random petals, labelled single-component grids and polygons with independent vertices of a fixed law giving planes mass zero, $A/n^2$ converges weakly and satisfies \eqref{highmom}.
\end{lemma}
\begin{proof}
\emph{Bounded kernels with ordered indices.}
In this proof take $n$ independent identically distributed records. Use independent continuous coordinates before ranking for both diagram models. For polygons they are the vertices, for grids the pairs $(X_i,Y_i)$, and for petals consecutive pairs of heights together with one independent extra height for the last strand. Treat this last variable separately at the boundary. Pairing the strands records parity inside each record. Using single strands would leave a dependence on the parity of long gaps. For polygons fix a projection generic almost surely, available by Fubini over directions for the countably many sample sizes. In each model the Gauss diagram formula writes $A$ as a fixed finite list of sums over at most eight distinct record indices in increasing order. The summands are bounded functions of the records, using also the extra boundary variable when needed. Index conditions require only equalities, order, immediate succession and contact with the two ends. The list and functions are independent of $n$.

Indeed two crossings involve at most four segments. For polygons and grids their endpoints involve consecutive records, including the possible wrap from $n$ to one. Crossing signs, overpasses and the order of visits on a common segment use only this information. Repeated indices are identified before summation. For petals fix which strand of each pair occurs. In the regular star with $L=2n+1$ strands, the line normals rotate by $\pi-\pi/L$. On a fixed strand the intersection with the strand $d$ steps ahead cyclically has coordinate proportional to $\tan(d(\pi-\pi/L)/2)$, using a common signed distance from the centre and measuring from the foot of the perpendicular. This follows by solving the two line equations. For even $d$ the tangent is $-\tan(\pi d/(2L))$, for odd $d$ it is $\cot(\pi d/(2L))$. The tangent is monotone within either parity and has opposite signs for the two parities. Thus the order depends only on parity and order of the cyclic offsets. Both follow from the ordered pair indices and chosen strands since $L$ is odd. Exclude neighbours and the strand itself. The signs were given in Section~\ref{sec:diagrams}.

\emph{Collecting the terms on each support.}
For a kernel with coordinate set $T$, write $E_i$ for integration in coordinate $i$ only. Expand the identity as $\prod_{i\in T}(E_i+(I-E_i))$. Each term retained on $S\subseteq T$ is centred in every retained coordinate. Sum all terms with exactly the same $S$, including the decision whether to retain the extra height. Distinct supports are orthogonal in $L^2$, since a variable in just one support integrates to zero. This is the Hoeffding decomposition.

For the ordinary indices of $S$ insert sentinels $0,n+1$. Specify every gap of length at most ten exactly, and mark every other gap as long. For each fixed pattern the collected function is a polynomial in the long gaps with coefficients in a fixed finite-dimensional space of bounded centred kernels. In fact, for each original summand we must count the ways to insert its omitted indices into these gaps. In a gap of length $s$ with $j$ inserted indices, the $j+1$ spacings sum to $s$. Impose the required unit spacings and use inclusion--exclusion on those forbidden to equal one. In each term with $l>0$ free spacings, assigning one to every spacing leaves $s-j-1$ units to distribute, giving $\binom{s-j-2+l}{l-1}$. This is polynomial throughout $s\ge11$, since $j\le8$. With no free spacing we would need $s=j+1$, impossible in a long gap. Short gaps have fixed counts. Multiply over gaps and sum over the finitely many terms.

Join consecutive indices and sentinels across short gaps. The clusters attached to sentinels are boundary variables at fixed offsets. Let $b$ be the number of free clusters. For large $n$ there are $b+1$ long gaps with sum $n+O(1)$. Fix a basis of the span in $L^2$ of the coefficient kernels for this pattern. Expand the entire collected function in that basis, adding contributions on the same support before taking degrees. Discard the zero polynomial. Let $d$ be the maximum degree of a nonzero coordinate polynomial in the long gaps. Then
\begin{equation}\label{degreecost}
                          2d+b\le4 .
\end{equation}
Indeed the sum of squared norms over such supports, divided by $n^{2d+b}$, tends by Riemann sums to the integral of the squared norm of the leading homogeneous part over the unit simplex of gaps, in the first $b$ gap coordinates. At least one coordinate of that part is a nonzero homogeneous polynomial. If the integral vanished, linear independence in $L^2$ and continuity in the gap proportions would force every leading coordinate to vanish on the open simplex and by homogeneity on the whole positive cone. For $b=0$ evaluate at the single gap proportion one. Orthogonality and $\E A^2=O(n^4)$ prove \eqref{degreecost}.

\emph{Approximation by finitely many time intervals.}
After division by $n^2$, terms with strict inequality in \eqref{degreecost} and terms of lower degree vanish in $L^2$. The others have a factor $n^{-b/2}$ times a continuous polynomial weight in the normalized gaps and a fixed kernel. Approximate each kernel in $L^2$ by a finite sum of products of bounded one-coordinate functions centred in each retained coordinate. This is possible by density of rectangular simple functions followed by the centring projections. The resulting $L^2$ error is bounded by a constant times the kernel error uniformly in $n$, by orthogonality and the $O(n^b)$ choices of support.

Partition time into $J$ equal intervals. Discard configurations with two free cluster starts in the same interval or a start within a fixed large number of indices of any interval endpoint. Choose this margin greater than twice the largest cluster span plus twenty. At most $O(n^b/J)+O_J(n^{b-1})$ supports are lost for $b>0$, so the squared error is $O(1/J)+O_J(1/n)$. Approximate the normalized polynomial weights by their values at the interval endpoints, with uniformly vanishing error as $J\to\infty$ after $n\to\infty$.

For fixed $J$ and distinct ordered intervals the sum of each tensor product now factors into a boundary function and one normalized sum per free cluster. Each sum uses translates of a fixed bounded centred function of finitely many consecutive records, divided by $\sqrt n$. All such sums in one interval converge jointly to a centred Gaussian vector, possibly singular. For clarity, the covariances converge by summing the finitely many nonzero lag covariances. For each linear combination divide the interval into blocks of length $\lfloor n^{1/3}\rfloor$ separated by gaps longer than the dependence range. The omitted normalized sum has vanishing variance by the finite range. The independent remaining block sums have maximum normalized size $O(n^{-1/6})$, so the triangular array central limit theorem applies, with the zero variance case immediate. Cram\'er--Wold gives joint convergence. By the margins the interval vectors are independent of each other and of the joint boundary vector, whose law is fixed. This proves convergence of each finite approximation by the continuous mapping theorem. The uniform $L^2$ errors then prove weak convergence, for instance by testing bounded Lipschitz functions and using tightness from the second moment.

\emph{Higher moments.}
For completeness, the same decomposition gives the norm estimate in \eqref{highmom} for petals. For each fixed pattern every normalized summand is bounded by $C n^{-b/2}$ by \eqref{degreecost}, since all coefficient functions are bounded, and $b\le4$. For even $r$ expand the $r$th moment of the pattern sum. If $b=0$ the bound is immediate. Otherwise sort the $m=br$ free starts, allowing repetitions, and join neighbours within a fixed distance larger than twice every cluster span and boundary extent, including the sentinels. A component away from the boundary consisting of one start forces mean zero, by centring. Thus there are $h\le m/2$ interior components. For $n>4r$ the number of choices is bounded by
\[
                 C^m m!\sum_{h\le m/2}\frac{n^h}{h!}.
\]
Indeed specify the short gaps and their lengths, the first indices of the interior components in order, and the permutation of the labels. Components meeting an endpoint can be filled from that endpoint. Multiplying by $C^r n^{-m/2}$ and bounding the sum by $2n^{m/2}/(m/2)!$ gives an $L^r$ norm at most $C r^{b/2}$. Sum over the finitely many patterns. For $n\le4r$ the deterministic estimate suffices.
\end{proof}

\sect{Local limits, residues and the moment problem}\label{sec:local}

The Fourier bound passes to mixtures of straight configurations. In particular it holds for exchangeable vertices in general position by independent random reordering. For any sequence of the models in Theorem~\ref{decay} along which $F=A/n^2$ has a weak limit, denote its characteristic function in the $e(t)$ convention by $\phi$. The functions
\[
       \Phi_n(s)=\mathbf1_{\{|s|\le n^2/2\}}\phi_n(s/n^2)
\]
converge pointwise to $\phi(s)$ and are bounded by $C\exp(-c|s|^{1/22})$. Fourier inversion gives the limit a smooth density $f(x)=\int_\R e(-sx)\phi(s)\,ds$. For every fixed $j\ge0$, inversion on the lattice gives
\[
 n^{2+2j}\Delta^j p_n(k)
  =\int_\R e(-sk/n^2)
       \bigl[n^2(e(-s/n^2)-1)\bigr]^j\Phi_n(s)\,ds.
\]
The factor after the first exponential converges in $L^1$ to $(-2\pi i s)^j\phi(s)$ by dominated convergence. This proves the uniform local limit in Theorem~\ref{localthm} for every derivative, including the ordinary local limit at $j=0$. Lemma~\ref{weak} supplies convergence for the three random models. For deterministic straight configurations the assertion applies along every weakly convergent subsequence, which exist by the second moment bound.

For independent vertices we may average both inequalities of Theorem~\ref{shape} over the vertex set, since the constants and $n_0$ are uniform. Approximating any real $x$ by $k/n^2$ and using the point bounds proves
\begin{equation}\label{densitytails}
         c\exp(-C\sqrt{|x|})\le f(x)\le C\exp(-c\sqrt{|x|}).
\end{equation}
In particular $f$ is positive everywhere. Its maximum is attained, and uniform convergence on the lattice and approximation of a maximizer by lattice points give $n^2p_*\to\max f$. For any integers $k_n=o(n^2)$ we have $n^2p_n(k_n)\to f(0)>0$. This includes zero itself, which is shared by many knot types. These constants are specified by the limiting law and are not numerical evaluations.

\paragraph{Residues.}
For $2\le q\le n^2$ the same estimates give
\begin{equation}\label{residue}
 \max_{u\bmod q}\left|q\,\Pro\{A\equiv u\bmod q\}-1\right|
 \le C\exp\!\left(-c(n^2/q)^{1/22}\right)
\end{equation}
for straight configurations and diagrams. Indeed sum the Fourier bound at $j/q$, $1\le j<q$, pairing opposite frequencies. The resulting series is bounded by the right side by reserving half the exponent for the first term and summing the other half with $n^2/q\ge1$. For diagrams the exponent is again $1/6$, and for a fixed modulus \eqref{rankadj} gives exponential decay in $n$. Thus the relative error tends to zero for every $q=o(n^2)$. At order $n^2$ there is instead a periodized limit. Along a sequence with weak convergence as above, if $q_n/n^2\to\lambda>0$ and $u_n/n^2\to x$, then
\[
     q_n\Pro\{A\equiv u_n\bmod q_n\}
       \longrightarrow \lambda\sum_{j\in\mathbb Z}f(x+j\lambda).
\]
Sum the ordinary local limit along the progression, using the upper envelope for domination.

\paragraph{Why the moments do not suffice.}
All moments converge by \eqref{highmom} and weak convergence. Yet they do not determine this distribution among probability laws on the line. In fact, choose $a$ larger than the constant in the lower exponential of \eqref{densitytails} and set
\[
      h(x)=\exp(-a\sqrt{|x|})\cos(a\sqrt{|x|}).
\]
Odd moments of $h$ vanish by symmetry. For even powers $2j$, substitution $s=\sqrt{x}$ on the positive half-line gives the full integral
\[
   \int_\R x^{2j}h(x)\,dx
       =4(4j+1)!\operatorname{Re}\!\left[(a(1-i))^{-(4j+2)}\right]=0,
\]
where the real part is taken after exponentiation. By \eqref{densitytails}, $|h|\le C'f$, so $f+\epsilon h$ gives distinct probability densities with the same moments for all sufficiently small real $\epsilon$. This is a Stieltjes-type perturbation. Alternatively \eqref{densitytails} gives $\int_{\R}\log f(x)\,(1+x^2)^{-1}\,dx>-\infty$, so Krein's criterion \cite{krein} gives indeterminacy directly.

\sect{Separating knot types with the Jones polynomial}\label{sec:jones}

We give a first proof of superpolynomial decay for any prescribed Jones polynomial on a tame embedding of $K_n$. Section~\ref{sec:conway} improves the constant and treats both polynomials. We track the growth with the order of the invariant. Here $\log$ is natural and $\nu_2$ extends to nonzero rationals by subtraction, with $\nu_2(0)=+\infty$. In this section take $L=\log n\ge80000$. We obtain a uniform bound $\exp(-L^2/20000000)$ for each prescribed Jones polynomial.

\paragraph{The coefficients and their order changes.}
Use the Jones polynomial with unknot value one and
$t^{-1}V_+-tV_-=(t^{1/2}-t^{-1/2})V_0$, as in \cite[Remark~3.2 and Theorem~3.2]{funar}. Reversing a knot preserves $V$. For an $a$-component link the powers of $t$ lie in $(a-1)/2+\mathbb Z$, by the unlink formula and reduction to descending diagrams by the skein relation. Smoothing changes $a$ by one in absolute value. Thus $J_m(K)=[x^m] V_K(1+x)$ is integral for knots, including the contributions from negative powers of $t$.

We recall the finite type calculation \cite{bl} in our normalization. Write $c(S)$ for the number of circles after oriented smoothing of the chords in $S$, ignoring the others. Then $J_m$ has order at most $m$ and weight
\begin{equation}\label{jweight}
 W_m(P)=\sum_{S\subseteq P}2^{m-|S|}(-2)^{c(S)-1}.
\end{equation}
Indeed $V_+-V_-=(t^2-1)V_-+t(t^{1/2}-t^{-1/2})V_0$. Each application costs a power of $x$ and the two linear coefficients are $2,1$. At $t=1$ crossing changes preserve the value and the $a$-component unlink gives $(-2)^{a-1}$.

Set $d=2m-1$ for $m\ge2$. Start with label $1$, insert each successive label $2,\ldots,d$ at either end of the word and append a final label $v$. For a matching $P$ on these labels let $c_P$ be the sum of its weights \eqref{jweight} over the insertion choices, with a sign $(-1)$ for each left insertion. For
\[
        P_0=\{(2,3),(4,5),\ldots,(2m-2,2m-1),(1,v)\}
\]
we have
\begin{equation}\label{star}
                        c_{P_0}=(-1)^m 3\cdot 2^{2m-3}.
\end{equation}
Indeed if two successive labels paired in $P_0$ are put at the same end, their chord has adjacent endpoints and the weight vanishes by the first Reidemeister move. In each remaining word the chord $(1,v)$ meets all the others, which are nested. With no central chord in $S$, smoothing $j$ other chords gives $j+1$ circles, so these terms sum to zero. The centre alone contributes $-2^m$. Smoothing the centre and $j\ge1$ other chords gives $j$ circles. The centre splits the circle in two, the first spoke joins them and each further nested spoke cuts off one more circle. The contribution is
\[
   2^{m-2}\sum_{j=1}^{m-1}(-1)^{j-1}\binom{m-1}{j}=2^{m-2}.
\]
Thus the weight is $-3\cdot2^{m-2}$ in all $2^{m-1}$ surviving words, each of sign $(-1)^{m-1}$.

For $d$ blocks $U=(u_1,\ldots,u_d)$ and a final block $v$, each an ordered quadruple as in \eqref{switch}, set
\begin{equation}\label{jmatrix}
       C(U,v)=\sum_{P\in\cP_m}c_P\prod_{\{i,j\}\in P}\ell_{ij}
\end{equation}
using labels $1,\ldots,d,v$ for their exchange cycles. We next select a large matrix of such expressions. The essential point is to select \emph{one pair at a time}.

\begin{lemma}\label{survive}
Call a vertex fresh if it lies outside a fixed used set. Let $B$ be bilinear on pairs of vertex-disjoint integral $1$-cycles on fresh vertices, with
\[
 B(X,Y)=\lambda\lk(X,Y)+\sum_{i=1}^b f_i(X)g_i(Y)=\lambda\lk(X,Y)+E(X,Y),
\]
where $\lambda$ is a nonzero rational and all $f_i,g_i$ are rational linear functionals on the cycle space of the complete graph on the fresh vertices. On any set of $s=12b+24$ fresh vertices there are disjoint ordered quadruples with
$\nu_2 B(D,D')\le \nu_2(\lambda)+4$.
In particular a uniformly random pair on any larger available vertex set succeeds with probability at least $s^{-8}$.
\end{lemma}
\begin{proof}
Reserve two vertices. In fact $s\ge12b+11$ suffices. On the rest take opposite sets with triangle linking matrix of rank greater than $b$ modulo two by Theorem~\ref{rank}. If all entries of $B/\lambda$ on these triangles had positive valuation then the entries of $E/\lambda$ would have odd denominators in lowest terms and would reduce to the linking matrix modulo two. This contradicts the vanishing over $\mathbb Q$ of every minor of size $b+1$. Choose the resulting triangle pair and use \eqref{switch} with a different reserve on each side. Multiplication by $4^2$ adds four to the valuation, and some summand has valuation at most that of the sum. Sample an $s$-set before the two quadruples to get the probability claim.
\end{proof}

\begin{lemma}\label{windows}
Let $2\le m\le M=\lfloor(\log n)/20000\rfloor$, $R=\lfloor n^{1/20}\rfloor$ and $k=\lfloor n/(8mR)\rfloor$. Lay out $R$ successive groups of $d$ windows each, followed by $R$ final windows, each window containing $k$ ordered quadruples in a uniform permutation of the vertices. Ignore the remaining tail. There is a selection rule depending only on this initial permutation and revealing at most $\lfloor k/2\rfloor$ blocks per window. Except with probability at most $\exp(-n^{1/3})$ it chooses a single quadruple in every window so that the $R$ tuples $U_i$ and final blocks $v_j$ give
\[
              \nu_2\det(C(U_i,v_j))_{i,j\le R}\le (6m-3)R\le 6mR .
\]
\end{lemma}
\begin{proof}
Extend a nonsingular $r$-by-$r$ matrix, starting with $r=0$. In group $r+1$ take the first $m-1$ pairs of $P_0$ in the order displayed. After choosing $a$ pairs let $\lambda_a$ be the sum over all matchings agreeing with $P_0$ on the still unchosen pairs, with coefficient $c_P$ and with only the $a$ links among chosen endpoints included. Thus $\lambda_0=c_{P_0}$. With the next two cycles variable,
\[
           \lambda_{a+1}(X,Y)=\lambda_a\lk(X,Y)+E_a(X,Y).
\]
Every term of the remainder pairs $X$ with one of $2a$ previously chosen cycles of this group and $Y$ with another. Collecting by the partner of $X$ bounds its rank by $2a$. Indeed, for each such partner $Z$ the factor $\lk(X,Z)$ is linear in $X$ and its coefficient is linear in $Y$, both on the cycle space of the fresh vertices. Use Lemma~\ref{survive} to increase the valuation by at most four at this step.

For the last pair use the windows of $u_1$ and $v_{r+1}$. The same expression now gives the new diagonal entry. Subtract the new row on the old columns times the inverse of the old matrix times the old rows on the new column. This adds at most $r$ to the rank of the remainder because the row is linear in $X$ alone and the column in $Y$ alone. The resulting Schur complement multiplies the previous determinant, with the empty determinant one. Another application of Lemma~\ref{survive} gives valuation at most $2m-3+4m$ for this multiplier.

For an integral version, let $P_r$ be the old determinant and use the successive scores $P_r\lambda_a$ for $0\le a<m$. The final score is $P_{r+1}$ by the Schur complement formula. These scores, including those on trial triangle pairs, are integers. At the last step the correction contains the adjugate of the old matrix. On a $(b+1)$-square triangle minor with odd linking determinant, the error matrix after scaling has zero determinant by the rank bound. For each triangle pair the nine quadruple scores sum to sixteen times its score by \eqref{switch}. This gives exactly the integer data of Lemma~\ref{survive} after clearing denominators. Starting each row with $P_r c_{P_0}$, its $m$ successful steps each lose at most four powers of two. Thus the valuation increases by at most $(2m-3)+4m=6m-3$ per row. We round up to $6m$ in the probability bound.

Number stages by $i=mr+a$, $0\le r<R$, $0\le a<m$. At each stage try the paired blocks in order. For an initial permutation $\omega$ let $Q(\omega,i,t)$ be the next integral score on the two trial blocks of index $t$, starting at zero, using the earlier greedy choices. This is $P_r\lambda_{a+1}$ with the trial pair substituted, including the Schur correction in the last step. Set unused scores on unreachable stages to zero. With $v=\nu_2(P_r\lambda_a)$, accept the first score not divisible by $2^{v+5}$. Each window occurs in only one stage. Hence $\lfloor k/2\rfloor$ trials per stage leave at least half the blocks in every window unexposed.

Let $H_{i,t}$ consist of the outcomes reaching stage $i$ and failing its first $t$ trials. We may include an auxiliary string of unused bits, held fixed throughout. Fix a stage and a trial and partition the outcomes in $H_{i,t}$ by their exposed histories. Within a history, fix a list of $12b+24$ fresh positions from the unexposed blocks of the two current windows, starting with the eight to be tried. Choose the list before looking at these labels. There are at least $4k$ such positions, more than $12b+24$ for $b=2m+R$ in the stated range. Each ordered choice of eight distinct indices defines a permutation moving them to the front in that order, with the others kept in relative order. The procedure before this trial reads only exposed labels, so rearranging the labels on the list in this way maps the outcomes with a given history bijectively to themselves. For each fixed index tuple, these bijections on the disjoint history classes fit together to give a single permutation preserving $H_{i,t}$ and the incoming score $P_r\lambda_a$. Use the identity for repeated indices and outside the histories still searching. Lemma~\ref{survive} guarantees that for each input at least one of these permutations produces a success. Indeed the nine scores for any entry of the triangle minor above are values of this same table on the corresponding reordered outcomes. Counting inverse images shows that the fraction that succeed is at least $(12b+24)^{-8}$. With $b=2m+R$ throughout, the total failure probability is at most
\[
       mR\exp\big(-\lfloor k/2\rfloor/(12b+24)^8\big)\le e^{-n^{1/3}}.
\]
For the last inequality, $m\le n^{1/40}$ and $12b+24\le48R\le4k$. The number of trials is at least $n/(32mR)$, so the exponent before the minus sign is at least $n^{21/40}/(32\cdot48^8)\ge2n^{1/3}$. This absorbs the prefactor $mR\le n^{3/40}$. The determinant estimate follows by multiplication.
\end{proof}

\paragraph{A short range of frequencies.}
Take $q=2^{\lfloor(\log_2 n)/200\rfloor}$ and $H=\lfloor q/2^{24M+1}\rfloor$. We claim that for every nonzero integer vector $(a_2',\ldots,a_M')$ with $|a_j'|<H$,
\begin{equation}\label{jointj}
 \left|\E e\left(q^{-1}\sum_{j=2}^M a_j' J_j(K)\right)\right|
                   \le \exp(-n^{1/40}).
\end{equation}
Let $m$ be the highest active index. Use Lemma~\ref{windows} with this $m$. After taking the initial permutation, apply independent fair middle swaps to \emph{all} blocks. Also use independent fair insertions within each group as in \eqref{star}, moving whole windows. The last $R$ windows remain in order. Take bit one to mean the displayed middle order or a right insertion, respectively. For every fixed collection of randomizing bits this is a fixed permutation of positions, hence the law stays uniform. Index the swap bits by the original blocks before insertion. The selection in the lemma used only the initial permutation. To use a fixed number of fair bits even on failure, designate the first block in each window on that event. Conditional on the initial permutation, this division of the swap bits into selected and unused bits is a bijection on the full cube. The map from all the data to the output permutation together with the full original randomizing bits is bijective. Indeed, undo the fixed position permutation for those bits and recompute the selection. Thus averaging over the initial permutation and unused bits, then over the selected and insertion bits, preserves the expectation of every function of the tour.

In the preceding count, index the unused bits in the order of the unselected blocks. Each trial permutation acts on the initial permutation and leaves this auxiliary bit string fixed. Condition on the initial permutation with successful selection and on the unused bits. Apply \eqref{cs} to $d+1$ vectors of selected middle bits, one per role including the final role, and $d-1$ vectors of insertion bits, one per insertion stage. Put the final role in slot zero and subtract the second copy from the first in every slot. Reversing a bit convention throughout either family preserves the sign since $2m$ and $2m-2$ are both even. The power on the left is $T=2^{4m-2}$. Fix the insertions first. In the multilinear expansion in the selected $\{0,1\}$ bits, which has degree at most $2m$, the coefficient on $2m$ bits is their mixed difference, since writing each sign as $2x-1$ with $x\in\{0,1\}$ cancels the factor $2^{-2m}$. By Lemma~\ref{exchange} the $2m$ middle differences kill every lower order and leave only monomials of $J_m$ with one selected bit in each role. For each such transversal the connectors between windows may change with the insertions, but the individual exchange cycles do not. Hence its coefficient depends on the insertions only through the relative cyclic order of the chosen blocks. If a transversal uses different groups for the first $d$ roles, consider the first role $j$ outside the group of role one. Its insertion has no effect on the relative order of the blocks of this transversal. In its group no earlier role belongs to the transversal, and later roles are put at the ends. Insertion at that stage in other groups likewise has no effect since role $j$ is absent there. Its difference therefore vanishes.

Within a group the order differences produce precisely \eqref{jmatrix}, taking right insertion as positive. Write $C=(C(U_i,v_j))$, let $\xi$ be the vector of difference variables for the final blocks and put $Y=C\xi$. Conditional on $\xi$ the differenced phase is
\[
            \frac{a_m'}{q}\sum_{i=1}^R Y_i\prod_{\ell=1}^{4m-3}\xi_{i\ell},
\]
with independent remaining difference variables. Averaging the exponential gives a product of nonnegative factors
\[
             1-2^{-(4m-3)}\big(1-\cos(2\pi a_m'Y_i/q)\big).
\]

Set $h=24m+1$ and fix the second bit vector in the difference $\xi$. Every fibre of $Y\bmod 2^h$ contains at most $2^{\lfloor R/4\rfloor}$ first bit vectors. To see this, subtract one member of a nonempty fibre from all the others. Choose $r$ of these integer differences whose reductions form a basis for their span modulo two. Complete to a basis modulo two and lift the new columns arbitrarily, retaining the original $r$ differences as the first columns of a matrix $W$. Its determinant is odd. Each of the first $r$ columns of $CW$ is divisible by $2^h$, so $hr\le\nu_2\det C\le6mR$. Reduction is injective on the original binary vectors, which therefore number at most $2^r$.

Put $s=\lfloor R/(100L)\rfloor$. At most $(1+R2^h)^s$ residue vectors have at most $s$ nonzero entries, by listing positions and values with blanks. Their total probability is at most
\[
 (1+R2^h)^s 2^{\lfloor R/4\rfloor-R}\le e^{-R/4},
\]
since $\log(1+R2^h)\le L$. For each visible entry $Y_i\not\equiv0\bmod 2^h$, we have $q\nmid a_m'Y_i$ because $q$ is a power of two and $0<|a_m'|<H\le q/2^h$. The cosine gap is at least $8/q^2$, by $1-\cos(2\pi x)=2\sin^2(\pi x)$ and concavity of sine on $[0,\pi/2]$. Averaging over $\xi$ bounds the conditional modulus by
\[
 \left(e^{-R/4}+\exp\left(-8s\,2^{-(4m-3)}/q^2\right)\right)^{1/T}.
\]
Indeed all factors are in $[0,1]$. To make the constants explicit put $z=n^{1/40}$. We have $\log R\ge L/20-1$, $\log(100L)\le L/100$ and $\log s\ge L/25-2$. Since $T\le e^{L/5000}$ and $q^2\le e^{L/100}$, both $R/4$ and $8s\,2^{-(4m-3)}/q^2$ exceed $4Tz$. Thus the conditional modulus is at most $(2e^{-4Tz})^{1/T}\le e^{-z}/2$. The failed selections cost at most another $e^{-z}/2$, proving \eqref{jointj}.

\paragraph{From frequencies to prescribed values.}
Use the nonnegative polynomial
\[
        F_H(x)=H^{-2}\left|\sum_{j=0}^{H-1}e(jx)\right|^2 .
\]
It equals one at zero. Its Fourier coefficients are nonnegative, supported in $|a|<H$, sum to one and have constant term $1/H$. For any integers $b_j$, the product of $F_H((J_j-b_j)/q)$ over $2\le j\le M$ majorizes the indicator of simultaneous agreement modulo $q$. Expand and apply \eqref{jointj} to get
\begin{equation}\label{jointjbound}
 \Pro\{J_j\equiv b_j\bmod q,\ 2\le j\le M\}
      \le H^{-(M-1)}+e^{-n^{1/40}}\le e^{-c(\log n)^2},
\end{equation}
with $c=1/20000000$. Indeed $q\ge n^{1/200}/2$ and $2^{24M+1}\le 2n^{24\log(2)/20000}$ give $H\ge n^{1/250}$ even after rounding down. Also $M-1\ge L/40000$, so the two terms are each at most $\exp(-L^2/10000000)$, which absorbs the factor two after halving the exponent. This proves the assertion for an arbitrary prescribed Jones polynomial. We make no equidistribution claim for this vector. The short frequency range avoids the small powers of two at which congruence restrictions can persist.

\sect{Simultaneous residues and the unknot}\label{sec:conway}

Fix $L=\log n\ge80\,000$, $r=\lfloor L/1000\rfloor$ and a prime $p$ in $[n^{1/200},2n^{1/200}]$. Such a prime exists by Bertrand's postulate applied to $\lfloor n^{1/200}\rfloor$. Put
\[
       \mathcal V(K)=(J_2,J_3,\ldots,J_{2r},a_4,a_6,\ldots,a_{2r}),
       \qquad D=3r-2 .
\]
For a vector $Z$ of length $d$ we measure uniformity at modulus $N$ by
\[
       E_N(Z)=\max_{b\in(\mathbb Z/N\mathbb Z)^d}
             \left|N^d\Pro\{Z\equiv b\bmod N\}-1\right|.
\]

\begin{theorem}\label{jointcon}
For every straight embedding, both diagram models and every almost surely simple polygon with exchangeable vertices, we have
\begin{equation}\label{eq:sameknot}
              E_p(\mathcal V(K))\le \exp(-n^{1/60}).
\end{equation}
In particular every prescription occurs on a single knot. The same relative error holds for the list $(a_2,a_4,\ldots,a_{2r})$ alone.

There is a power of two $q\ge n^{1/201}$ common to all tame embeddings. In each embedding, for either choice $B_i=a_{2i}$ for all $i$ or $B_i=J_{2i}$ for all $i$,
\begin{equation}\label{eq:pairedcells}
    E_q\big((\lfloor B_i/2\rfloor)_{i=1}^r\big)\le \exp(-n^{1/60}).
\end{equation}
\end{theorem}

In \eqref{eq:pairedcells} the cell $b$ contains the residues $2b$ and $2b+1$ modulo $2q$, also for negative coefficients. The assertion leaves open how the mass splits between the two residues. In \eqref{eq:sameknot} the omission of $a_2$ is necessary. In the normalization of Section~\ref{sec:jones},
\begin{equation}\label{eq:normalization}
                         J_1=0,\qquad J_2=-3a_2 .
\end{equation}
Indeed the Jones skein relation at a self crossing of a knot gives no change of the linear term. For a two-component link the linear term changes by $-3$ at a crossing between components and by zero at a self crossing, by the unlink values at $t=1$. It is therefore $-3$ times the linking number. Comparing quadratic terms at a knot crossing gives precisely this linear term of the smoothing. The Conway skein relation gives the linking number for the change of $a_2$, proving \eqref{eq:normalization} by reduction to the unknot. Since $p>3$, projection and rescaling give the stated Conway marginal.

\paragraph{Choice of the highest order.}
We prove Theorem~\ref{jointcon} by estimating one nonconstant character at a time. Kolaitis and Kopparty \cite[Section~3.2, Lemmas~3.3 and~4.1]{kk} used differences to isolate disjoint highest degree monomials in random graph counts. Here we must also separate two measurements of the same order. In the first edition the Conway argument used the additive quantities $m[z^m]\log\nabla_K$, with a choice of prime avoiding their exceptional weights. Compare the discrete logarithm of Conant \cite[p.~1]{chir}. We work directly with the coefficients.

Let $m$ be the highest order with nonzero frequency, taking Jones last in a tie. The order $m$ Conway weight of a matching $P$ is $U_m(P)={\bf1}_{\{c(P)=1\}}$, since smoothing all $m$ crossings leaves the constant term of the Conway polynomial. For even $m$ the Jones weight satisfies
\begin{equation}\label{eq:modfour}
                         W_m(P)\equiv U_m(P)\pmod4 .
\end{equation}
In \eqref{jweight} each power $m-|S|+c(S)-1$ of two is even, since each smoothing changes the parity of the circle count. Only $S=P$ with $c(P)=1$ has power zero.

Use $g=\lfloor n^{1/20}\rfloor$ groups. Each has $m$ designated pairs of windows, one window per end. Each end carries a binary exchange. Think of the $2m$ ends as $2m$ rows of $g$ bits each. Taking an ordinary difference in one bit from each row eliminates all lower orders by Lemma~\ref{exchange}. At order $m$ it gives a sum over matchings of the $2m$ selected ends, in their actual traversal order, with each weight multiplied by the product of its links. We describe two orders and then specify how to realize the required links. The groups are consecutive throughout.

\paragraph{A star for Jones.}
For \eqref{eq:sameknot} the only nonzero links are between the two ends of a designated pair in the same group. Each is a unit modulo $p$. If the active coefficient is Jones, order the ends of one group as
\[
           0,1,2,\ldots,m-1,0,m-1,\ldots,2,1 ,
\]
using the two occurrences of a label for the two ends of its pair. Thus the central chord meets all the other chords, which are nested. A selection split between groups has zero weight. Indeed, if a pair is split its link vanishes. Otherwise some nonempty group lacks the centre and contains only nested chords, one with consecutive endpoints. For a single group, the star calculation in Section~\ref{sec:jones} gives $-3\cdot2^{m-2}$ times the product of the links. For even $m\ge4$ the weight is zero modulo four. By \eqref{eq:modfour} the Conway weight, which is zero or one, vanishes exactly. Thus even a nonzero simultaneous Conway frequency in degree $m$ makes no contribution. There is no such frequency in degree two.

\paragraph{A wheel for Conway.}
Here $m$ is even. Within a group, write the ends of chord $i$ as $x_i,y_i$, with $i$ modulo $m$. Place the boundaries $i=0,\ldots,m-1$ in order. At boundary $i$ put $(y_i,x_{i+1})$ in that order for $b_i=0$ and in reverse order for $b_i=1$. The $m$ independent bits $b_i$ in each group give $m$ additional rows of order choices. In this order, full smoothing gives one circle exactly when all bits of one parity are one and some bit of the other parity is zero.

To check this, colour the endpoints by numbers constant along each smoothed circle, denoting their colours also by $x_i,y_i$. Smoothing takes each endpoint to the successor of its partner. Inside boundary $i$ this requires $x_i=x_{i+1}$ if $b_i=0$ and $y_i=y_{i+1}$ if $b_i=1$. Across the next gap it requires
\[
    b_i x_i+(1-b_i)y_{i+1}
     = b_{i+1} x_{i+2}+(1-b_{i+1})y_{i+1}.
\]
Consequently $d_i=x_i-y_i$ satisfies $b_i d_i=b_{i+1}d_{i+2}$. Conversely a solution gives colours $x_i=-b_i d_{i+1}$, $y_i=x_i-d_i$ by substitution. If all $d_i=0$, the inside equations make every colour equal. On the even indices the determinant of this cyclic system is the product of the even bits minus the product of the odd bits, and on the odd indices the sign is reversed. This follows by expanding along the two possible cyclic choices, also giving $b_0-b_1$ for the one-variable even system when $m=2$. Thus all colourings are constant precisely in the stated case.

Writing $B_0,B_1$ for these two products, the weight is $B_0+B_1-2B_0B_1$. Its full order difference is $-2$. For a selection of ends, a particular order bit can matter only when both ends at its boundary have been chosen in its group. If a pair is split, the product of the paired links vanishes. Otherwise, going around the boundaries shows that all $3m$ chosen bits must belong to the same group for a nonzero difference. The diagonal value is
\begin{equation}\label{eq:wheel}
                           -2\prod_{i=0}^{m-1}\ell_i,
\end{equation}
where $\ell_i$ links the two ends of pair $i$. In particular this is a unit modulo $p$. The last difference kills all dependence on unselected bits. In detail, after choosing one exchange per end, each boundary depends on at most one order bit, so the difference in a full set of boundary rows has no higher terms.

\paragraph{Finding the pairs for \eqref{eq:sameknot}.}
Put $X=n^{1/160}$ and $M=mg$. Then $X\ge e^{500}$, $g=\lfloor X^8\rfloor$ and $m\le L/500\le\sqrt X/100$. The last inequality follows at $L=80\,000$ and the ratio of the right side to $L$ increases thereafter. Allocate $T=\lfloor n/(32M)\rfloor$ trials to each pair of windows. The following search fails with probability at most $\tfrac12\exp(-X^4)$.

In a straight embedding separate the vertices into $M$ slabs of nearly equal size by projecting on a generic line. Assign a different slab to each partnership. Try the two quadruples in corresponding slots together. Require all eight vertices to lie in the assigned slab and their exchange link to be nonzero. Examine one partnership in isolation. During its $T$ trials, even after all earlier labels in these two windows are exposed, at least $n/(2M)$ vertices of the slab remain. The conditional probability of success is at least $(4M)^{-8}(5/28)$ by Lemma~\ref{facebound}. Different slabs have zero mutual links. An exchange cycle uses at most six directed segments, so counting passages in a regular projection bounds the absolute value of its link with another by $36$.

For diagrams use independent uniform variables before ranking, as in Section~\ref{sec:diagrams}. Starting at position zero, give each of the $2M$ windows $T$ blocks of six consecutive positions. This uses $12MT\le 3n/8<n$ positions. Number the offsets within a block from zero. For petals take the pair of strands at offsets $1,2$. For grids take the levels at $3,4$ and the three horizontal coordinates at $3,4,5$. Leave all other levels fixed. Each chosen pair has a fixed neighbour on either side, and distinct blocks use disjoint variables. Exchanging two windows of length $6T$ preserves the starting parity of every petal pair.

Match blocks of equal index in the two windows of a partnership. Partition the height range into $M$ equal intervals and subdivide each into four equal parts. In the assigned interval require the first member of the partnership to have its two heights in parts one and three, the other in parts two and four, ignoring order within each pair. For grids also require the two triples of horizontal coordinates to fall in sixths of the unit interval numbered $(0,2,4)$ and $(1,3,5)$. Thus each joint trial has probability at least $6^{-6}(4M)^{-4}$. The absolute links are four for petals and three for grids, by Section~\ref{sec:diagrams}. Any other partnership has disjoint height range and hence zero link. The sign for a designated pair stays fixed under the order choices. Its ends are at different boundaries, and whole blocks move between positions of the same parity.

In both cases a union bound over partnerships gives at most
\[
          M\exp\{-T/(100M)^8\}\le \tfrac12\exp(-X^4).
\]
Indeed $M\le X^9$ and $T\ge X^{149}$. Use the first successful trial. Membership in a slab or interval and the nonzero link test disregard the hidden exchanges. Reordering entire windows for a fixed array of order bits preserves the initial law. One may sample the initial ordering, independently randomize all the exchange bits and perform this reordering last. Conditioning on the initial data and the unused bits leaves the selected bits and the order bits fair and independent. This argument also permits a common small perturbation of all the straight vertices keeping every tour in its knot class.

\paragraph{Binary matrices for arbitrary edges.}\label{par:binary}
For the tame case we need many separate pairs of windows with odd link, and all unwanted links even. The same construction will prove the parity limit. We give it for $P$ pairs with $w=4P+1$, $S=Pw\le X^{17}$. In the application to \eqref{eq:pairedcells}, $P=mg$, so the size condition follows from $m\le\sqrt X/100$.

First build an invertible $w$-by-$w$ matrix of links modulo two between the two windows of each pair. Use $w$ successive stages per pair, adding a row and a column together. Suppose the current invertible matrix has size $j<w$. On any set of $12j+39$ fresh vertices a successful choice of the next two disjoint quadruples exists. Reserve two disjoint triples $A,B$. On the remaining $12(j+2)+9$ vertices Theorem~\ref{rank} gives a triangle matrix of rank greater than $j+2$. For a row triangle $U$ take the three consecutive quadruples in the concatenation of $U$ and $A$, and for a column triangle $V$ do the same with $V$ and $B$. Modulo two the sum of the three exchange cycles is the sum of the two triangles, by cancellation in \eqref{switch}. Summing each three-by-three rectangle of links therefore recovers the triangle matrix up to a row term and a column term. Its rank falls by at most two. The matrix of candidate links has rank greater than $j$, whereas the Schur correction through the previous $j$ rows and columns has rank at most $j$. Some entry extends the invertible minor, as required.

Use $\lfloor n/(16S)\rfloor$ trials of eight fresh positions in each stage, reserving half the ordering. At each trial the next ordered eight labels are a uniform sample from those still available. Equivalently sample $12j+39$ labels first and choose an ordered eight from them. The chance of success is at least $(51S)^{-8}$. With the stages in any fixed order, the total chance of failure is bounded by
\[
    S\exp\{-\lfloor n/(16S)\rfloor/(51S)^8\}
      \le \tfrac12\exp(-X^4),
\]
since the floor is at least $X^{141}$ and $X\ge e^{500}$. For each stage choose the first extension. The test depends only on the links modulo two and is unchanged by reversing an individual exchange.

Now choose a vector over $\F_2$ in each window, regarded as a direction in which to switch the selected quadruples. Proceed pair by pair. Require the two current vectors to be orthogonal for the linking form to all previously chosen vectors. On each side this imposes at most $2(P-1)$ linear conditions. The dimensions remaining sum to more than $w$, so nonsingularity lets us choose vectors pairing to one. Symmetry gives the required orthogonality in both directions.

To use these vectors on the original probability space, first add independent fair background bits to all exchanges. One more independent bit per window adds its selected direction modulo two. For each fixed initial ordering and every choice of the extra bits, addition to the background is a bijection. For each fixed final array of exchanges and order choices, switching and permuting the windows preserves the uniform law. We can thus condition on the initial ordering and background when estimating the average over the extra bits. This avoids any assumption that a search outcome itself is a fresh random tour.

\begin{proof}[Proof of the parity limit \eqref{eq:paritylimit}]
Take $k=\lfloor X^4/4\rfloor$ and $P=2k$, so $S\le X^{17}$. Label the pairs $A_i,B_i$ for $1\le i\le k$. On the first side put the windows in order $A_1,B_1,\ldots,A_k,B_k$. On the other side use $A_k,B_k,\ldots,A_1,B_1$. Form the four rows of window bits, one per letter on each side. A fourth difference of $a_2$ modulo two takes one window from each row. Only interlacing chords contribute. By orthogonality the two $A$ indices must agree and the two $B$ indices must agree. Reversal of the order of the indices on the second side then forces all four to agree. Conversely, in that case the chords interlace and both factors are one. This argument uses the multilinearity of the top difference in the directions. It also follows by adding the single-switch differences, since terms of degree greater than four vanish.

Let $\eta$ be the conditional average of $(-1)^{a_2}$ over the four rows. Four applications of Cauchy--Schwarz as in \eqref{cs} give
\[
  |\eta|^{16}\le
     \E(-1)^{\sum_{i=1}^k u_i v_i w_i z_i}=(7/8)^k ,
\]
where the four vectors are independent uniform binary vectors. Indeed each product is one with probability $1/16$. Since $k\ge X^4/5$, $|\eta|\le\exp(-X^4/640)$. Include the chance of failure with the trivial bound one, then divide the absolute character average by two to bound the deviation from $1/2$. This proves \eqref{eq:paritylimit}.
\end{proof}

\paragraph{The wheel modulo four.}
For \eqref{eq:pairedcells} take $P=mg$ and use the wheel order. The top difference in the $2m$ exchange rows still has the matching formula, with effective integer links. To see this, telescope each multi-switch between its two bit values one ordinary switch at a time. Each selected switch has slope $1$ or $-1$ according to its background. In every resulting term the top difference is independent of the other switch values. Summing over the choices at each end therefore replaces each link by its bilinear sum with these signed slopes. The parities are exactly the pairings just constructed. The sign choices travel with the windows.

Modulo four, a matching differing from the designated matching contributes zero, since at least two edges join different pair labels, giving two even factors. For the remaining matching take the $m$ order differences. A boundary contributes only if both its ends have been chosen in the group of its order bit. If so at every boundary, the successive groups around the circle change once for each split designated pair. There cannot be exactly one change in a cyclic list. Thus either the choices are all in one group or at least two paired links are even. In the first case \eqref{eq:wheel} is twice an odd number. In the second case the product is divisible by four. By \eqref{eq:modfour} the same conclusions hold for the even Jones coefficients. In particular the resulting integer array of full differences is $2$ modulo four on the diagonal and zero modulo four elsewhere. Its off-diagonal entries can be nonzero integers.

\paragraph{From the differences to probabilities.}
For \eqref{eq:sameknot} use $N=p$. For \eqref{eq:pairedcells} choose the power of two $q$ with $2q\le p<4q$ and first work modulo $N=2q$ with the vector $(B_i-\epsilon_i)$, where the $\epsilon_i$ are independent uniform bits independent of the knot. A character with frequency $q$ in any coordinate has mean zero. For all remaining nonconstant characters the highest active multiplier $a$ is not divisible by $q$. Multiplication by $a$ therefore preserves nonvanishing modulo $2q$ for every integer congruent to $2$ modulo four.

There are $h=2m$ rows in the star calculation and $h=3m$ in the wheel calculation. Let $\phi$ denote the conditional mean of the character. Apply \eqref{cs} in all $h$ rows. In a row take the difference of two independent vectors of bits. In the resulting phase the full difference is the contraction of the array of single-entry differences against these $h$ vectors of differences. Indeed one can telescope one row at a time. A full single-entry difference is constant in the other bits, and terms of lower order disappear. This uses the choice of the last active coefficient and the vanishing of the tied Conway contribution in the star case.

Fix all but the last row. At a column where all $h-1$ earlier differences are nonzero, the last coefficient in the phase is nonzero modulo $N$. For the prime this follows from the exact diagonal. For $2q$ the contraction before multiplication by $a$ is twice an odd number, since all off-diagonal terms are divisible by four. The conditional average over a last-row difference with integer frequency $u$ is
\[
        \tfrac12(1+\cos(2\pi u/N))\le 1-4/N^2
                   \qquad(N\nmid u).
\]
Every such factor is nonnegative. The events that the preceding differences are all nonzero are independent across columns, each of probability $2^{1-h}$. Hence
\[
  |\phi|^{2^h}\le (1-4\cdot 2^{1-h}/N^2)^g,
  \qquad
  |\phi|\le\exp\{-8g/(2^{2h}N^2)\}\le\tfrac12\exp(-X^4).
\]
Indeed $2^{2h}\le X^2$, $N\le X$ and $2g\ge X^8$. Including failed trials, every nonconstant character has absolute mean at most $\exp(-X^4)$. Finite Fourier inversion costs at most $N^{3r}$ in the relative error. Since $3r\log N\le X^2$ and $n^{1/60}=X^{8/3}$, the error is at most $\exp(-n^{1/60})$.

Finally the probability that $(B_i-\epsilon_i)$ equals $2b$ modulo $2q$ is exactly $2^{-r}$ times the probability of the paired cells $b$. Each allowed integer specifies a unique bit in that coordinate. Thus the same relative error gives \eqref{eq:pairedcells}. Independent relabelling and averaging give \eqref{eq:sameknot} for exchangeable simple polygons. This completes the proof of Theorem~\ref{jointcon}.

\begin{proof}[Conclusion of Theorem~\ref{types}]
A fixed polynomial specifies at least $r$ of the corresponding residues or cells. Since $p>3$, this also holds for the Conway polynomial using \eqref{eq:normalization}. Summing over unused coordinates retains the same relative error. Now $q>p/4\ge n^{1/201}$, $r\ge L/1014$ and $D\ge L/348$ at our threshold. A fixed polynomial, hence also a fixed knot, has probability at most $2q^{-r}\le\exp(-L^2/210000)$. In the settings of \eqref{eq:sameknot} the knot specifies the entire vector, giving $2p^{-D}\le\exp(-L^2/70000)$.
\end{proof}

\paragraph{Few crossings.}
To finish Corollary~\ref{cross}, write $s=\operatorname{cr}(K)$. At any order $j$ we have $|a_j|\le\binom{s}{j}$. Fix an ordering of the directed arcs of a diagram with $s$ crossings and start at the first unused arc. Mark each crossing on its first visit. Continue unchanged on an overpass. On an underpass branch by the Conway skein relation into switching or smoothing. Follow the chosen outgoing arc and pass previously marked crossings without branching. Whenever a component closes, restart by the same rule until all arcs are used. A smoothing contributes a factor $\pm z$, a switch contributes one, and a finished diagram is an unlink. The set of smoothed crossings determines the branch, since the traversal and the next base point follow a fixed rule. Thus at most $\binom{s}{j}$ branches contribute to degree $j$. This argument includes the crossing-free circle.

If $s\le n^{1/(2000m)}$, the first $m$ positive even coefficients have absolute value at most $n^{1/1000}$. Their vector therefore has at most $(3n^{1/1000})^m$ possibilities. Passing to residues or paired cells can only reduce this number. By Theorem~\ref{jointcon} each such prefix has mass at most $2n^{-m/201}$. Multiplying and using $3n^{1/1000-1/201}\le n^{-1/300}$ proves \eqref{crslow}. This argument puts no bound on how many knot types belong to the family.
\paragraph{How far this leaves the unknot.}
For each fixed knot the petal paper conjectures at least exponential decay in $n$ \cite[Discussion and Questions, item~2]{petal}. The survey \cite[Section~5.4]{survey} conjectures the stronger decay $e^{-\omega(n)}$ for the random jump, petal and grid models. Theorem~\ref{types} beats every inverse power and leaves both questions open. In two models of random planar diagrams with $n$ crossings Chapman \cite[Theorem~1 and Proposition~10]{chapman} proved that the unknot has exponentially small probability. In these models each fixed knot has exponentially small probability, and every prescribed Alexander or Jones polynomial, possibly depending on $n$, has probability $O(n^{-1/2})$ \cite[Theorem~3, Corollary~6 and~(13)]{collision}.

For a lower bound in any straight configuration project generically onto a line. Distribute the $n-2$ intermediate vertices arbitrarily between two increasing paths joining the extremes. Each level between the extremes cuts the tour in two points. Joining them within each level gives an embedded spanning disk, since the segments are in distinct levels and shrink to points at the two extremes. Swapping the paths is the only duplication, giving probability at least $2^{n-2}/(n-1)!$. For general tame embeddings a local trefoil on every edge can exclude the unknot altogether.

For grids, Witte \cite[Theorem~5.1.2 and Lemma~5.1.6]{witte} counts $n!(n-1)!$ one-component diagrams, of which at least $n!$ give the unknot. For a direct lower bound of $1/(n-1)!$ on the unknot probability, require $X$ to be a cyclic shift of the increasing list, of probability $1/(n-1)!$. Every crossing involves the single long return horizontal, which passes under. Starting immediately after that horizontal gives a descending diagram, hence the unknot. See also Cornwell and McNew \cite[Theorem~1.1]{cm} for the exact count by large Schr\"oder numbers in the restricted family of cycle diagrams.

\paragraph{Counting cancellable petal permutations.}
Even-Zohar, Hass, Linial and Nowik bounded the count at $2n+1$ petals between $8^n n!$ and $32^n n!$ up to polynomial factors \cite[slide~34]{slides}. We take adjacency to be cyclic in both orders. Linear adjacency in either order changes the exact values but not the growth rate, as shown in \cite{petalcount}.

\begin{theorem}\label{cancel}
Let $N=2n+1$ and let $K$ be the knot of a uniform random permutation in the $N$-petal model. At the current size $m\ge3$, a deletion removes two entries at consecutive positions modulo $m$ whose heights differ by $\pm1$ modulo $m$, then reranks the surviving positions and heights. At size three every pair qualifies. Let $F_N$ count the labelled permutations of $N$ entries that are reducible to one entry by deletions. Then
\[
 \lim_{n\to\infty}(F_{2n+1}/n!)^{1/n}=27,\qquad
 \Pro\{K\text{ is the unknot}\}\ge F_N/N!.
\]
For every $n\ge0$ we have
\[
 F_N\le N\,4^n n!\binom{3n}n\le N\,27^n n!.
\]
For odd $N\ge3$, put $U=x(1+x^2)/(1-x^2)$ and $V=2x^2/(1-x^2)$. Then
\begin{equation}\label{cycliccount}
 2N=\sum_{t=1}^N(-1)^{N-t}\frac{N^2}{t^2}
 \sum_{\substack{1\le s\le t\\ s\ {\rm odd}}}
 \binom ts \frac{t!}{s!}F_s [x^N]U^s V^{t-s}.
\end{equation}
The $t=N$ term is $F_N$, so $F_1=1$ starts the recurrence. For $N=3,5,7,9,11,13$ it gives $6$, $110$, $3\,934$, $223\,470$, $17\,896\,406$, $1\,871\,944\,750$, respectively.
\end{theorem}

The counting statements of Theorem~\ref{cancel}, that is, the limit, the finite upper bound and the recurrence with its values, are proved in the companion paper \cite{petalcount}. That paper also proves that $F_{2n+1}=27^nn!\exp(3(3/16)^{1/3}a_1n^{1/3}+O(\log n))$, where $a_1=-2.338\ldots$ is the largest zero of the Airy function, and it describes the Lean proofs of the count and the probability bound for the regular star. Here we prove the probability bound directly in the petal diagram.

\begin{proof}[Proof of the probability bound]
A cyclic shift of positions changes the starting strand. A cyclic shift of heights takes the top strand around the outside of the diagram to the bottom \cite[Proposition~3]{pp2018}, \cite[slide~21]{slides}. After such a shift the two consecutive visits in a deletion are consecutive in ordinary height. Their connecting petal encloses no other petal and the slab between their levels at the multiple crossing contains no other strand. Pulling this petal free and straightening the arc removes the two visits \cite[Section~5]{adams}, \cite[Section~2.1]{colton}. Thus every counted word gives the unknot, proving the probability bound.
\end{proof}

The rate concerns cancellations alone. Up to rotation of positions, Vernitski \cite[Result~B and Table~2]{vern} reports $562$ seven-petal and $24\,992$ nine-petal unknot words. The recurrence gives $F_7/7=562$ and $F_9/9=24\,830$. Thus all seven-petal unknots are cancellable, whereas $162$ nine-petal unknot words are not. None of these $162$ words admits a deletion, since a deletion would leave a seven-petal unknot, which is cancellable. Adams et al.\ \cite[Section~5]{adams} give an eleven-petal unknot that admits no deletion. The finite upper bound on $F_N$ gives no upper bound on the total unknot probability.

\sect{Approximating the two diagram densities}\label{sec:projection}

Even among continuous densities the moments alone do not determine
$f(0)$ or $\max f$. Translate the perturbation $h$ of Section~\ref{sec:local} to zero or to a
maximizer. All moments still vanish by the binomial theorem, and
\eqref{densitytails} still gives domination by a multiple of $f$.
A small positive multiple therefore increases the selected value.
Here we approximate the law directly. Only this section uses the identification
of the diagram limits in \cite[equation~(3) and Proposition~12]{limits}.
Write $X$ for the limit of $a_2/n^2$ with $2n+1$ petals or an $n$-by-$n$
grid. Use the following real blocks of the kernel $\Lambda$, indexed by positive integers.
\begin{center}
\small
\begin{tabular}{lcccc}
\toprule
Model & $\epsilon$ & block & multiplicity & cutoff at $R$\\
\midrule
Petals & $-1$ & $\frac{1}{\pi k}\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
 & one & $k\le R$\\[3pt]
Grids & $1$ & $\frac{1}{2\pi^2kl}\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)$
 & two & $kl\le R$\\
\bottomrule
\end{tabular}
\end{center}
Let $T,U$ be the traces of $\Lambda^*\Lambda$ and $(\Lambda^*\Lambda)^2$,
respectively, and $T_R,U_R$ the truncated traces. Thus $(T,U)$ is
$(1/3,1/45)$ or $(1/36,1/32400)$, respectively. Write $H$ for the truncated
matrix. Take independent standard normal vectors $z_a$ of its dimension,
$1\le a\le M$, and form
\[
   L_{ab}=z_a^{\mathsf T}H z_b,\qquad
   D_{ab}=z_a^{\mathsf T}H^{\mathsf T}H z_b .
\]
For $a\le b\le c\le d$ put $w_{abcd}=1/\prod_i r_i!$, with $r_i$ the bin
multiplicities. Define
\begin{equation}\label{eq:gaussproj}
 Q_M(L,D,t)=\frac{T-t}{8}+\frac1{M^2}\left[
 \sum_{a\le b\le c\le d}w_{abcd}L_{ac}L_{bd}
 +\frac{1+\epsilon}{6}\sum_{a<d}D_{ad}
 +\frac1{12}\sum_aD_{aa}-\frac{\epsilon Mt}{24}\right].
\end{equation}
Once the matrices are available the sum costs $O(M^2)$ operations.
For fixed $b<c$ use the product of a column prefix and a row suffix,
each with half weight at its endpoint. For $b=c$ separate according to
whether $a=b$ and whether $d=c$.

\begin{proposition}\label{prop:gaussproj}
Using the normalized increments on $M$ equal time bins of the retained
Brownian coordinates for the $z_a$, the variable $Q_M(L,D,T_R)$ is the
conditional expectation of $X$ given these increments. Its squared
$L^2$ error is $\sigma^2-V_M(T_R,U_R)$, where
\[
 \sigma^2=\Var X=T^2/24+\alpha_\infty U,\qquad
 \alpha_M=
 \begin{cases}
  1/24-(3M-2)/(36M^3)&\text{for petals},\\
  1/8&\text{for grids},
 \end{cases}
\]
$\alpha_\infty=\lim_{M\to\infty}\alpha_M$, and
\begin{align*}
 V_M(t,u)=\alpha_M u+M^{-4}\bigg[&
 \binom M4 t^2+\frac34\binom M3(t^2+u)\\
 &+\binom M2\left(\frac{t^2+u}{8}+\frac{(1+\epsilon)(t^2+2u)}{18}\right)
 +\frac{M(1+\epsilon)^2}{288}(t^2+2u)\bigg].
\end{align*}
\end{proposition}

\begin{proof}
Only the crossing pairing contributes, with weight one. In the ordered
It\^o integrals of \cite{limits}, the constant is $T/8$ and the fourth
order tensor is $\Lambda_{13}\Lambda_{24}$, writing subscripts for its
argument slots. Contracting slots $12,23,34$ in turn gives the second
order tensor $\Lambda^*\Lambda$ multiplied at times $x<y$ by
\[
  g(x,y)=\tfrac12\{x+\epsilon(y-x)+1-y\}.
\]
It\^o isometry gives the stated variance, since $\int_{x<y}g^2=\alpha_\infty$
on the unit square. Projection keeps the retained coordinates and averages
each kernel over time bins. Indeed, expand the integrals in Wick products of
orthonormal Gaussian coordinates adapted to the projection. Terms with any
discarded coordinate have conditional mean zero by independence and centring
of the positive Hermite degrees.

Write $\delta_{ij}$ for equality of bin indices and $:L_{ac}L_{bd}:$
for the product with only Gaussian degree four retained. Projection gives
\[
 \frac{T}{8}+\frac1M\sum_{i\le j}\frac{\bar g_{ij}}{1+\delta_{ij}}
       (D_{ij}-\delta_{ij}T_R)
 +\frac1{M^2}\sum_{a\le b\le c\le d} w_{abcd}:L_{ac}L_{bd}: ,
\]
where $\bar g_{ij}=\frac12+\frac{\epsilon-1}{2M}(j-i+\delta_{ij}/3)$
averages over the ordered part of the bin pair. The weights are the ordered
fractions of the bin products. Since $\operatorname{tr}H=0$, Wick subtraction gives
\begin{align*}
 :L_{ac}L_{bd}:={}&L_{ac}L_{bd}-\delta_{ab}D_{cd}-\delta_{cd}D_{ab}
 -\epsilon(\delta_{bc}D_{ad}+\delta_{ad}D_{bc})\\
 &+T_R(\delta_{ab}\delta_{cd}+\epsilon\delta_{bc}\delta_{ad}).
\end{align*}
In the weighted sum the subtracted coefficients of $D_{ij}$ for $i<j$
and $D_{ii}$ are $M\bar g_{ij}-(1+\epsilon)/6$ and
$M\bar g_{ii}/2-1/12$, respectively. Collecting terms gives
\eqref{eq:gaussproj}.

For the second order variance, $g$ is constant for grids. For petals
the variance of $|x-y|$ on a bin square is $1/(6M^2)$ off the diagonal
and $1/(18M^2)$ on it. Subtracting the integrated loss over $x<y$ gives
$\alpha_M$. For order four put $t=T_R,u=U_R$. Distinct bin multisets
are orthogonal. Within one multiset the Wick covariance sums the inner
products of $H_{13}H_{24}$ with its permutations inside tied bins, each
multiplied by $w_{abcd}^2$. A permutation preserving the pairing gives
$t^2$, and either other pairing gives $u$, with an extra factor $\epsilon$
for each reversed pair. Thus the contributions before the factor $M^{-4}$
are
\[
\begin{array}{c|ccccc}
\text{pattern}&1111&211&22&31&4\\ \hline
 &t^2&(t^2+u)/4&(t^2+u)/8&(1+\epsilon)(t^2+2u)/36&
 (1+\epsilon)^2(t^2+2u)/288 .
\end{array}
\]
There are three positions for the double in $211$ and two for the triple
in $31$. Choosing the occupied bins gives $V_M$, and orthogonality gives
the error.
\end{proof}

\paragraph{Replacing the omitted spectrum.}
A small spectral cutoff can discard substantial variance. Set $r=T-T_R$.
Independently of the $z_a$, let $G^{\mathsf T}=\epsilon G$ have independent
centred Gaussian entries on and above the diagonal, with variance $r$
off the diagonal and $(1+\epsilon)r$ on it. Use
\[
     Y=Q_M(L+G,D+rI,T).
\]
This replacement has variance $V_M(T,U_R)$ and admits a weak error
bound involving the omitted \emph{fourth} powers.

\begin{proposition}\label{prop:gaussdensity}
For $B\ge1$ take $N$ independent copies $Y_j$ of $Y$ and put
\[
  \widehat f_B(x)=\frac1N\sum_{j=1}^N
           \int_{-B}^{B} e(s(Y_j-x))\,ds.
\]
Then
\[
 \E\|\widehat f_B-f\|_\infty
 \le C\left(B^3/M+B^5(U-U_R)+B/\sqrt N+\exp(-c B^{1/6})\right).
\]
The same bound holds for the expected absolute errors at zero and in
the supremum. Here $U-U_R=O(R^{-3})$ for petals and
$O(R^{-3}\log(2R))$ for grids.
\end{proposition}

\begin{proof}
Keep all modes and project only in time. The preceding proposition, by
passage to the limit in $L^2$, gives squared error $O(M^{-1})$. For a test
function $F$ with bounded derivatives up to order four, Taylor's formula
therefore costs at most $C\|F''\|_\infty/M$ in expectation, since the
linear term vanishes conditionally.

Now work with finitely many modes. Replace each omitted block of scale
$\lambda$ by $q$ independent copies of scale $\lambda/\sqrt q$, keeping
its total squared norm fixed. To compare one block before and after
splitting, condition on all other blocks. In either case the time
projection takes the form
\[
                  Z+\lambda A+\lambda^2 D_0,
\]
where $Z$ depends only on the other blocks. The mixed term $A$ comes
from the two cross products of the matrices in the quartic sum.
The pure term $D_0$ includes the block's own quadratic correction.
Here one uses \eqref{eq:gaussproj} with the total trace fixed during
the comparison, including any constant from modes still omitted.
The block's contribution to $L$ at unit scale has the same covariance
before and after splitting, being replaced by a normalized sum of
independent centred copies. Thus $\E(A^2\mid\text{others})$ agrees.
Also $\E D_0=2/8$ on both sides by the mean formula.
Changing the sign of one coordinate in each skew block or interchanging
coordinates in each symmetric block changes $A$ to $-A$ and preserves
$D_0$.

The unconditional moments $\E D_0^2$ and $\E A^4$ are uniformly bounded.
Indeed the unit block has squared norm two even after splitting. The
variance formula before time projection bounds $\E D_0^2$ and, by
subtracting the two pure terms from the unit-scale sum, $\E A^2$.
The mixed term is in the fourth Gaussian chaos. For a symmetric coefficient
tensor its fourth moment is bounded by a fixed multiple of the fourth
power of the tensor norm. In Wick's formula there are at most $15!!$
pairings of the sixteen slots and no internal pairs. Each contraction
is bounded by this power by first contracting between tensors one and
two and between three and four, then applying Cauchy--Schwarz.

Expand $F$ first to linear order in $\lambda^2 D_0$, then expand
$F(Z+\lambda A)$ through order three and $F'(Z+\lambda A)$ through
order one in $\lambda A$. The retained expectations agree by symmetry,
independence of $D_0$ from the other blocks and the two equalities of
moments. The remainders cost at most
\[
 C\lambda^4\sum_{j=2}^4\|F^{(j)}\|_\infty,
\]
by the bounds on $\E D_0^2,\E A^4$ and Cauchy--Schwarz for $\E|D_0 A^2|$.
Summing over blocks costs at most this derivative factor times $C(U-U_R)$.

At fixed $M$ and finite cutoff let $q\to\infty$. For each split block
the multivariate central limit theorem gives Gaussian contributions
to $L$, and the law of large numbers gives deterministic contributions to
$D$. At scale $\lambda$ the covariance of entries $ab,cd$ in $L$ is
$2\lambda^2(\delta_{ac}\delta_{bd}+\epsilon\delta_{ad}\delta_{bc})$,
and the mean contribution to $D$ is $2\lambda^2 I$.
Letting the initial cutoff tend to infinity now gives $Y$.
The variance assertion follows as well, since the split modes contribute
only $1/q$ of their previous fourth trace. Moment passage here follows
directly by expanding the fixed moments of the normalized sums, in which
indices occurring once vanish after centring.

Apply the comparison to $F(y)=e(sy)$. The empirical characteristic
function contributes at most $N^{-1/2}$ in expected absolute error
at each frequency. Integrate over $[-B,B]$ and bound the omitted
integral by Theorem~\ref{decay} passed to the limit for diagrams.
The grid trace bound follows by summing $(kl)^{-4}$ first over $l>R/k$
for $k\le R$, then over all $l$ for $k>R$.
\end{proof}

\paragraph{Numerical diagnostics.}
For smoother empirical curves we used the Gaussian kernel of standard
deviation $h$. The same argument with Fourier multiplier
$\exp(-2\pi^2h^2s^2)$ gives, for $0<h\le1$, expected uniform error
\[
 O\left(h^{-3}/M+h^{-5}(U-U_R)+h^{-1}/\sqrt N+h^2\right).
\]
The last term follows from bounded $f''$. This bound gives consistency
but is too large to certify the numbers below.

At each resolution we used a fifth of the draws to select a high point
$x_*$ on a grid of spacing $0.001\sigma$ in $[-4\sigma,4\sigma]$ by a
binned kernel estimate. The table uses the remaining independent draws
to evaluate the unbinned kernel average at zero and at $x_*$. We used
$h=0.04\sigma$ and report one estimated Monte Carlo standard error in
parentheses, conditional on the pilot. For a sensitivity check the last column gives twice each estimate minus its paired value
at $M/2$ with the same cutoff, bandwidth and evaluation point. This
linear extrapolation in $1/M$ is heuristic.
\begin{center}
\small
\begin{tabular}{lrrrrrrr}
\toprule
 & $M$ & $R$ & holdout & $x_*$ & zero & at $x_*$ & \multicolumn{1}{c}{extrapolated pair}\\
\midrule
Petals &192&32&$1\,200\,000$&0.01603&8.512 (.025)&9.918 (.027)&8.36,\ 9.76\\
       &384&64&$400\,000$&0.01491&8.552 (.043)&9.829 (.046)&8.51,\ 9.74\\
Grids  &192&16&$1\,200\,000$&0.00179&79.84 (.27)&90.81 (.29)&79.05,\ 88.62\\
       &384&32&$400\,000$&0.00178&79.93 (.47)&89.99 (.49)&79.88,\ 88.41\\
\bottomrule
\end{tabular}
\end{center}
At the finest resolution the extrapolated estimates of $f(0)$ and $f(x_*)$ are
$8.51\ (0.065)$ and $9.74\ (0.069)$ for petals, and
$79.88\ (0.78)$ and $88.41\ (0.82)$ for grids. As a guide to scale, the
candidate peaks are about $9.75$ and $88$--$90$, respectively.
The unextrapolated grid estimates appear high. At the grid candidate
the paired differences between $M$ and $M/2$ bins are
$-2.20\ (0.31)$ for $M=192$ and $-1.57\ (0.47)$ for $M=384$.
The corresponding extrapolations are $88.62\ (0.52)$ and $88.41\ (0.82)$.
We have no proof of the sign of the time bias or of its cancellation.

For $M=384$, varying $h/\sigma$ over $0.025,0.04,0.065$, each with its own pilot point, gave
unextrapolated estimates of $8.48$--$8.57$ and $9.76$--$9.83$ for
petals, $79.57$--$80.07$ and $89.81$--$90.25$ for grids.
At $h=0.04\sigma$ the paired differences (higher minus lower cutoff)
at zero and at the same $x_*$ were $0.055\ (0.052)$ and $0.013\ (0.056)$
for petals with $R=64$ versus $16$, and $-0.073\ (0.63)$ and $0.018\ (0.67)$
for grids with $R=32$ versus $8$. The grid comparison has too much noise
to resolve a shift of half a density unit. Omitting the Gaussian
replacement entirely raised the grid estimate at $x_*$ from $89.99$
to $97.02$. Standard errors exclude bandwidth, resolution, spectral
and location errors. The pilot may miss a higher peak. None of these
calculations certifies a density value or a global maximum.

We compared sample variances with the finite formula $V_M(T,U_R)$.
For the four rows the deviations, in estimated Monte Carlo standard errors,
were $-0.33,-1.41,-3.10,-0.60$. We retained the third row and checked
grids again with a different random number generator. At $(M,R)=(96,16)$,
$(16,5)$ and $(192,5)$ the deviations were $-1.91,0.11,0.17$.
Summing one standardized deviation per run and dividing by the square
root of the number of runs gives $-2.72$ for the four rows, $-0.94$
for the three checks and $-2.67$ overall. This is a post hoc diagnostic.
The measured variances were about $0.15\%$ to $1.10\%$ below the formula
in five runs and within $0.04\%$ in the other two. The discrepancy
remains unexplained. Its effect on the density estimates is unknown. In the same order the
sample means differ from $T/8$ by $-0.10,-1.43,-1.35,-0.40$ and
$0.04,1.07,-0.04$ estimated standard errors.
An independent direct evaluation of the Wick formula on small samples
also agreed with the implementation.
\sect{Scope and checks}\label{sec:scope}

For all tame embeddings, counting integers gives $\Pro\{|a_2/n^2-x|\le t\}\le C(2t+n^{-2})$ and hence every subsequential limit has bounded density. The stronger local and positivity conclusions require the additional hypotheses in Sections~\ref{sec:decay}--\ref{sec:local}. For general order, \eqref{interval} implies that every weak limit of $v/n^m$ has no atoms. The growing orders in the two polynomial arguments are chosen for transparency. Even $M\ge2$ in Section~\ref{sec:jones} requires $n\ge e^{40000}$, and $r\ge1$ in Theorem~\ref{jointcon} requires $n\ge e^{1000}$. These are necessary conditions for these choices. The common sufficient threshold in Theorems~\ref{types} and~\ref{jointcon} is $\log n\ge80\,000$. These scales are impractical. For finite guarantees on the knotted fraction use Proposition~\ref{finiteprop} and Theorem~\ref{arf}. The parameters in Section~\ref{sec:sharp} likewise yield no useful numerical constant at ordinary sizes. Neither $c_R$ in Theorem~\ref{shape} nor the fractions in Corollary~\ref{bothsign} are claimed to be large. For comparison, in the grid model $a_2/n^2$ has limiting mean $1/288$ and limiting standard deviation $\sqrt{7/194400}\simeq0.006$ \cite[Section~3.6]{survey}, \cite{limits}. The level $a_2/n^2=1/2$ of Corollary~\ref{bothsign} is over eighty such standard deviations from this mean.

\paragraph{Two fixed sequences of point sets.}
We enumerated all unoriented tours for $6\le n\le11$ on each of two nested point sets, one on the moment curve and the other an integer cloud. For seven larger sizes per sequence we used an independent pilot sample of $30\,000$ tours to choose a frequent integer and then counted its occurrences in $70\,000$ fresh tours. The table shows the latter proportion multiplied by $n^2$. It estimates the mass at the chosen integer on that scale. It need not equal the maximum.

\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$n$ &16&24&32&48&64&96&128\\
\midrule
Moment curve &213.84&330.08&352.23&281.61&256.41&247.25&250.21\\
Integer cloud &177.73&206.22&177.01&151.54&151.20&143.90&151.90\\
\bottomrule
\end{tabular}
\end{center}
At $n=128$ the simultaneous confidence intervals for $n^2p_*$ were approximately $[224.14,280.66]$ and $[131.74,175.00]$. For the lower endpoint use a binomial lower confidence bound for the pilot choice. For the upper endpoint use the largest observed holdout count in the increasing binomial upper confidence bound, since it dominates the count at any fixed population mode. Invert the exponential binomial tail estimates with error $0.05/28$ per endpoint for simultaneous coverage of at least $95\%$ over all fourteen rows under independent uniform sampling. The simulations motivate the scale and do not establish the exponent.

\paragraph{Identities.}
The fourth differences agreed with signed linking products in $3\,200$ tests on three embeddings of $K_{20}$, including one with a bend on every edge. All $320$ fifth differences vanished. A separate calculation using $36\,864$ tour evaluations on straight embeddings checked $2\,304$ signed fourth differences and $576$ sixth differences against \eqref{six}. In 18 of the 96 tests with single chosen blocks from different groups, intermediate fourth differences were nonzero. All 96 sixth differences vanished. Other checks cover the petal and grid formulas. For the adjacent-rank proof we constructed 30 cubes in each diagram model. The predicted signs agreed on all $13\,696$ two-dimensional faces and all $2\,044$ coefficients of degree at least three vanished. The 60 cross matrices were triangular with unit diagonal in absolute value. The unit link template was also checked by signed intersections on $3^8=6\,561$ moment-curve transversals and their reflections. Direct rational summation in \eqref{controls} gave $1/24,-1/3$ in the symmetric case and $3/2,-1/2$ in the skew case. We also traced every smoothing subset for every insertion word in \eqref{star} through order seven, giving $c_{P_0}=6,-24,96,-384,1536,-6144$. For the Conway weights we compared the smoothing calculation on interlaced diagrams with the recurrence for $\tanh$ through order ten and checked vanishing for every split into two such diagrams in those orders. These checks concern the identities within selected configurations.

We evaluated $J_2,J_3$ by descending skein reduction truncated at order three. An independent Kauffman bracket state sum agreed on $150$ controls of at most ten crossings, with $(J_2,J_3)\ne(0,0)$ in $16$ cases. Four tenfold differences of $7J_2+3J_3$ used $4096$ straight tours on configurations selected for nonsingular $C$, both signs and cancellation. On $64$ of these tours we also checked agreement of the skein calculation across two projections. The corresponding differences of $J_3$ were $12,12,-108,0$. In the last case eight of sixteen intermediate sixth differences were nonzero before cancellation across groups. A separate sixth difference on $64$ diagrams with $19$ petals gave $-384$ for $J_3$. Adding $J_3$ to an order-two test changed the sixth difference from $-24$ to $-48$, illustrating why the active order matters. This calculation stops at order three.

For Theorem~\ref{cancel} we compared the cyclic recurrence with exhaustive reduction through eleven petals. Of the $10!$ words with the largest height last, $1\,626\,946$ reduce, giving $17\,896\,406$ labelled permutations. A separate first-choice enumeration using the original height labels at thirteen petals found $143\,995\,750$ successes among all $12!$ words with the largest height last, confirming $F_{13}=1\,871\,944\,750$. It uses that a reducible permutation remains reducible after any legal first deletion, which is proved in \cite{petalcount}.

\paragraph{Programs.}
Four programs accompanied the first edition \cite{archive}. One confirms its finite table with success probability $10/63$. The other three use selected configurations and small orders. For orders two, three and four they compute the Jones polynomials of straight tours by resolving all crossings, and the mixed differences over all swaps and insertions agree with the products of linking numbers in Section~\ref{sec:jones}. When only the chosen pairs are linked the totals are $6$, $\pm24$ and $96$. In two further examples of order two with competing links they are $-6$ and $0$. They also confirm the cancellation between several groups on examples and the constants in \eqref{star} through order eight.

Version~2.0.0 of the software \cite{archive} includes these four programs. It also checks the revised table in Section~\ref{sec:short} with success probability $5/28$, outward rounding and the same parity estimates. It supplies finite tests of the exchange formulas, residue calculations and moment cancellations. The guide lists the reproducible tests. The archive does not include the programs or seeds for the simulations in Section~\ref{sec:projection} and here. It also omits the code for the other counts reported here and the remaining checks in Section~\ref{sec:short} and Appendix~\ref{app:sign}.

\paragraph{What Lean verifies.}
The first edition included four Lean~4.37.1 projects \cite{archive}. They proved, among other results, the triangle rank theorem for polygonal graphs and the finite implications used in the Jones argument. The straight case of Theorem~\ref{headline} assumed the two-arrow formula and invariance. The archived projects neither defined the two knot polynomials nor connected the finite Jones experiments to a prescribed spatial knot. That archive remains a record of the first edition.

To reproduce the proofs in this edition use \texttt{knotted-tours-lean-v2.0.0.zip} from the \href{https://doi.org/10.5281/zenodo.25661222}{software series}. Its guide links each result to its Lean statement and gives the commands for a fresh build and kernel replay. The proofs use Lean~4.33.1 and the
\href{https://github.com/formal-math-library/quantum-topology/tree/4934c65b02a1a91fbdcd7ddc4a69bfd1e335ccbf/library}{quantum-topology library maintained by David Jordan and Shayne Longpre}.
The only logical axioms used are propositional extensionality, choice and soundness of quotients. The verification covers the stated conclusions listed below. Some arguments in the formal development take a different route from the exposition here.

\emph{Knots and measurements.}
The input for a tame graph is an embedding of the complete one-skeleton with a homeomorphism of the ambient space taking the graph to a polygonal model. The knot event uses unoriented ambient classes. For polygonal graphs a common perturbation and a regular diagram calculation preserve all tour classes. The comparison with the Jones polynomial holds through every requested order. A cutoff covering every crossing guarantees equality of the truncated sum with the full polynomial in the doubled variable. For the Conway polynomial the expansion works for every solution of the normalized skein equations, and existence is proved. The calculation yields \eqref{eq:normalization} and the two-arrow sum of Polyak and Viro \cite{pv}, including the order of visits on a repeated edge. The formal exchange products use signed projected sums. No separate identification with an independently defined homological linking number is required in these probability proofs.

\emph{Exact laws.}
The uniform finite denominators are $(n-1)!/2$, $(2n+1)!$ and $n!(n-1)!$ for the tours, central petal diagrams and labelled grids. The proofs include the transfer from the star to the petal and the removal of the grid marking. The exchangeable law is a probability measure on lists of vertices. The diagram and knot events used in the estimates have representatives off a null set. No independence of those vertices is assumed.

\emph{Main conclusions.}
In the namespace \texttt{JonesBounds}, \texttt{theorem\_one} gives Theorem~\ref{headline} and \texttt{theorem\_four\_improved} gives the common estimate in Theorem~\ref{types} for each target separately. The stronger knot estimate there is \texttt{joint\_knot\_bound}. Equation~\eqref{eq:sameknot} is \texttt{simultaneous\_coefficients}. For the paired estimates, apply the pure Conway and pure Jones choices to the same modulus supplied by \texttt{joint\_mixed\_residues}. The few-crossing estimates in Corollary~\ref{cross}, the improved success fraction in Lemma~\ref{facebound}, the bounds of Proposition~\ref{finiteprop}, the parity limit \eqref{eq:paritylimit} for $a_2$ and the tail in \eqref{highmom} are also checked. The identification of this parity with the Arf invariant is the classical result cited in Section~\ref{sec:short}.

\emph{What remains on paper.}
The finite parity inequalities \eqref{arfbound} and \eqref{arfbound2}, the variance estimate of Theorem~\ref{varbound}, Theorems~\ref{shape}, \ref{localthm} and~\ref{main}, and Corollary~\ref{bothsign} retain paper arguments. In particular the tail in \eqref{highmom} bounds the mass of a whole tail. The discrete gradient bound is also needed to estimate individual atoms at the scale in \eqref{envelope}. The exchange calculation for Jones and Conway does not establish the arbitrary finite-type theorem.

\emph{Analytic reductions.}
In the first archive \texttt{FourWalk.all\_tours\_large} deduces the exponent $1/22$ of Theorem~\ref{decay} from finite window representations and exceptional probabilities. For diagrams the corresponding results assume limits of such averages, including adjacent-rank swaps for petals. The theorem \texttt{LatticeLimit.quadratic\_law} assumes weak convergence, decay, high moment bounds and lower bounds for smoothed short intervals. It gives the local limit with differences of fixed order, positivity and indeterminacy by moments. Verifying the new tail bound leaves other inputs to be proved in these models. The estimator theorem \texttt{DensityEstimate.density\_rate} in Proposition~\ref{prop:gaussdensity} remains conditional on variance identities, block replacements with moment control and decay.

\emph{Companion paper.}
The counting statements of Theorem~\ref{cancel} are proved in \cite{petalcount}. Its separate theorem \texttt{Theorem26.cancel} uses the star presentation and verifies the recurrence, the seven values through $N=13$, the bounds for every size, the limit $27$ and the unknot probability bound. The event there is ambient isotopy in the three-sphere to a great circle.

\appendix
\sect{A probability bound for polynomials in signs}\label{app:sign}

This appendix adapts the projection argument of Grebennikov \cite[Lemmas~2.1 and 2.2]{greb}, who credits GPT-6 Pro with the proof. We include a proof for real coefficients with a complex phase so both the point and closed-interval estimates are explicit. For an earlier estimate with a weaker dependence on $r$ see Meka, Nguyen and Vu \cite[Theorem~1.6]{mnv}.

\begin{proposition}\label{sign}
Let $F$ be a multilinear polynomial of degree $d\ge1$ in independent uniform signs whose degree-$d$ part contains $r\ge1$ pairwise disjoint monomials with nonzero coefficients. For any $u\in\mathbb R$,
\[
 \Pro\{F=u\}\le d\,2^{d-1}\sqrt{2/r}.
\]
If the specified coefficients have modulus at least $h>0$, then
$\Pro\{|F-u|\le h\}\le10d\,2^d\sqrt{2/r}$.
\end{proposition}
\begin{proof}
Condition on all variables outside the chosen monomials and subtract $u$. The chosen coefficients cannot change, since their degree is maximal. Write $N=dr$ for the number of remaining signs.

\paragraph{A degree bound controls projection ranks.}
For $s>0$ put $f=(F-is)/(F+is)$. Multiplication by $f$ is unitary for the uniform measure on the cube. Let $P_k$ be orthogonal projection onto the span of characters $\chi_T(x)=\prod_{i\in T}x_i$ of degree $|T|\le k$, with zero space for negative $k$. The operator $B_k=(I-P_k)M_f P_k$ kills all $(F+is)g$ with $\deg g\le k-d$, because both $(F\pm is)g$ have degree at most $k$ after reducing squares. Multiplication by $F+is$ is injective. Thus
\[
 \|B_k\|_{\rm HS}^2 \le \operatorname{rank} B_k
 \le \sum_{k-d<j\le k}\binom Nj,
\]
using $\|B_k\|\le1$ and zero binomial coefficients outside $[0,N]$.

The coefficient of $\chi_{T\triangle S}$ in $f\chi_T$ is $\widehat f(S)$. Its squared modulus contributes for $|T|\le k<|T\triangle S|$. With $T$ uniform among subsets, $|T\triangle S|-|T|$ is a sum $R_{|S|}$ of $|S|$ independent fair signs. Summing over $0\le k<N$ and dividing by $2^N$ gives
\[
 \frac12\sum_S \E |R_{|S|}|\,|\widehat f(S)|^2\le d.
\]
Here $\E|R_j|=j\binom{j-1}{\lfloor(j-1)/2\rfloor}/2^{j-1}\ge\sqrt{j/2}$ for $j\ge1$. The identity follows by telescoping the binomial sum, and $\binom{2a}{a}/4^a\ge1/(2\sqrt a)$ follows by induction for $a\ge1$.

\paragraph{Block variances.}
For a chosen block $B$, let $\Var_B$ vary only its signs, using squared complex modulus. By character orthogonality $\E\Var_B f=\sum_{S:S\cap B\ne\varnothing}|\widehat f(S)|^2$. Each $S$ hits at most $\min(r,|S|)\le\sqrt{r|S|}$ blocks. Therefore $\sum_B\E\Var_B f\le 2d\sqrt{2r}$.

As $s\downarrow0$, $f$ tends to $1-2\mathbf1_{\{F=0\}}$ on this finite cube. Each fibre has zero fraction $p_B\le1-2^{-d}$ because the full block coefficient is nonzero. The limiting variance is $4p_B(1-p_B)\ge4p_B2^{-d}$. Sum and average to obtain the point bound.

For the closed interval set $s=h$. For each value $x$ in the fibre with $|x|\le h$ some value $y$ satisfies $|x-y|\ge h$, since the full block coefficient is the signed average of $F-x$. The squared phase difference is $4h^2(x-y)^2/((x^2+h^2)(y^2+h^2))\ge2/5$ by $|y|\le h+|x-y|\le2|x-y|$. Half the mean squared difference of two independent copies is the variance. Thus a fibre with good fraction $p_B$ gives variance at least $p_B/(5\cdot2^d)$. Sum as before.
\end{proof}

\paragraph{Paired quartic monomials.}
The experiment of Proposition~\ref{finiteprop} gives more than disjoint monomials: every two successful trials produce a nonzero quartic coefficient. We use this in two steps, reducing the quartic case to the quadratic case of the projection argument and keeping its constants. The order $L^{-1/2}$ of the resulting bound is not new: pairing off the monomials, Proposition~\ref{sign} with $d=4$ and $r=\lfloor L/2\rfloor$ gives $32\sqrt{2/\lfloor L/2\rfloor}$, which is $64/\sqrt L$ for even $L$. With unspecified absolute constants the order $L^{-1/2}$ also follows from the general theorems of Grebennikov \cite[Theorems~1.1 and~1.4]{greb}; for quadratic polynomials, the case to which the proof of Proposition~\ref{pairthm} reduces, see Kwan and Sauermann \cite{ks}. The gain is in the constant, $13.25$ in place of $64$, and in the value $15/16$ for small $L$. For $j\ge0$ let $R_j$ be a sum of $j$ independent uniform signs, and put
\[
 \kappa(r)=\sqrt{\pi(r+1)/2},\qquad
 c_d=\min\Bigl\{2^{3-d},\ \frac{4^{1-d}}{1-2^{-d}}\sum_{k=1}^{d}\binom dk\sqrt k\Bigr\}\quad(d\ge1),
\]
so that $c_2=(2+\sqrt2)/3=1.13807\ldots$ and $c_4=(3+3\sqrt2+2\sqrt3)/30=0.35689\ldots$. Fourier coefficients on $\{\pm1\}^N$ are $\widehat g(S)=\E\,g\chi_S$. The next lemma is the projection inequality of Grebennikov \cite[Lemma~2.1]{greb}, applied to $g$.

\begin{lemma}\label{energy}
Let $F$ be a real multilinear polynomial of degree at most $d\ge1$ in $N$ independent uniform signs, let $u\in\R$ and $g=1-2\cdot\mathbf 1_{\{F=u\}}$. Then
\[
   \sum_{S}\E|R_{|S|}|\;\widehat g(S)^2\le 2d .
\]
\end{lemma}
\begin{proof}
This is the first step in the proof of Proposition~\ref{sign}, compare \cite[Lemma~2.1]{greb}. We repeat it for degree at most $d$ and any number of signs. Replace $F$ by $F-u$. For $s>0$ put $f=(F-is)/(F+is)$, a function of modulus one. Let $P_k$ be the orthogonal projection onto the span of the characters $\chi_T$ with $|T|\le k$, as in that proof, and $B_k=(I-P_k)M_fP_k$, where $M_f$ is multiplication by $f$. If $\deg g_0\le k-d$, then $(F+is)g_0$ and $f\cdot(F+is)g_0=(F-is)g_0$ both have degree at most $k$, so $B_k$ kills $(F+is)g_0$. Multiplication by $F+is$ is injective, hence $\rank B_k\le\sum_{k-d<j\le k}\binom Nj$. Since $\|B_k\|\le1$,
\[
  \sum_{k=0}^{N-1}\|B_k\|_{\rm HS}^2\le\sum_{k=0}^{N-1}\rank B_k\le d\,2^N .
\]
On the other hand $f\chi_T=\sum_S\widehat f(S)\chi_{T\triangle S}$, so $\|B_k\|_{\rm HS}^2=\sum_{|T|\le k}\sum_{S:|T\triangle S|>k}|\widehat f(S)|^2$ and
\[
 \sum_{k=0}^{N-1}\|B_k\|_{\rm HS}^2=\sum_S|\widehat f(S)|^2\sum_T\bigl(|T\triangle S|-|T|\bigr)_+
   =2^N\sum_S|\widehat f(S)|^2\,\tfrac12\E|R_{|S|}| .
\]
Indeed for uniform $T$ the difference $|T\triangle S|-|T|=\sum_{i\in S}(1-2\cdot\mathbf 1_{\{i\in T\}})$ is distributed as $R_{|S|}$, which is symmetric. Thus $\sum_S\E|R_{|S|}|\,|\widehat f(S)|^2\le2d$ for every $s>0$. As $s\downarrow0$, $f\to g$ pointwise on the finite cube, so every coefficient converges.
\end{proof}

\begin{lemma}\label{weights}
{\rm(i)} $\E|R_j|\ge j/\kappa(j)$ for $j\ge1$.
{\rm(ii)} Let $B_1,\dots,B_r$ be pairwise disjoint sets of variables. For every set $S$ of variables,
$\sum_{i=1}^r\sqrt{|S\cap B_i|}\le\kappa(r)\,\E|R_{|S|}|$.
\end{lemma}
\begin{proof}
(i) By the identity in the proof of Proposition~\ref{sign}, $\E|R_j|=j\binom{2a}{a}4^{-a}$ with $a=\lfloor j/2\rfloor$; for even $j=2a$ use $\binom{2a-1}{a-1}=\frac12\binom{2a}{a}$. The numbers $w_a=(a+\frac12)\bigl(\binom{2a}a4^{-a}\bigr)^2$ satisfy $w_{a+1}/w_a=(2a+1)(2a+3)/(2a+2)^2<1$ and tend to $1/\pi$ by Wallis' product. Hence $\binom{2a}a4^{-a}\ge(\pi(a+\frac12))^{-1/2}\ge(\pi(j+1)/2)^{-1/2}$.

(ii) Let $j=|S|$ and let $b\le\min(r,j)$ be the number of blocks meeting $S$. We may assume $b\ge1$. By Cauchy--Schwarz and (i),
\[
 \sum_i\sqrt{|S\cap B_i|}\le\sqrt{bj}\le\sqrt{bj}\,\frac{\kappa(j)}{j}\,\E|R_j|
   =\sqrt{\frac{\pi\,b(j+1)}{2j}}\;\E|R_j|\le\kappa(b)\,\E|R_j|\le\kappa(r)\,\E|R_j|,
\]
using $b(j+1)/j=b+b/j\le b+1$ and $b\le r$.
\end{proof}

\begin{lemma}\label{fibre}
Let $d\ge1$, let $Z$ be a proper subset of $\{\pm1\}^d$ and $h=1-2\cdot\mathbf 1_Z$. Then
\[
   \Psi(Z):=\sum_{\varnothing\ne A\subseteq\{1,\ldots,d\}}\sqrt{|A|}\;\widehat h(A)^2\ \ge\ c_d\,\frac{|Z|}{2^d}.
\]
\end{lemma}
\begin{proof}
Write $q=|Z|/2^d$. If $|Z|\le2^d-2$ then $\Psi(Z)\ge\sum_{A\ne\varnothing}\widehat h(A)^2=4q(1-q)\ge2^{3-d}q$. If $Z$ is the complement of a point $y$, then $h=-1+2\prod_{i}(1+y_ix_i)/2$. Every nonconstant coefficient has modulus $2^{1-d}$, so $\Psi(Z)=4^{1-d}\sum_{k\ge1}\binom dk\sqrt k$, while $q=1-2^{-d}$.
\end{proof}

\begin{lemma}\label{disj}
Let $F$ be a multilinear polynomial of degree at most $d\ge1$ in independent uniform signs whose degree-$d$ part contains $r\ge1$ pairwise disjoint monomials with nonzero coefficients. For every $u\in\R$,
\[
   \Pro\{F=u\}\ \le\ \min\Bigl\{1-2^{-d},\ \frac{2d\,\kappa(r)}{c_d\,r}\Bigr\}.
\]
\end{lemma}
For $d=4$ the second bound is less than $28.1\sqrt{r+1}/r$, against $32\sqrt{2/r}=45.25\ldots/\sqrt r$ in Proposition~\ref{sign}. We need the case $d=2$, where it is $\gamma\sqrt{r+1}/r$ with $\gamma=4\sqrt{\pi/2}/c_2=6\sqrt{2\pi}/(2+\sqrt2)$ as in Proposition~\ref{finiteprop}.
\begin{proof}
Condition on all variables outside the chosen monomials. The chosen coefficients do not change, since their degree is maximal. Let $B_1,\dots,B_r$ be the variable sets of the monomials, $g=1-2\cdot\mathbf 1_{\{F=u\}}$ and $P=\Pro\{F=u\}$. Fix $i$ and write a point as $(y,w)$ with $w\in\{\pm1\}^{B_i}$. For every $y$ the function $w\mapsto F(y,w)-u$ is multilinear in the $d$ variables of $B_i$, and its coefficient on the full monomial is the chosen nonzero number, because any other monomial of $F$ containing $B_i$ would have degree above $d$. So its zero set $Z_i(y)$ is proper. In particular it has at most $2^d-1$ points, which gives the first bound. For $h_y=g(y,\cdot)$ and $A\subseteq B_i$ we have $\widehat{h_y}(A)=\sum_{S\cap B_i=A}\widehat g(S)\chi_{S\setminus B_i}(y)$, so Parseval in $y$ gives $\E_y\widehat{h_y}(A)^2=\sum_{S\cap B_i=A}\widehat g(S)^2$. By Lemma~\ref{fibre},
\[
  c_dP=c_d\,\E_y\frac{|Z_i(y)|}{2^d}\le\E_y\Psi(Z_i(y))=\sum_S\sqrt{|S\cap B_i|}\;\widehat g(S)^2 .
\]
Sum over $i$ and use Lemma~\ref{weights}(ii) and Lemma~\ref{energy}: $c_d\,rP\le\kappa(r)\sum_S\E|R_{|S|}|\,\widehat g(S)^2\le2d\,\kappa(r)$.
\end{proof}

\begin{proposition}\label{pairthm}
Let $L\ge2$ and let $F$ be a real multilinear polynomial of degree at most four in independent uniform signs, among them distinct signs $\sigma_1,\dots,\sigma_L,\tau_1,\dots,\tau_L$, such that the coefficient of $\sigma_i\tau_i\sigma_j\tau_j$ is nonzero for all $i<j$. Then for every $u\in\R$
\[
  \Pro\{F=u\}\ \le\ \beta(L)\ \le\ \min\bigl\{15/16,\ 13.25/\sqrt L\bigr\},
\]
with $\beta$ as in \eqref{betadef}. The function $\beta$ is nonincreasing on $L\ge0$, and $\beta(L)=15/16$ for $2\le L\le36$.
\end{proposition}
\begin{proof}
Note that $\varepsilon(r)=\min\{3/4,\,4\kappa(r)/(c_2r)\}$ and $2\gamma\sqrt{L+1}/L=8\kappa(L)/(c_2L)$. Condition on all other signs. The stated coefficients do not change, since their degree is maximal. Let $B_i=\{\sigma_i,\tau_i\}$, $g=1-2\cdot\mathbf 1_{\{F=u\}}$ and $P=\Pro\{F=u\}$. Fix $i$ and write
\[
   F-u=F_i^{0}+F_i^{\sigma}\sigma_i+F_i^{\tau}\tau_i+G_i\,\sigma_i\tau_i ,
\]
where $F_i^{0},F_i^{\sigma},F_i^{\tau},G_i$ are polynomials in the remaining $2(L-1)$ signs. The polynomial $G_i$ has degree at most two, and for $j\ne i$ its coefficient on $\sigma_j\tau_j$ is the coefficient of $\sigma_i\tau_i\sigma_j\tau_j$ in $F$, which is not zero. These $L-1$ monomials are pairwise disjoint, so Lemma~\ref{disj} with $d=2$ gives
\[
   \Pro\{G_i=0\}\le\varepsilon(L-1).
\]
Let $z_i\in\{0,\dots,4\}$ be the number of zeros of $F-u$ on the fibre of $B_i$ through the sampled point. If $z_i=4$ then all four coefficients vanish there, in particular $G_i=0$. Hence
\[
  P=\E\frac{z_i}{4}\le\frac34+\frac14\Pro\{z_i=4\}\le\frac34+\frac{\varepsilon(L-1)}4 .
\]
For the second bound apply Lemma~\ref{fibre} with $d=2$ on every fibre with $z_i\le3$, and use $\Psi\ge0$ on the others. As in the proof of Lemma~\ref{disj},
\[
  c_2\bigl(P-\Pro\{z_i=4\}\bigr)=c_2\,\E\Bigl[\frac{z_i}4\mathbf 1_{\{z_i\le3\}}\Bigr]\le\sum_S\sqrt{|S\cap B_i|}\;\widehat g(S)^2 .
\]
Sum over $i$ and use Lemma~\ref{weights}(ii) with $r=L$ and Lemma~\ref{energy} with $d=4$:
\[
   c_2L\bigl(P-\varepsilon(L-1)\bigr)\le\kappa(L)\sum_S\E|R_{|S|}|\,\widehat g(S)^2\le8\,\kappa(L).
\]
This proves $P\le\beta(L)$.

Both expressions in \eqref{betadef} are nonincreasing in $L$, because $\sqrt{r+1}/r$ decreases. Hence so is their minimum. Since $\varepsilon\le3/4$ we have $\beta(L)\le15/16<1=\beta(1)$ for $L\ge2$. Equality holds for $2\le L\le36$, because $\gamma\sqrt{r+1}/r>3/4$ for $r\le35$ and the second expression exceeds $15/16$ for $L\le36$. Next $(15/16)\sqrt L<13.23$ for $L\le199$. Use $\varepsilon(L-1)\le\gamma\sqrt L/(L-1)$. For $200\le L\le262$ the first expression gives $\beta(L)\sqrt L\le\frac34\sqrt{262}+\gamma\cdot200/(4\cdot199)<13.247$. For $L\ge263$ the second gives $\beta(L)\sqrt L\le\gamma\bigl(2\sqrt{1+1/L}+L/(L-1)\bigr)$, which decreases in $L$ and is less than $13.249$ at $L=263$.
\end{proof}

\begin{remark}\label{pairsharp}
For large $L$ the bound is $\beta(L)=(3\gamma+o(1))/\sqrt L=(13.2151+o(1))/\sqrt L$, and $\beta(L)<1/2$ from $L=700$. Let $\Sigma=\sum_i\sigma_i$ and $\Theta=\sum_i\tau_i$, and let $s_1,s_2$ be $0,2$ for even $L$ and $-1,1$ for odd $L$. The polynomial $(\Sigma-s_1)(\Sigma-s_2)(\Theta-s_1)(\Theta-s_2)$, reduced by $\sigma_i^2=\tau_i^2=1$, has degree four and coefficient $4$ on every $\sigma_i\tau_i\sigma_j\tau_j$, and it vanishes with probability
\[
   1-(1-\alpha_L)^2,\qquad \alpha_L=\binom{L+1}{\lfloor(L+1)/2\rfloor}2^{-L}\sim2\sqrt{\frac{2}{\pi L}} .
\]
This is $15/16$ for $L=2$ and $L=3$, so $\beta(2)=\beta(3)=15/16$ is optimal in Proposition~\ref{pairthm}, and it is $(3.19+o(1))/\sqrt L$ for large $L$. Hence the exponent of $L$ is optimal and the constant $13.25$ is within a factor $4.2$ of the best one for this class of polynomials. For $4\le L\le36$ we have no bound below $15/16$. The example says nothing about arguments that use further properties of $a_2$.
\end{remark}

\paragraph{Checks.}
The inequality of Lemma~\ref{fibre} was confirmed by enumerating all proper subsets of $\{\pm1\}^d$ for $d\le4$, with equality for nonempty $Z$ only at complements of points, and Lemma~\ref{strictpairs} by enumerating all pairs $(u,v)$ of length at most nine. The monotonicity of $\beta$ and the bound $\beta(L)\sqrt L\le13.25$ were also checked numerically for $L\le4\cdot10^5$; the supremum is $13.2487$ at $L=263$. The program \texttt{table.py} uses rational bounds on binomial sums to check the rounding of the first table in Section~\ref{sec:short} and the thresholds in Proposition~\ref{finiteprop} and Theorem~\ref{arf}. The program \texttt{finite\_bounds.py} checks the first edition's table.

\end{document}